\documentclass[11pt]{article}
\usepackage{publication_style}
\RequirePackage{amsmath,amssymb,amsthm,mathtools}
\newtheorem{theorem}{Theorem}[section]

\hypersetup{
  pdftitle={Site-Count Thresholds and Exponential Spatial Multistability in Multisite Phosphorylation},
  pdfauthor={Kerem Kat},
  pdfsubject={Sequential distributive phosphorylation, stationary instability, separated wavelength bands and coexisting stable patterns}
}

\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\spec}{\operatorname{spec}}
\newcommand{\Diff}{D}
\newcommand{\eps}{\varepsilon}

\title{Site-Count Thresholds and Exponential Spatial Multistability in Multisite Phosphorylation}
\author{Kerem Kat\\[2pt]\small Independent Researcher\\\small\texttt{keremkat@gmail.com}\\
  \small\href{https://orcid.org/0009-0005-5871-5185}{ORCID iD 0009-0005-5871-5185}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
How many stable spatial patterns can one kinase and one phosphatase
support? For every $m\ge2$ we construct a sequential distributive
chain with $4m+6$ sites and at least $2^m$ attracting stationary
patterns on one Neumann interval at identical parameters and masses.
Every well-mixed trajectory on the mass leaf converges to the same
equilibrium. Each complex diffuses more slowly than either free
partner. The patterns can be chosen distinct even up to reflection.

Three sites are necessary and sufficient for a stationary instability
band bounded away from both long and short waves. This threshold
persists when all diffusivities are arbitrarily close under the same
mobility ordering. If we relax the ordering, one three-site chain
with a globally attracting chemical equilibrium supports arbitrarily
many attracting spacings as the interval grows. At seven sites we
classify all 49 stationary solutions near a four-mode crossing by
exact and interval calculations. Eight attract.

For a reversible chain driven by a single fuel, the infimum of the
absolute cycle affinity for stationary onset at $n\ge2$ sites is
$4\operatorname{arctanh}(1/n)$. Here the unstable band may extend to
arbitrarily long waves. For oscillatory onset the infimum is of order
$n^{-3/2}$. Stable local patterns occur in both regimes when reaction
and transport ratios may vary without a uniform bound.
\end{abstract}


\section{Introduction}

Suppose a well-mixed phosphorylation system always returns to one
equilibrium at the prescribed masses. How many different spatial
patterns can attract nearby solutions once the molecules diffuse?
Even with just one kinase and one phosphatase, the number can grow
exponentially with the number of phosphorylation sites.

\paragraph{Main result.}
For each $m\ge2$ there is a sequential distributive chain with $4m+6$
sites on the Neumann interval $(0,\pi)$. Every well-mixed trajectory
on the prescribed mass leaf converges to the same equilibrium. Each
bound complex diffuses more slowly than either free partner, an
ordering we call \emph{strictly passive}. At one choice of rates,
diffusion coefficients and integrated masses there are at least
$2^m$ locally exponentially attracting positive stationary patterns,
distinct even up to reflection.

The key is to make the amplitudes of $m$ modes saturate almost
independently. To leading order each amplitude has two stable signs.
We tune the diffusion coefficients so that the cubic interactions
between different modes vanish in a limit while the cubic in each
mode remains stabilizing. The $2^m$ sign choices then persist at
positive parameters. Choosing all the frequencies even keeps
reflection from identifying any two choices.

For the exponential count, read the model in Section~\ref{sec:site-model}
and then Section~\ref{sec:balanced-passive-many}, especially
Theorem~\ref{thm:balanced-exponential} and Corollary~\ref{cor:balanced-sidon}.
The $4m+6$ construction uses dilute free enzymes. With more sites
one can set every equilibrium concentration to one
(Corollary~\ref{cor:balanced-passive-size}).

\paragraph{When can a chain select a wavelength?}
Increasing the number of phosphorylation sites can change the
well-mixed steady states of a chain
\cite{FeliuKaihnsaDeWolffYuruk2020,WangSontag2008}.
We first ask how many sites are needed to destabilize a bounded range
of wavelengths while preserving stability on either side.

A stationary cutoff alone need not select a scale.
Conradi et~al.~\cite[Theorem~3.5 and Corollaries~3.6--3.7]{ConradiMinchevaUecker2026}
derive determinant conditions for long-wave instability in the
two-site chain. On an interval their converse assumes a bound on the number of
positive roots. We prove that the stationary determinant has at most
one positive root for \emph{every} choice of positive data. Whenever
there is such a root, arbitrarily long waves grow. A third site
allows both long and short waves to decay.

At one site even a single stationary cutoff is impossible.
Theorem~\ref{thm:trichotomy} proves these exclusions for every positive
steady state and positive diagonal diffusion matrix, and constructs
a detached band for each fixed site count $n\ge3$. The two-site
coefficient implication also appears in
Vassena~\cite[Proposition 4.2]{Vassena2026}. Appendix~\ref{app:two-site-certificate}
proves it directly in flux coordinates. The no-Hopf theorem in that
preprint concerns the well-mixed system.

The step from growing modes to attracting solutions requires a
nonlinear argument. In simulations by
Krause et~al.~\cite[Figs.~1--2]{KrauseEtAl2024}, spatial structure can be transient
as solutions approach another homogeneous state. Here we ask a local
question about the stability of the bifurcating solutions themselves.
In our first three-site example the upper cutoff gives unstable
branches, while at the lower cutoff three other modes are growing.
Section~\ref{sec:stationary-nonlinear} gives a second example that
reverses the cubic sign at the upper cutoff. It yields explicit
three-site stability intervals and, by adding sites, locally stable
patterns for every fixed $n\ge3$. Exactly one eigenvalue is unstable
throughout the band. Two interior zeros of a Hurwitz determinant
require a separate argument to exclude oscillatory crossings.

Two further constraints matter. Can a complex diffuse more slowly
than both free partners? Can all diffusivities be nearly equal?
Theorem~\ref{thm:passive-contrast} gives both properties at once.
The equilibrium may approach degeneracy as the contrast decreases.
The explicit stability interval above concerns a separate example.

\paragraph{Counting intervals, spacings and solutions.}
A band in the continuum dispersion relation can contain several
Neumann frequencies or none. Even when the frequencies are known,
their nonlinear interactions determine which patterns attract.
\begin{enumerate}
\item \emph{Bands.} At $n\ge3$ sites we construct $n-2$ detached bands
(Theorem~\ref{thm:terminal-stationary-bands}). With $4m-1$ sites
and only two diffusivities we can instead prescribe the upper
endpoints of $m$ bands at sufficiently separated modes and tune the
growth rates independently (Theorem~\ref{thm:stationary-simultaneous-crossings}).
\item \emph{Spacings.} The cycle test in Theorem~\ref{thm:competition-cycles} decides
when all pure modes attract in the cubic equations. In a seven-site
chain the frequencies $3,4,45,46$ satisfy one four-mode resonance.
Including it gives 49 nearby equilibria, eight attracting, with
two attracting solutions per spacing
(Theorem~\ref{thm:stationary-quadruple-inventory}). Already at three
sites a single band supplies a number of attracting spacings growing
at least linearly with interval length (Theorem~\ref{thm:stationary-spacing}).
Here the free enzymes diffuse more slowly than their complexes.
\item \emph{Solutions.} Under strict passive mobility we first
construct arbitrarily many attracting spacings with a global
chemical sink. Changing the mobilities then lets all $2^m$ sign
choices persist in patterns sharing the same $m$ leading frequencies
(Theorems~\ref{thm:balanced-passive-many} and~\ref{thm:balanced-exponential}).
\end{enumerate}

\paragraph{How much driving is necessary?}
Section~\ref{sec:thermodynamic-pattern-price} makes the catalytic
steps reversible with one common fuel. For a real mode, a cut through
the reaction chain bounds the feedback of each site. A symmetric
family approaches this bound from above and yields stable patterns.
For an oscillatory mode, delays along the chain align the phases of
successive responses. This lowers the order of the necessary affinity
from $1/n$ to $n^{-3/2}$ (Theorems~\ref{thm:real-affinity-cut},
\ref{thm:affinity-passive-return} and~\ref{thm:stable-weak-wave}).
The two optimizations allow different kinetic and diffusion data.

\setcounter{tocdepth}{1}
\makeatletter
{\small\renewcommand*\l@section{\@dottedtocline{1}{0em}{1.7em}}\tableofcontents}
\makeatother

\clearpage
\part{The threshold for wavelength selection}
\section{Network, positive steady states, and dispersion}
\label{sec:site-model}

For an integer $n\ge1$, consider the sequential distributive network
\begin{equation}\label{eq:network}
 S_i+K\rightleftharpoons C_i\longrightarrow S_{i+1}+K,
 \qquad
 S_{i+1}+F\rightleftharpoons Q_{i+1}\longrightarrow S_i+F,
 \quad 0\le i<n.
\end{equation}
Order the $3n+3$ species as
\begin{equation}\label{eq:species-order}
 (S_0,\ldots,S_n,K,F,C_0,\ldots,C_{n-1},Q_1,\ldots,Q_n).
\end{equation}
The stoichiometric matrix $N_n$ has rank $3n$.  Its three conservation laws
give the total kinase, phosphatase and substrate concentrations
\[
 K+\sum_{i=0}^{n-1}C_i,
 \qquad F+\sum_{i=1}^{n}Q_i,
 \qquad \sum_{i=0}^{n}S_i+\sum_{i=0}^{n-1}C_i+\sum_{i=1}^{n}Q_i.
\]

These exhaust the linear conservation laws. Indeed a conserved row
assigns the same weight to $S_i+K$, $C_i$ and $S_{i+1}+K$.
Thus $S_i$ and $S_{i+1}$ have equal weights. The weight on $Q_{i+1}$
is the sum of those on $S_{i+1}$ and $F$. Thus only the common substrate
weight and the two free enzyme weights can be chosen independently.

Let $Y_n$ be the reactant-complex matrix.  At a positive steady state $c^*$,
put $h_j=1/c_j^*$.  Positive steady fluxes are parameterized edge by edge by
$p_i,q_i,t_i>0$. The kinase and phosphatase reaction triples on edge $i$ are
\begin{equation}\label{eq:fluxes}
 (p_i+t_i,p_i,t_i),\qquad(q_i+t_i,q_i,t_i).
\end{equation}
Here $p_i,q_i$ are dissociation fluxes. The two catalytic fluxes
are equal at equilibrium by summing the balances for $S_0,\dots,S_i$
and all complexes from edges $0,\dots,i-1$, together with $C_i$.
The complex balances give the association fluxes. Conversely,
given these fluxes and any $c^*>0$, dividing each reaction flux by its
reactant monomial gives a positive rate constant. Writing $v$ for the
flux vector, the Jacobian has the form
\begin{equation}\label{eq:convex-jacobian}
 J_n=N_n\diag(v)Y_n^T\diag(h).
\end{equation}

Let $f$ be the mass-action vector field. On the interval $(0,L)$ impose
$c_x=0$ at both ends and take
\[
 c_t=f(c)+d\Diff_n c_{xx},\qquad d>0,
\]
where $\Diff_n$ is positive diagonal. The three conserved densities
above have constant spatial integrals. Hence only the constant mode
must satisfy the three linear mass constraints. The cosine of index
$k$ samples the matrix
\begin{equation}\label{eq:dispersion}
 A_n(\mu)=J_n-\mu\Diff_n,\qquad \mu=d(k\pi/L)^2 .
\end{equation}
For the linear classification we vary the strength $\mu$ continuously.
In the bifurcation calculations on $(0,\pi)$ we instead use $\mu$ for
the first-mode strength, equal to the multiplier $d$, and write
$s=k^2\mu$ for the strength sampled by mode $k$.

We say the dispersion relation has $b$ \emph{detached stationary bands}
if there are $b$ bounded intervals with disjoint closures in
$(0,\infty)$ satisfying the following conditions. At each endpoint
there is a simple zero eigenvalue with strictly stable complement.
Inside each interval one simple real eigenvalue is positive and all
others have negative real parts. At every other positive strength
the matrix is Hurwitz. For a single band we denote the endpoints by
$\mu_-,\mu_+$. Local PDE stability throughout refers to perturbations
preserving all three integrated masses on the stated domain.

\begin{theorem}[Site-count trichotomy]\label{thm:trichotomy}
For network~\eqref{eq:network} with positive mass-action data and positive
diagonal diffusion, the following assertions hold.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item If $n=1$, the well-mixed Jacobian is stable on its stoichiometric class
and $\det(J_1-\mu\Diff_1)\ne0$ for every $\mu>0$.
\item If $n=2$, the equation $\det(J_2-\mu\Diff_2)=0$ has either no positive
solution or exactly one solution $\mu_*$.  In the latter case
$J_2-\mu\Diff_2$ has a positive real eigenvalue for every
$0<\mu<\mu_*$.
\item For every fixed $n\ge3$, there exist positive rate constants, a positive
homogeneous steady state, and a positive diagonal $\Diff_n$ for which a
detached stationary band exists.
\end{enumerate}
Consequently, three is the minimal site count permitting a detached stationary
band in this network class.
\end{theorem}

\paragraph{Proof strategy.}
At one site we factor the two reaction arms and cancel a single
feedback term. At two sites inverse diffusion takes the Jacobian
to another member of the same family. Its characteristic polynomial
has at most one sign change. At three sites we exhibit two transverse
cutoffs and check the remaining spectrum by the Routh test. Adding
sites at successively smaller concentrations preserves this band.

Figure~\ref{fig:stationary-band-geometry} compares the two possible
long-wave behaviors. In the two-site example all concentrations and
all $p_i,q_i,t_i$ equal one. Give $C_0,Q_2$ diffusivity three and
every other species diffusivity one. The degree-six factor of
$\det(\mu D_2-J_2)$ after division by $\mu^3\det D_2$ is
\[
 \tfrac19(3\mu^3+26\mu^2+46\mu-4)(3\mu^3+38\mu^2+114\mu+92).
\]
The first cubic increases through zero between $0.08302$ and
$0.08303$. The second stays positive. The resulting instability
extends down to arbitrarily small positive strengths by
Proposition~\ref{prop:two-site}.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/stationary_band_geometry.png}
\caption{Growth rates for (a) the two-site example above and
(b) the three-site data of Theorem~\ref{thm:three-site}.
Blue curves show numerical samples of
$\max\Rea\spec(J_n-\mu D_n)$ on separate scales.
Amber marks positive growth, the dashed line marks zero growth and
red circles locate the positive stationary cutoffs. The inset shows
decay near zero in (b). The zeros at $\mu=0$ come from conservation.
The exact cutoff proofs use the polynomials in the text, independently
of these samples.}
\label{fig:stationary-band-geometry}
\end{figure}

\section{Exclusion of stationary roots at one site}

For $n=1$, order the species as $(S_0,K,C_0,S_1,F,Q_1)$.  Every positive
steady-state Jacobian can be written, without loss of parameters, as
\begin{equation}\label{eq:one-site-jacobian}
J_1=\begin{pmatrix}
-x&-y&u&0&0&w\\
-x&-y&u+c&0&0&0\\
x&y&-u-c&0&0&0\\
0&0&c&-m&-r&v\\
0&0&0&-m&-r&v+w\\
0&0&0&m&r&-v-w
\end{pmatrix},
\end{equation}
where $x,y,u,c,m,r,v,w>0$.  Indeed, setting the catalytic current to one,
$p=u/c$, $q=v/w$, and
\[
h=\left(\frac{x}{p+1},\frac{y}{p+1},c,
         \frac{m}{q+1},\frac{r}{q+1},w\right)
\]
recovers~\eqref{eq:one-site-jacobian} from
\eqref{eq:convex-jacobian}.

\begin{proposition}\label{prop:one-site}
For every positive choice in~\eqref{eq:one-site-jacobian}, $J_1$ has exactly
three semisimple conservation zeros and three eigenvalues in the open left
half-plane.  For every positive diagonal $\Diff_1$ and every $\mu>0$, all
coefficients of $\det(zI-(J_1-\mu\Diff_1))$ are strictly positive.  Hence no
positive stationary dispersion root exists.
\end{proposition}

\begin{proof}
Write $a,b,d$ for the first three diagonal entries of $zI+\mu\Diff_1$
and $a',b',d'$ for the last three. The first diagonal block of
$zI+\mu\Diff_1-J_1$ has determinant
\[
 U=abd+xbd+yad+(u+c)ab+cxb.
\]
The second has determinant $V$ obtained by priming $a,b,d$ and
replacing $(x,y,u,c)$ by $(m,r,v,w)$. The only terms joining the
blocks use both catalytic entries. The $(1,3)$ cofactors of the two
diagonal blocks are $xb$ and $mb'$, so the full determinant is
\[
 UV-(cxb)(wmb').
\]
The subtraction cancels just the product of the last terms.
For $\mu>0$ the surviving product $abda'b'd'$ alone has strictly
positive coefficients in every degree from zero to six.

At $\mu=0$ put $A=x+y+u+c$ and $B=m+r+v+w$. The same identity gives
\[
 \det(zI-J_1)=z^3\bigl[z^3+(A+B)z^2+(AB+cx+wm)z+Awm+Bcx\bigr].
\]
The cubic has positive coefficients and Hurwitz gap
$(A+B)AB+Acx+Bwm>0$. Hence its roots lie in the open left half-plane.
The three independent conservation covectors account for the full
algebraic multiplicity of zero, so zero is semisimple.
\end{proof}

Positive coefficients leave open the possibility of a conjugate pair
in the right half-plane.

\section{Instability at arbitrarily long wavelengths at two sites}

The two-site proof uses a closure of the positive steady-state Jacobian family
under inverse diffusion.  Write $J_2=J(h,v)$ in the coordinates of
\eqref{eq:convex-jacobian}, let
$\Diff_2=\diag(d_1,\ldots,d_9)>0$, and set $\eta_i=h_i/d_i$.  Then
\begin{equation}\label{eq:closure}
 J(h,v)\Diff_2^{-1}=N_2\diag(v)Y_2^T\diag(\eta)=J(\eta,v)
\end{equation}
and
\begin{equation}\label{eq:det-closure}
 \det(J_2-\mu\Diff_2)=\det(\Diff_2)
 \det(J(\eta,v)-\mu I).
\end{equation}
Thus positive stationary cutoffs are positive real eigenvalues of another
Jacobian in the same family.

For this section and Appendix~\ref{app:two-site-certificate}, permute
\eqref{eq:species-order} to
\[
 (S_0,K,C_0,S_1,C_1,S_2,F,Q_2,Q_1).
\]
All subscripts on $h,\eta,d$, and $y$ in the two-site formulas refer to
this order.  Put
\[
 (p,q,r,s,\alpha,\beta)=(p_0,p_1,q_1,q_0,t_0,t_1).
\]
Order the reaction triples as the two kinase triples followed by the
phosphatase triples at edges $1$ and $0$, and abbreviate
\[
 \mathcal A=p+\alpha,\qquad \mathcal B=q+\beta,\qquad
 \mathcal C=r+\beta,\qquad \mathcal D=s+\alpha.
\]
For $B=J(\eta,v)$, exact expansion gives
\begin{equation}\label{eq:two-site-polynomial}
 \det(zI-B)=z^3P(z),\qquad
 P(z)=z^6+c_1z^5+c_2z^4+c_3z^3+c_4z^2+c_5z+c_6,
\end{equation}
where $c_1,c_2,c_3,c_4>0$ and
\begin{equation}\label{eq:c6-factor}
 c_6=\alpha\beta\mathcal A\mathcal B\mathcal C\mathcal D\,H(\eta).
\end{equation}

\begin{lemma}[Penultimate-coefficient implication]\label{lem:c5}
For every positive two-site steady-state coordinate vector,
\begin{equation}\label{eq:c5-implication}
 H(\eta)\ge0\quad\Longrightarrow\quad c_5>0.
\end{equation}
\end{lemma}

\begin{proof}
The exact six-block decomposition, the explicit polynomial $H$, and the two
positive-remainder identities proving~\eqref{eq:c5-implication} are recorded
in Appendix~\ref{app:two-site-certificate}.  They are identities over the
integer polynomial ring and therefore cover the whole positive parameter
orthant.
\end{proof}

\begin{proposition}[Two-site stationary classification]\label{prop:two-site}
For every positive two-site steady state and positive diagonal diffusion
matrix, the stationary dispersion equation has either no positive root or one
positive root $\mu_*$.  In the second case a positive real eigenvalue is
present for every $0<\mu<\mu_*$.
\end{proposition}

\begin{proof}
If $H>0$, every coefficient of $P$ is positive.  If $H=0$, then
\[
 P(z)=z(z^5+c_1z^4+c_2z^3+c_3z^2+c_4z+c_5)>0
 \qquad(z>0).
\]
There is no positive root in either case.  If $H<0$, then $c_6<0$, and the
coefficient sequence of $P$ has exactly one sign change irrespective of the
sign of $c_5$.  Descartes' rule and the signs at zero and infinity give exactly
one positive simple root $\mu_*$.  Moreover $P(\mu)<0$ on
$0<\mu<\mu_*$.  From~\eqref{eq:det-closure} and the odd matrix dimension,
\[
 \det(J_2-\mu\Diff_2)>0.
\]
Nonreal eigenvalues occur in conjugate pairs with positive product.  A
nonsingular real $9\times9$ matrix with positive determinant therefore has an
odd number of positive real eigenvalues.  Hence every $0<\mu<\mu_*$ is already
unstable.
\end{proof}

This proves Theorem~\ref{thm:trichotomy}(ii).  The proposition classifies
stationary roots. It neither asserts Hurwitz stability beyond $\mu_*$ nor
excludes oscillatory finite-wave onset.

\section{An exact detached band at three sites}

For $n=3$, take the steady state $c^*=(1,\ldots,1)$ and the exact edge-flux
coordinates
\begin{equation}\label{eq:three-site-flux}
 p=(100,10,1),\qquad q=(1/10,1/10,1/10),\qquad
 t=(1/100,1,10).
\end{equation}
The rate constants are the positive reaction fluxes generated by
\eqref{eq:fluxes}.  In the order~\eqref{eq:species-order}, set
\begin{equation}\label{eq:three-site-diffusion}
 \Diff_3=\diag(100,10,10,1/100,10,1/100,
               100,10,10,100,1/100,10).
\end{equation}

\begin{theorem}[Exact three-site band]\label{thm:three-site}
The data~\eqref{eq:three-site-flux}--\eqref{eq:three-site-diffusion} have a
detached stationary band whose two simple cutoffs satisfy
\begin{align}
 \frac{37}{684}<\mu_-<\frac{35}{647},&\qquad
 \mu_-\approx0.05409497740,\label{eq:lower-root}\\
 \frac{169}{178}<\mu_+<\frac{601}{633},&\qquad
 \mu_+\approx0.94944639409.\label{eq:upper-root}
\end{align}
The well-mixed Jacobian has three semisimple conservation zeros and nine
strictly stable eigenvalues.  For $0<\mu<\mu_-$ and $\mu>\mu_+$,
$J_3-\mu\Diff_3$ is Hurwitz.  At each cutoff zero is simple and the other
eleven eigenvalues are strictly stable.  Between the cutoffs there is exactly
one simple positive real eigenvalue.
\end{theorem}

\begin{proof}
All calculations in this proof are exact over $\mathbb Q$.  The reduced
well-mixed characteristic polynomial has degree nine and all nine leading
Hurwitz determinants are positive.  Let
\[
 Q(\lambda,\mu)=\det(\lambda I-(J_3-\mu\Diff_3))
 =\lambda^{12}+a_1(\mu)\lambda^{11}+\cdots+a_{12}(\mu).
\]
For the first eleven Hurwitz determinants,
\[
 \Delta_k(\mu)=\mu^{e_k}R_k(\mu),\qquad
 (e_1,\ldots,e_{11})=(0,0,0,0,0,0,0,0,0,1,3),
\]
and every coefficient of every $R_k$ is strictly positive.  Their respective
degrees are
\[
 (1,3,6,10,15,21,28,36,45,54,63).
\]

The last determinant and constant coefficient satisfy
\begin{equation}\label{eq:last-hurwitz}
 \Delta_{12}=a_{12}\Delta_{11},\qquad
 a_{12}=\det(\Diff_3)\mu^3P(\mu),
\end{equation}
where $P$ is the reduced characteristic polynomial of
$J_3\Diff_3^{-1}$.  Its primitive coefficient signs are
\[
 +,+,+,+,+,+,+,-,+,+.
\]
Descartes' rule gives at most two positive roots, and an exact Sturm sequence
isolates one root in each rational interval in
\eqref{eq:lower-root}--\eqref{eq:upper-root}.  Hence these are all positive
roots and the sign of $P$ is negative precisely between them.

The Routh first column is positive outside the band.  Inside it only the last
entry changes sign, giving exactly one right-half-plane root. Because
$a_{12}<0$, that root is real and positive.  At either simple zero of
$a_{12}$, positivity of $\Delta_{11}$ makes the complementary degree-eleven
factor Hurwitz.  This proves every asserted spectral count.
\end{proof}

\begin{corollary}[A single stationary Neumann mode]\label{cor:domain}
On $(0,\pi)$ with no-flux boundary conditions, use the reaction
data of Theorem~\ref{thm:three-site} with diffusion matrix $\Diff_3/4$.
Exactly one nonconstant mode is unstable. Indeed the strengths in
\eqref{eq:dispersion} are $\mu_j=j^2/4$, so $\mu_1=1/4$ lies inside
the band and $\mu_j\ge1$ for every $j\ge2$. Equivalently, one can
double the interval and retain $\Diff_3$.
\end{corollary}

\section{Embedding the band into every fixed higher site count}

The construction adds one site at a time at progressively smaller
equilibrium amounts and reaction currents.  In the limit, each added site
contributes a strictly stable three-dimensional block, leaving the original
three-site unstable band intact.  The main point of the return argument is
uniformity in wave number. Near zero, conservation prevents an appeal to
ordinary spectral continuity alone.  We treat that region separately,
then use continuity on compact bands and diffusion dominance in the tail.

Keep the three-site data and fix $n>3$.  For each added edge
$i=3,\ldots,n-1$, introduce one common small parameter $\eps>0$ and set
\begin{equation}\label{eq:embedding}
 \rho_i=\eps^{i-2},\qquad p_i=q_i=t_i=\rho_i,
 \qquad h_{S_{i+1}}=h_{C_i}=h_{Q_{i+1}}=\rho_i^{-1},
\end{equation}
with unit diffusion on every added species.  All other steady-state and
diffusion coordinates remain those of the three-site base point.

\begin{lemma}[Stable-block limit]\label{lem:block-limit}
After a fixed permutation and the scaling~\eqref{eq:embedding}, the dispersion
matrix converges as $\eps\downarrow0$ to a block upper triangular matrix with
diagonal blocks
\begin{equation}\label{eq:block-limit}
 J_3-\mu\Diff_3,\quad C-\mu I,\ldots,C-\mu I,
 \qquad
 C=\begin{pmatrix}-2&1&1\\0&-2&0\\2&0&-2\end{pmatrix}.
\end{equation}
Every added block is Hurwitz for $\mu\ge0$ because
\[
 \spec C=\{-2,-2-\sqrt2,-2+\sqrt2\}.
\]
\end{lemma}

\begin{proof}
Keep the twelve base species first and append the triples
$(S_{i+1},C_i,Q_{i+1})$ in increasing $i$.  On edge $i$, association
elasticities into $C_i$ are $2\rho_i h_{S_i}$ and $2\rho_i h_K$.
The two release elasticities from $C_i$ are both one.  The corresponding
elasticities for $Q_{i+1}$ are $2$, $2\rho_i h_F$, and two releases
equal to one.  For $i=3$, $\rho_i h_{S_i}=\eps$. For $i>3$,
$\rho_i h_{S_i}=\rho_i/\rho_{i-1}=\eps$ as well.
Consequently every matrix entry is a polynomial in $\eps$ with nonnegative
powers.  The new diagonal triple tends to $C$, forcing from earlier
species into it vanishes, and its nonvanishing forcing into earlier species
lies above the block diagonal.  This verifies the limit for every fixed
$n$, including all interfaces between consecutive added triples.
The characteristic
polynomial of $C$ is $(z+2)((z+2)^2-2)$, and replacing $C$ by $C-\mu I$
translates all three eigenvalues strictly left.
\end{proof}

\begin{proposition}[Analytical persistence for fixed $n$]\label{prop:persistence}
For every fixed $n>3$, there is an $\eps_n>0$ such that every
$0<\eps<\eps_n$ in~\eqref{eq:embedding} has a detached stationary band with
the spectral classification of Theorem~\ref{thm:three-site}.
\end{proposition}

\begin{proof}
At $\eps=0$, Lemma~\ref{lem:block-limit} leaves the two simple base crossings
unchanged and adds only uniformly stable eigenvalues.  We first justify
uniformity at $\mu=0$, where ordinary spectral continuity alone does not
suffice.  Write the limiting reaction matrix and diffusion as
\[
 J_n(0)=\begin{pmatrix}J_3&E\\0&T\end{pmatrix},\qquad
 \Diff_n=\diag(\Diff_3,I),
\]
where $T$ is invertible and Hurwitz.  Choose base nullspace matrices $R_3,L_3$
with $L_3^TR_3=I_3$.  Then
\[
 R_n=\binom{R_3}{0},\qquad
 L_n^T=(L_3^T,-L_3^TET^{-1})
\]
are dual nullspace bases and
$L_n^T\Diff_nR_n=L_3^T\Diff_3R_3=:K_3$.
In particular the limiting zero is semisimple and its diffusion splitting
is independent of the number of added blocks.  Exactly,
\[
 \det(zI+K_3)=z^3+\frac{12093}{200}z^2
       +\frac{273053001}{220000}z+\frac{2292763}{400},
\]
whose coefficients are positive and whose cubic Hurwitz gap is
\[
 \frac{3049826011093}{44000000}>0.
\]
Analytic spectral projection near the three zero eigenvalues gives uniformly
bounded coordinates for small $\eps$.  Conservation keeps these eigenvalues
identically zero at $\mu=0$, and the complementary block remains Hurwitz.
The slow block therefore factors analytically as
$\mu[-K_n(\eps)+O(\mu)]$, with $K_n(0)=K_3$ and the remainder uniform
for small $\eps$.  Since $-K_3$ is Hurwitz, there are common
$\delta,\eps_0>0$ for which all $0<\mu\le\delta$ and
$0\le\eps\le\eps_0$ are stable.

Choose disjoint neighbourhoods of the two simple base crossings.  The implicit
function theorem continues one simple real zero through each neighbourhood,
with stable complementary spectrum.  On a compact positive-$\mu$ interval
outside those neighbourhoods, spectral continuity preserves the strict base
gaps and the stable added blocks.  Finally, $-\mu\Diff_n$ dominates the bounded
reaction matrix uniformly in the large-$\mu$ tail.  These regions cover
$\mu>0$.  In each crossing neighbourhood the near-zero real eigenvalue is
analytic and transverse, and its complement stays Hurwitz.  Thus no other
imaginary-axis crossing occurs in the cover.  The right-half-plane root count
can change only at a continued simple zero, so it is
zero outside and one inside the two cutoffs.  For each fixed finite $n$, taking
the minimum of the finitely many required radii gives $\eps_n>0$.
\end{proof}

The radius $\eps_n$ may depend on $n$. For comparison, an exact
calculation at $n=4$ and $\eps=10^{-3}$ verifies well-mixed stability
and two positive stationary roots.

\section{When does a detached band produce stable patterns?}
\label{sec:stationary-nonlinear}

At the upper cutoff the first Neumann mode is neutral and all higher
modes decay. Whether the emerging pattern attracts or repels nearby
solutions depends on a cubic coefficient. We compute it in the same
normalization for two different three-site chains.

\subsection{The cubic coefficient and the failure of the first example}

Consider $c_t=f(c)+\mu D c_{xx}$ on $(0,\pi)$ with no-flux boundaries.
Here and below $\mu$ multiplies the diffusion matrix. Thus mode $k$
samples \eqref{eq:dispersion} at strength $k^2\mu$, and the two
parameters coincide on mode one.
Let $W$ have the three conservation rows and let $\mu_c$ denote a
simple mode-one cutoff with stable complement at fixed masses.
Let $B=D^2f(c_*)$, so that
$f(c_*+u)=Ju+\tfrac12B(u,u)$ exactly. In both examples the right
nullvector has nonzero $S_0$ component, so we can normalize the
real vectors $q_*,p_*$ by
\[
 (J-\mu_cD)q_*=0,\quad p_*^T(J-\mu_cD)=0,\quad
 (q_*)_{S_0}=1,\quad p_*^Tq_*=1.
\]
Use unnormalized cosines and write the stationary expansion as
\[
 u=a q_*\cos x+a^2(h_0+h_2\cos2x)+O(a^3).
\]
The identity $\cos^2x=(1+\cos2x)/2$ gives
\begin{equation}
 \label{eq:stationary-mean-harmonic}
 Jh_0=-\tfrac14B(q_*,q_*),\quad Wh_0=0,\qquad
 (J-4\mu_cD)h_2=-\tfrac14B(q_*,q_*).
\end{equation}
Only the constant spatial mode contributes to the mass integrals. Thus
$Wq_*=0$ is not imposed.  The bordered homogeneous solve
\[
 \begin{pmatrix}J&W^T\\W&0\end{pmatrix}
 \binom{h_0}{b}=\binom{-B(q_*,q_*)/4}{0}
\]
is nonsingular, and multiplying its top equation by $W$ forces $b=0$.
Projection of $\cos x\cos2x=(\cos x+\cos3x)/2$ gives
\begin{equation}
 \label{eq:stationary-cubic}
 \kappa=p_*^TDq_*,\qquad
 g=p_*^TB(q_*,h_0)+\tfrac12p_*^TB(q_*,h_2).
\end{equation}

Here $-\kappa$ is the derivative of the critical eigenvalue with
respect to $\mu$. The two terms in $g$ measure how the induced mean
and second harmonic feed back into the first mode. For $\kappa>0$,
a positive $g$ reinforces growth, whereas a negative $g$ limits it.

\begin{proposition}[The first three-site example is subcritical]
\label{prop:canonical-subcritical}
For the exact data in Theorem~\ref{thm:three-site}, consider $c_t=f(c)+\mu D c_{xx}$ on $(0,\pi)$
with homogeneous Neumann conditions and all three integrated masses fixed.
At its upper cutoff $\mu_+$ the simple mode-one stationary bifurcation is
subcritical.  The two reflected small nonconstant equilibrium branches
lie on the $\mu>\mu_+$ side and are locally unstable.  No stable
nonconstant equilibrium sufficiently close to this bifurcation is obtained.
The same conclusion holds for its canonical hierarchical extension at every
fixed higher site count and all sufficiently small positive extension scales.
\end{proposition}

\begin{proof}
At $\mu_c=\mu_+$, directed interval arithmetic applied to
\eqref{eq:stationary-mean-harmonic}--\eqref{eq:stationary-cubic}
gives $\kappa>0$ and $g>0$. The root isolation, complementary minor,
mass constraints and signs are verified by
\path{code/three_site_stationary_certificate.py}.
Reflection makes the scalar reduced equation odd.  Since the linear
growth rate has derivative $-\kappa$, the stationary branch satisfies
$\mu(a)=\mu_++(g/\kappa)a^2+O(a^4)$ and its reduced growth rate is
$2ga^2+O(a^4)>0$.  The stable complement at the cutoff is already proved
in Theorem~\ref{thm:three-site}.  This gives the local instability conclusion.
For higher site counts, the limiting face where all added species
vanish is invariant. Thus the critical vector and both quadratic
responses have zero added components in the limit. The continuity
argument in the proof of Theorem~\ref{thm:stationary-all-sites-nonlinear}
applies to either cubic sign and gives $g_n(\eps)\to g>0$ at fixed $n$.
\end{proof}

The lower cutoff has a strictly negative cubic but supplies no alternative
stable local PDE branch. Modes two, three, and four are already unstable
there.  The exact rational root brackets prove
$16\mu_-<\mu_+<25\mu_-$. Thus the sign of one cubic alone cannot
establish stability to all spatial modes. This local calculation leaves
open the existence of stable patterns at larger amplitudes.

\subsection{A three-site chain with stable branches}

We now change the fluxes and diffusivities to obtain $g<0$, retaining
a detached band and a stable complement. The rational data are in
\path{data/multisite_stationary_probe.json}.

In the species order~\eqref{eq:species-order} and flux
coordinates~\eqref{eq:fluxes}, take
\begin{align}
 c_*&=\boldsymbol{1},\qquad
 p=(1/4,8,3/2),\quad q=(1/4,3,6),\quad t=(3/8,12,32),
 \label{eq:stationary-alternate-flux}\\
 D&=\operatorname{diag}(32/3,1/16,1/2,1/12,1/6,2,
                         1/32,4,2/3,8,1/16,4).
 \label{eq:stationary-alternate-diffusion}
\end{align}
The mass-action rates equal the steady fluxes because $c_*=\boldsymbol{1}$.
Here $Q_1$ has diffusivity $8$, exceeding both $d_{S_1}=1/16$ and
$d_F=2$. Section~\ref{sec:passive-contrast} uses a different family to
obtain stable patterns under strict passive mobility.
Let $W$ contain the kinase, phosphatase, and substrate conservation rows.
On $(0,\pi)$ impose homogeneous Neumann conditions and
\[
 c_t=f(c)+\mu D c_{xx},\qquad
 \int_0^\pi Wc\,dx=(4\pi,4\pi,10\pi)^T.
\]

\begin{theorem}[Stable stationary patterns at three sites]
\label{thm:stationary-three-site-nonlinear}
For \eqref{eq:stationary-alternate-flux}--\eqref{eq:stationary-alternate-diffusion},
there is a simple stationary cutoff $\mu_c\in(11,12)$ at which Neumann
mode one is the only neutral mode on the fixed-mass space.  The homogeneous
state is stable for $\mu>\mu_c$ sufficiently close.  There is an $\eta>0$
such that for every $\mu\in(\mu_c-\eta,\mu_c)$ two reflected positive,
nonconstant stationary solutions bifurcate from $c_*$.  Each is locally
exponentially asymptotically stable on its fixed-mass leaf.
The same data have a detached stationary band $(s_-,\mu_c)$ with
$1/4<s_-<1/3$.  At each endpoint zero is simple and the remaining
eleven eigenvalues are strictly stable.  Throughout the open band the
only unstable eigenvalue is real and simple, and every other eigenvalue
has strictly negative real part.  The spectrum is Hurwitz for
$0<s<s_-$ and for $s>\mu_c$.
\end{theorem}

\paragraph{Spectral premises.}
Write $A(s)=J-sD$ and
\[
 \det(zI-A(s))=z^{12}+a_1(s)z^{11}+\cdots+a_{12}(s).
\]
The independent replay in \path{code/three_site_stationary_certificate.py}
reconstructs $f$, $J$, and $W$ from the reactions, verifies $Wf=0$, and
proves that the homogeneous degree-nine quotient is Hurwitz.
The constant coefficient and last Hurwitz determinant satisfy
\[
 a_{12}(s)=\det(D)s^3P(s),\qquad
 \Delta_{12}=a_{12}\Delta_{11}.
\]
The two simple positive roots of $P$ lie in $(1/4,1/3)$ and $(11,12)$
by Sturm isolation.  Thus $a_{12}$ is negative between them and positive
on both exterior intervals.  After removal of their powers of $s$, the
first ten Hurwitz minors have strictly positive coefficients.
The degree-$63$ polynomial $\Delta_{11}/s^3$ has two coefficient sign
changes and takes signs $+,-,-,+$ at $19/10,2,4,9/2$, respectively.
Descartes' rule locates both its positive zeros strictly inside the band.
Outside the band all twelve minors are positive.  At the two stationary
cutoffs the first eleven minors give a Hurwitz degree-eleven quotient
after dividing the characteristic polynomial by $z$.

Away from the two interior zeros of $\Delta_{11}$, the Routh column
ends with $\Delta_{11}/\Delta_{10},a_{12}$.  All preceding entries are
positive, so either sign of the penultimate entry gives one sign change
inside the band.  To include the exceptional points, suppose that a
nonzero imaginary root occurs there.  Write the polynomial as
$(z^2+\omega^2)b(z)$ with $b$ monic of degree ten and $\omega>0$.
Multiplication by this quadratic adds $\omega^2$ times the preceding
column to each column of the Hurwitz matrix, preserving the leading
minors through order ten.  Hence
$\Delta_{10}=b(0)\Delta_9$ with $b(0)=a_{12}/\omega^2<0$, contradicting
$\Delta_9,\Delta_{10}>0$.  Zero is excluded by $a_{12}<0$.
The unstable-root count therefore extends by continuity, including
multiplicity.  Conjugacy forces its single root to be real.
In fact the exceptional zeros record opposite real eigenvalues.
For a monic polynomial $P_{12}(z)=E(z^2)+zO(z^2)$ of degree twelve,
the leading order-eleven Hurwitz matrix is the Sylvester matrix
of $E,O$ up to row permutation. Here $\deg E=6$, $\deg O=5$ since
$a_1>0$. Thus $\Delta_{11}=0$ gives a common root, which is nonzero
since $a_{12}\ne0$. Its two square roots are opposite eigenvalues.
As exactly one eigenvalue is positive and all others have negative
real part, its negative must also be an eigenvalue at either zero.

At the upper cutoff every higher Neumann mode has
$s=k^2\mu_c>\mu_c$.  For the higher-site extension we also need the
first-order splitting at the long-wave end.  Choose $JR=0$, $LR=I$, and
$L=(WR)^{-1}W$.  The exact cubic Routh test for $-LDR$ is strict.
The three small eigenvalues therefore have a Hurwitz effective block
$-sLDR+O(s^2)$. The complementary homogeneous spectrum is already stable.

\paragraph{Sign of the cubic.}
At the upper root the complementary minor used to normalize $q_*,p_*$
is invertible throughout the isolating interval. The determinant
identity therefore gives exact nullvectors at $\mu_c$.
Solving \eqref{eq:stationary-mean-harmonic} and substituting in
\eqref{eq:stationary-cubic} gives $\kappa>0$ and $g<0$.
The two summands of $g$ are individually strictly negative in the outward
enclosures.  All four linear solves use an exact rational midpoint inverse
as a preconditioner, a certified defect below one, and directed interval
Gaussian elimination with pivots excluding zero.  The root bracket,
vectors, responses, signs, model, and source hashes are stored in
\path{data/three_site_stationary_certificate.json}.
An independent high-precision calculation and direct cosine projection
are diagnostic controls, not proof premises.

\begin{proof}[Existence and stability of the stationary branches]
On the fixed integrated-mass subspace of $L^2$, positive diagonal Neumann
diffusion is sectorial with compact resolvent.  The quadratic reaction is
smooth from $H^1$ into $L^2$ in one dimension.  The spectral premises leave
one simple center eigenvalue and a strictly stable complement.
Reflection $x\mapsto\pi-x$ sends the center amplitude $a$ to $-a$,
so the reduced scalar vector field is odd.  Its expansion is
\[
 \dot a=-\kappa(\mu-\mu_c)a+ga^3
       +O\bigl(|\mu-\mu_c|^2|a|+|\mu-\mu_c||a|^3+|a|^5\bigr).
\]
Thus
\[
 \mu(a)=\mu_c+(g/\kappa)a^2+O(a^4).
\]
Because $g<0$, the two reflected branches exist below $\mu_c$ and
their reduced linearization is $2ga^2+O(a^4)<0$.  The complementary
spectrum remains strictly stable, giving local exponential stability in
the fixed-mass parabolic problem.  No translation-neutral direction occurs
on this Neumann interval.  Positivity follows by $H^1\hookrightarrow C^0$
and closeness to the strictly positive homogeneous state.  These are the
standard sectorial center-manifold and exchange-of-stability arguments
for sectorial parabolic equations \cite{Henry1981}. Their finite premises
were checked above.
\end{proof}

\begin{theorem}[A nonlinear extension for every fixed higher site count]
\label{thm:stationary-all-sites-nonlinear}
For every fixed integer $n\ge3$ there exist strictly positive mass-action
parameters, a positive homogeneous equilibrium, and positive diagonal
diffusion with a supercritical simple mode-one stationary bifurcation on
$(0,\pi)$.  The bifurcating positive nonconstant equilibria are locally
exponentially stable on their fixed three-mass leaf.  For the same data
the upper cutoff bounds a detached stationary band with precisely one
unstable eigenvalue throughout and Hurwitz spectrum on both exterior
intervals. Three is therefore the smallest site count allowing stable
patterns to emerge at a detached stationary band. Patterns arising by
other mechanisms lie outside this minimality statement.
\end{theorem}

\begin{proof}
For $n>3$, apply~\eqref{eq:embedding} to the alternative base data,
again with unit diffusion on added species. The association rate constants
are $2\eps$ on the kinase arm and $2$ on the phosphatase arm. Each release
and catalytic constant is one.  Hence the full quadratic fields, not just
their Jacobians, extend polynomially to $\eps=0$.
The face on which all added species vanish is invariant at that limit,
and its restriction is exactly the base field. The added blocks in
Lemma~\ref{lem:block-limit} are unchanged since the new base also has
unit equilibrium concentrations.
At the upper cutoff, the right critical vector and both quadratic responses
are $(q_*,0)$, $(h_0,0)$, and $(h_2,0)$.  The base part of the normalized
left critical vector is $p_*$.  The invariant-face identity makes every
quadratic forcing from two base directions have zero added components.
It follows that $g_n(0)=g$, including the fixed-mass mean selection.

The simple critical eigenvectors, second-harmonic inverse, and bordered
homogeneous inverse continue smoothly for each fixed $n$.  Thus the upper
crossing and the strict sign $g_n(\eps)<0$ persist for sufficiently small
positive $\eps$. The proof of Proposition~\ref{prop:persistence}
requires three properties of the base. The effective diffusion
matrix $LDR$ has $-LDR$ Hurwitz, both stationary crossings are simple
and transverse, and the spectrum avoids the imaginary axis at every
other positive strength. We verified all three for the alternative
data above. Thus, shrinking the $\eps$ interval if necessary, the
whole band persists together with the cubic sign. In particular every
higher Neumann mode decays at the upper cutoff. The same scalar
bifurcation argument applies for each such $\eps$.
The amplitude neighborhood may shrink with the smallest equilibrium
concentration. No uniform radius in $n$ or $\eps$ follows.
Finally Theorem~\ref{thm:trichotomy}(i)--(ii) prohibit a
stationary cutoff preceded by a stable long-wave interval, proving the
stated minimality.
\end{proof}

\subsection{Explicit three-site continuation and stability intervals}
\label{sec:stationary-quantitative}

Rescale the preceding eigenvectors by $\widehat q=q_*/400$ and
$\widehat p=400p_*$.  Write $u=c-c_*$ and let $u_1$ denote its
unnormalized first cosine coefficient.  The amplitude in this subsection is
$a=\widehat p^Tu_1$, so it is 400 times the earlier amplitude.

\begin{theorem}[An explicit positive branch and stable subinterval]
\label{thm:stationary-explicit}
For the alternative three-site data, there is a smooth reflected pair of
stationary branches, parameterized by
\[
 0<|a|\le A_{\rm ex}:=\frac1{20000},\qquad
 \mu(a)=\mu_c+a^2\nu(a^2),
\]
with the prescribed three masses, $\widehat p^Tu_1=a$, and
$\sup_x\|u(x)\|_\infty<|a|$.  The multiplier $\mu$ is strictly decreasing
as a function of $a^2$.  Every
\[
 \mu_c-\frac1{200000000}<\mu<\mu_c
\]
therefore has a positive nonconstant solution on each reflected branch.
Both branches are locally exponentially stable on their fixed-mass leaf for
\[
 0<|a|\le A_{\rm st}:=\frac1{2000000}.
\]
In particular this stability conclusion holds throughout
$\mu_c-1/2000000000000<\mu<\mu_c$.
Uniqueness refers to the validated local branch neighborhood, not all
stationary solutions.  No uniform decay rate as $a\to0$, joint kinetic
parameter box, or explicit higher-site radius is claimed.
\end{theorem}

\paragraph{A regular equation at onset.}
Let $s=a^2$, $Q=\widehat q\cos x$, $L=J+\mu_cD\partial_{xx}$, and
$T=D\partial_{xx}$.  In the cosine algebra
$\|v\|_{\mathcal A}=\sum_{k\ge0}\|v_k\|_\infty$, write
\[
 u=aQ+sE+asO,\qquad \mu=\mu_c+s\nu.
\]
Here $E$ contains even modes, with $WE_0=0$, and $O$ contains odd modes,
with $\widehat p^TO_1=0$.  Mode one is retained in its eleven-dimensional
complement.  Cosine multiplication is submultiplicative in $\mathcal A$.
The exact quadratic stationary equation becomes
\begin{align*}
 LE+\tfrac12B(Q,Q)
 &+s\{B(Q,O)+\nu TE+\tfrac12B(E,E)\}
   +\tfrac{s^2}{2}B(O,O)=0,\\
 LO+\nu TQ+B(Q,E)&+s\{B(O,E)+\nu TO\}=0.
\end{align*}
These equations extend regularly to $s=0$.  Let $A=L_E^{-1}$ and
let $(Rf,Nf)$ solve
\[
 L(Rf)+(Nf)TQ=f,\qquad \widehat p^T(Rf)_1=0.
\]
The exact center is
$E_*=-AB(Q,Q)/2$ and $(O_*,\nu_*)=-(R,N)B(Q,E_*)$.
Its supports are respectively $\{0,2\}$ and $\{1,3\}$, and
$\nu_*=g/(400^2\kappa)$.
For $E=E_*+e$, $O=O_*+o$, and $\nu=\nu_*+v$, put
\[
 U=s\{AB(Q,O)+\nu ATE+\tfrac12AB(E,E)\}
       +\tfrac{s^2}{2}AB(O,O).
\]
Preconditioning by the full triangular derivative at zero gives the exact map
\[
 e=-U,\qquad
 (o,v)=-s(R,N)B(O,E)-s\nu(R,N)TO+(R,N)B(Q,U).
\]
Only the bounded compositions $AT$, $RT$, and $NT$ occur. Differentiation
is not treated as a bounded operator on $\mathcal A$.

\paragraph{Uniform contraction and monotonicity.}
The replay \path{code/three_site_stationary_branch.py} bounds all inverse
blocks through mode 19 using directed interval matrices.  For $k\ge20$,
with $c=\|D^{-1}J\|_\infty$ and $m<\mu_c$ its rational lower enclosure,
\[
 \|(J-\mu_ck^2D)^{-1}\|_\infty
 \le\frac{\|D^{-1}\|_\infty}{mk^2-c},\qquad
 \|(J-\mu_ck^2D)^{-1}(-k^2D)\|_\infty
 \le\frac1{m-c/k^2}.
\]
The denominator is certified positive.  The mean uses the three-mass border.
Mode one uses the border with column $-D\widehat q$ and row
$\widehat p^T$.  Thus no spatial truncation is a proof premise.

For radii $(r_E,r_O,r_\nu)=(1/10000,1/10,1/100)$ use the norm
\[
 \|(e,o,v)\|_*=\max(\|e\|_{\mathcal A}/r_E,\|o\|_{\mathcal A}/r_O,|v|/r_\nu).
\]
Denote the certified norms of $A,AT,R,RT,N,NT$ by
$\alpha,\alpha_T,r,r_T,n,n_T$, and put
$\beta=433/4$, $q_0=\|Q\|_{\mathcal A}$,
$M_E=\|E_*\|_{\mathcal A}+r_E$,
$M_O=\|O_*\|_{\mathcal A}+r_O$, and $M_\nu=|\nu_*|+r_\nu$.
At $S=A_{\rm ex}^2$, image bounds are
\begin{align*}
 U_b&=S\{\alpha\beta q_0M_O+M_\nu\alpha_TM_E
               +\alpha\beta M_E^2/2\}+S^2\alpha\beta M_O^2/2,\\
 V_{O,b}&=S(r\beta M_OM_E+M_\nu r_TM_O)+r\beta q_0U_b,\\
 V_{\nu,b}&=S(n\beta M_OM_E+M_\nu n_TM_O)+n\beta q_0U_b.
\end{align*}
The certificate proves that each is smaller than its corresponding radius.
Differentiating these positive polynomial majorants in the three ball
variables bounds the derivative row sums by a common $Z<1$.
If $M$ is the norm of their partial $s$ derivatives, the fixed point obeys
$\|(e',o',v')\|\le M/(1-Z)$.  The same rational replay proves
\[
 \nu_*+r_\nu+Sr_\nu M/(1-Z)<0,
 \qquad -S(\nu_*+r_\nu)>2S,
 \qquad |a|q_0+sM_E+|a|sM_O<|a|.
\]
The bounds in Table~\ref{tab:branch-bounds} suffice to check these
inequalities directly. For example, write $V=(U_b,V_{O,b},V_{\nu,b})$,
$x=(M_E,M_O,M_\nu)$ and $D_r=\diag(r_E,r_O,r_\nu)$. The weighted
row sums are the entries of $D_r^{-1}(\partial_x V)D_r\boldsymbol1$,
and $M$ bounds $\|D_r^{-1}\partial_S V\|_\infty$. Substitution gives
\[
 \|D_r^{-1}V\|_\infty<0.281,\qquad Z<0.077,\qquad M<1.13\,10^8 .
\]
In particular $Sr_\nu M/(1-Z)<0.0031$, well below the margin in
the monotonicity inequality.

\begin{table}[htbp]
\centering
\caption{Upper bounds for the three-site continuation in the
$\widehat q=q_*/400$ normalization. Each decimal in the table is an
exact rational bound from
\protect\path{data/three_site_stationary_branch.json}.}
\label{tab:branch-bounds}
\small
\begin{tabular}{@{}lr@{\qquad}lr@{}}
\toprule
Quantity & Bound & Quantity & Bound \\
\midrule
$\alpha$ & 21.56186503 & $\alpha_T$ & 0.40963099 \\
$r$ & 1.13264066 & $r_T$ & 0.24456671 \\
$n$ & 15.40756767 & $n_T$ & 9.55588254 \\
$q_0$ & 0.88400218 & $\|E_*\|_{\mathcal A}$ & 0.45977626 \\
$\|O_*\|_{\mathcal A}$ & 0.1487551 & $|\nu_*|$ & 2.27030912 \\
\bottomrule
\end{tabular}
\par\smallskip
The signed enclosure also gives $\nu_*<-2.27030$.
\end{table}

The unbounded number of Fourier modes is already included in
the operator bounds.  The stationary coefficient equations give summable
$k^2u_k$, hence a classical Neumann solution. Elliptic regularity gives
smoothness.  The gauge proves nonconstancy and reflection exchanges $a$ and
$-a$.

\paragraph{Quantified PDE stability.}
The separate replay \path{code/three_site_stationary_stability.py} supplies
positive quadratic metrics on modes 0 through 13 and the identity metric
on every mode $k\ge14$.  For the tail,
$\lambda_{\max}((J+J^T)/2)<64$, $\mu_c>11$, and
$\min D_i=1/32$ give dissipation at least $27/8$.
The homogeneous metric is checked after removing the three conserved
directions.  On mode one, with $P=\widehat q\widehat p^T$,
\[
 H_1=\widehat p\widehat p^T+(I-P)^TH_{\rm reg}(I-P)
\]
makes the critical direction orthogonal to its stable complement.
$H_{\rm reg}$ is verified for $J-\mu_cD-P$.
Outward LDL inequalities certify positive definiteness, norm equivalence,
and a common complementary decay $\gamma>0.001594$.
Indeed the common metric bounds are
$0.4454 I\preceq H\preceq71225 I$ in the replay coordinates,
and the certified decay is
$22717787713591/14244927673935800$.
Floating Lyapunov solves
only propose rational matrices. The replay verifies the stored inequalities.

For the linearization about the validated branch the identity
\[
 L_u=(\mu/\mu_c)L+\mathcal E,\qquad
 \mathcal E=(1-\mu/\mu_c)J+B(u,\cdot)
\]
turns the diffusion change into a bounded perturbation.
The weighted neighboring-mode Frobenius and Schur bounds certify
$\|B(\widehat q,\cdot)\cos x\|_H\le257$.
Every omitted neighboring pair has the same identity metric, so the bound
covers the infinite cosine ladder.  With
$w=sE+asO$, the complete bound used in the branch replay is
\[
 \|\mathcal E\|_H\le257|a|
   +400\{451|1-\mu/\mu_c|+187(7/2)\|w\|_{\mathcal A}\}
 <0.000129<\gamma/8
\]
for $|a|\le A_{\rm st}$, and $\mu/\mu_c>1/2$.
The factor $7/2>\sqrt{12}$ converts componentwise bounds to the Euclidean
reaction norm.  The stable complement thus has decay at least
$3\gamma/8$.  Its right-half-plane resolvent is bounded by $8/(3\gamma)$.
Both off-diagonal blocks have norm at most $\gamma/8$, so the derivative
of the scalar critical Schur map has modulus at most $1/9$.
Any eigenvalue in the closed right half-plane must consequently be unique
and real. Two distinct roots contradict the resolvent-identity contraction,
and a nonreal root would bring its conjugate.

Zero is excluded throughout the punctured branch.  The contraction proves
invertibility of the desingularized augmented derivative, equivalent for
$a\ne0$ to $[F_u,F_\mu;\widehat p^T(\cdot)_1,0]$.
If $F_uv=0$, either its amplitude is zero and augmented invertibility forces
$v=0$, or normalize its amplitude to one.  Then $(v,0)$ and
$(u_a,\mu_a)$ have the same augmented image, contradicting
$\mu_a=2a\mu_s\ne0$.  Elliptic regularity includes every PDE zero
eigenfunction in this argument.  The already-proved stability near onset
therefore persists over the connected explicit interval. No real eigenvalue
can cross zero and no nonreal eigenvalue can cross the imaginary axis.
Sectoriality and compact resolvent give local exponential nonlinear stability
for each fixed nonzero amplitude.

These narrow intervals are mathematical guarantees, not experimental
tolerances.  Larger amplitudes and joint kinetic parameter boxes remain
outside the quantified conclusion. The homogeneous-mode metric is the
largest source of loss in the stability bound.

\section{Passive stationary bands arbitrarily close to equal diffusion}
\label{sec:passive-contrast}

How small can the diffusion contrast be if binding slows each
complex? At equal diffusion the spectrum translates to the left.
We therefore vary the chemical equilibrium with the contrast. In
the dilute limit we bring one chemical root to zero at two sites
and two at three sites, in addition to the substrate conservation
zero. The extra root at three sites lets the dispersion curve turn
up and then down while retaining stability at long wavelengths.

\begin{theorem}[Detached bands near equal diffusion]\label{thm:passive-contrast}
Consider the irreversible shared-enzyme chain with $n$
sites. Require $d_{ES}<\min(d_E,d_S)$ for every binding reaction and
a positive homogeneous equilibrium strictly stable at fixed masses.
For every $\eta>0$ the following realizations exist with
$\max d_i/\min d_i<1+\eta$.
\begin{enumerate}
\item For each $n\ge2$ an attached band has exactly one positive
eigenvalue and otherwise stable spectrum for $0<\mu<\mu_+$,
a simple transverse stationary cutoff and strict stability above it.
\item For each $n\ge3$ there is a detached stationary band as in
Theorem~\ref{thm:trichotomy}, with simple transverse endpoints.
\item For each $n\ge3$ such a detached band can be chosen so that
two positive, locally exponentially stable stationary patterns bifurcate
at its upper endpoint on the Neumann interval $(0,\pi)$ at fixed
integrated masses.
\end{enumerate}
Here $\mu$ is the scalar in $J-\mu D$, or the diffusion multiplier
for the first Neumann mode. Thus the contrast infimum is one in each
indicated range and is never attained. All three site thresholds are sharp.
\end{theorem}

\subsection{Passing from dilute enzymes to the full chain}

Write $w_i>0$ for the free substrate concentrations, $W=\diag(w)$,
$k=(0,\ldots,n)^T$, and $\mathbf1$ for the vector of ones.
The $n$ rows of $B$ are $e_{i+1}^T-e_i^T$, numbered from zero.
Fix $t_i>0$, set $T=\diag(t)$ and $L=B^TTB$. Use enzyme totals
$\delta$ for both enzymes and complex concentrations
$C_i^*=\delta c_i$, $Q_{i+1}^*=\delta r_{i+1}$. Pad $c_n=r_0=0$.
All other occupancies will be positive with
$\mathbf1^Tc,\mathbf1^Tr<1$. Set the dissociation fluxes
$p_i=q_i=t_i$ in \eqref{eq:fluxes}. All complexes and free enzymes diffuse
at speed one for now. Write $D_s$ for the free substrate diffusivities
as a diagonal matrix and $\ell=r-c$.

Use relative free substrate deviations $y_i=\Delta S_i/w_i$. In the
dilute limit the equation is
\begin{equation}\label{eq:passive-dilute}
 W y_t=B^TT\left(
 \frac{1+y_i}{1+c^Ty}-\frac{1+y_{i+1}}{1+r^Ty}
 \right)_{i=0}^{n-1}+\mu D_s W y_{xx}.
\end{equation}
The stationary clamped-ratio calculation below uses only this equation
and the constraint $\langle w^Ty\rangle=0$, where brackets denote
spatial average. Its first-mode characteristic determinant is
\begin{equation}\label{eq:passive-pencil}
 \det\big(\lambda W+\mu D_s W+L(I-k\ell^T)\big).
\end{equation}

\begin{lemma}\label{lem:passive-lift}
Suppose \eqref{eq:passive-dilute} gives one of the indicated spectral
diagrams, a simple chemical conservation zero with nonzero diffusion
slope, and strict chemical stability on the mass tangent. Where
required, suppose also that its upper first-mode bifurcation is
nondegenerate and supercritical. The same conclusions hold for the
full chain for all sufficiently small $\delta>0$, with three
semisimple conservation zeros. We can first perturb zero occupancies
to small positive values, and finally decrease all complex
diffusivities slightly below one if $D_s\ge I$.
\end{lemma}

\begin{proof}
The two local enzyme totals obey independent heat equations. On
their pointwise fixed subspace use complex deviations
$v=(\Delta C,\Delta Q)/\delta$ and occupied substrate deviations
$x=Wy+\delta Uv$, where $Uv$ sums the two complexes attached to
each substrate, omitting missing coordinates. At spatial strength
$\mu$ the linear equations are
\begin{align*}
 x'&=B^TT(v_{C,i}/c_i-v_{Q,i+1}/r_{i+1})_i
       -\mu D_s x+\delta\mu(D_s-I)Uv,\\
 \delta v_C'&=2T\left(y_i-
    \frac{\sum_j v_{C,j}}{1-\mathbf1^Tc}-v_{C,i}/c_i\right)_i
    -\delta\mu v_C ,
\end{align*}
with the phosphatase equation obtained by using $y_{i+1}$, $r$ and
$v_Q$. At $\delta=0$ these last two equations give
$v_{C,i}/c_i=y_i-c^Ty$, $v_{Q,i+1}/r_{i+1}=y_{i+1}-r^Ty$,
yielding \eqref{eq:passive-pencil}. In the nonlinear stationary
equations the same elimination gives
$1+v_{C,i}/c_i=(1+y_i)/(1+c^Ty)$ and the corresponding reverse
expression, proving \eqref{eq:passive-dilute} at zero fast parameter.

For fixed positive occupancies each limiting fast block is the negative
of a positive diagonal times a symmetric positive definite matrix.
Substitution of $y=W^{-1}(x-\delta Uv)$ changes these blocks by
$O(\delta)$ aside from the shift $-\delta\mu I$. The resolvent at
$\delta(\lambda+\mu)$ is uniformly bounded for
$\operatorname{Re}\lambda\ge0$, $\mu\ge0$, by compactness on bounded
sets and inverse decay at infinity. Hence $\|v\|\le C\|x\|$ and
$|\lambda|+\mu\le C'(1+\delta\mu)$ for a closed right half-plane
root. No such root can escape. On compact sets elimination converges
analytically, including first derivatives, so all simple transverse
crossings persist with unchanged spectral counts in between. The
conservation zero at $\mu=0$ stays fixed with a nonzero slope of the
same sign. The two enzyme modes contribute $-\mu$ twice. Three
independent conservation laws give semisimplicity at zero.

At the upper cutoff the stationary bifurcation coefficient uses only
the critical vectors, the constrained mean response and the second
harmonic response. For each of these finitely many systems multiply
the fast equations by $\delta$ as above before eliminating them.
Their fast derivatives are invertible at zero fast parameter. The
constrained mean uses $\langle\mathbf1^Tx\rangle=0$. Thus the
stationary branch direction continues by ordinary finite-dimensional
implicit differentiation through cubic order. On the fixed integrated
mass space the noncritical spectrum is stable, and the crossing
direction persists, so supercriticality gives local exponential
stability for each fixed positive $\delta$ by the scalar reduction
in Section~\ref{sec:stationary-nonlinear}.

Perturbing occupancies in the reduced equation is regular because
only $1+c^Ty$ and $1+r^Ty$ occur in its denominators. In the full
system, after fixing positive $\delta$, a small change of diffusion
preserves the strict first-order splitting at zero by semisimple
spectral projection. Spectral continuity on compact sets, diffusion
dominance at infinity and continuity of the same three stationary
systems give the remaining claims.
\end{proof}

\subsection{Two sites}

Put $z=\lambda+\mu$, $u=\epsilon\mu$ and take $\epsilon>0$
sufficiently small. We give $D_s$ in the form $D_s W=W+\epsilon H$.
At two sites use
\[
 W=I,\quad H=\diag(0,0,1),\quad t=(1,1),\quad
 c=(3/4,0,0)^T,\quad r=(0,0,1/4-\epsilon/12)^T .
\]
The determinant \eqref{eq:passive-pencil} is
\[
 z^3+(3+\epsilon/12)z^2+\epsilon z/4
 +u(z^2+9z/4-1/2).
\]
Set $\mu=\epsilon S$, $\lambda=\epsilon l$, $Z=l+S$.
After division by $\epsilon^2$ the limit is
$3Z^2+Z/4-S/2$. As a polynomial in $l$ its linear term is positive
and the constant term is $S(3S-1/4)$. The simple conservation root
has slope $+1$ at $S=0$. The upper endpoint is
$\epsilon(1/12+O(\epsilon))$.

This scaled limit gives the full diagram.
At $\epsilon=0$ the nonzero chemical roots are strictly stable.
Bounded $S,l$ give polynomial convergence with derivatives, hence
persistence near the simple crossings and the conservation root.
For a closed right half-plane root $|z|\ge\mu$. A sequence with
$z\to0$ and $|z|/\epsilon\to\infty$ is impossible since division by
$z^2$ gives a nonzero limit. At bounded
nonzero $z$ use the scalar diffusion shift at $\epsilon=0$ and at
infinity use uniform diffusion dominance. This exhausts the possibilities.

\subsection{Three sites and a stabilizing cubic}

At the three-site double zero on the mass tangent, quadratic terms
can generate large mean and second harmonic corrections. We cancel
the leading quadratic term and tune the next term so that the mean
correction stays bounded.

Normalize $\mathbf1^Tw=1$ and define
\begin{align*}
 w&=(1,1,1,7)^T/10,\qquad h=(1,0,0,4)^T,\qquad
 H=\diag(h),\qquad D_s W=W+\epsilon H,\\
 c^0&=(0,8,12,0)^T/25,\qquad r^0=(0,0,0,3)^T/5,\\
 P&=I-\mathbf1w^T,\qquad v=Pk=k-(12/5)\mathbf1,\qquad
 V=w^T v^{\circ2}=26/25,\qquad v_2=v^{\circ2}-V\mathbf1.
\end{align*}
The superscript $\circ2$ denotes componentwise squaring.
In particular $h^Tv=0$. Let $U_{ij}=\mathbf1_{i>j}$ for
$0\le i\le3$, $0\le j\le2$, let $Ey=(y_1,y_2,y_3)^T$ and put
\[
 J_0=PU\diag(\tau,1,1)U^TP^TW,\qquad M=PUE,\qquad
 t=(1/\tau,1,1).
\]
Thus $LJ_0=WP$, $w^TJ_0=0$ and $J_0W^{-1}B^TT=PU$.
In this subsection $J_0$ always denotes this inverse on the
centered space, never a reaction Jacobian.

At $\epsilon=0$ choose $\tau=1043/12$. Write $\ell=r-c$ and
evaluate the following constants at $(c^0,r^0,\tau)$:
\begin{align*}
 \ell^Tv&=1,\qquad \ell^TJ_0 v=0,\qquad
 A=-\ell^TJ_0^2v=504469/300000,\\
 C&=(\ell^T\mathbf1)h^TJ_0v-\ell^TJ_0 W^{-1}Hv=471/125,\\
 a&=\ell^TJ_0v_2/2=931/6000,\qquad
 d=-(\ell^T\mathbf1)h^Tv_2/2=1/5,\\
 b&=\ell^TMJ_0v-[(r^Tv)r-(c^Tv)c]^TJ_0v=1017/1250 .
\end{align*}
Set $S_* =3C/(4A)$, $p=S_* C/8$, $q=C/8$, $X=S_*b$ and
\[
 c_1=c^0_1-X\epsilon/2,\qquad
 c_2=c^0_2+7X\epsilon/4,\qquad
 r_3=r^0_3-5p\epsilon^2/3.
\]
Thus $\ell^Tv=1-p\epsilon^2$.
Choose $\tau$ by $\ell^TJ_0v=q\epsilon$. This equation is affine in
$\tau$ with nonzero derivative at zero parameter, namely
$(12/5)(\ell^T\mathbf1)w_0^2$ at the stated base data.
All data remain admissible for small $\epsilon$.

\paragraph{Linear calculation.}
Up to a fixed positive factor the determinant in
\eqref{eq:passive-pencil} equals
\begin{equation}\label{eq:passive-determinant}
 z\det R\,(1-\ell^TR^{-1}v),\qquad
 R=I+zJ_0+\epsilon\mu J_0 W^{-1}H+
                  (\epsilon\mu/z)\mathbf1h^T ,
\end{equation}
where $z=\lambda+\mu$. The factor may depend on the data but is
independent of $z,\mu$. Indeed left multiplication of the pencil by
$J_0W^{-1}+\mathbf1\mathbf1^T/z$ gives $R-v\ell^T$.
The determinant of the multiplier is a positive constant over $z$,
by positive definiteness on the complement of the kernel of
$J_0W^{-1}$ and the rank-one update. The product in
\eqref{eq:passive-determinant} extends polynomially across $z=0$.
At zero parameter the factor after $z$ reduces by direct expansion to
\[
 \det(I+zJ_0)\big[1-\ell^T(I+zJ_0)^{-1}v\big]
 =\frac{7z^2(5215 z+144134)}{600000}.
\]
The remaining chemical root is therefore strictly stable. For
$|z|\ge\mu$ near zero the inverse series and $h^Tv=0$ give
\[
 1-\ell^TR^{-1}v
 =p\epsilon^2+q\epsilon z+A z^2-C\epsilon\mu
       +O((|z|+\epsilon)^3).
\]
Consequently at $\mu=\epsilon S$, $\lambda=\epsilon l$,
$Z=l+S$ the product in \eqref{eq:passive-determinant} divided by
$\epsilon^3$ tends to
\[
 Z(AZ^2+qZ+p-CS).
\]
Convergence holds coefficientwise, since the rescaled polynomials
have bounded degree and the expansion holds on an open set of
$(l,S)$ with $\operatorname{Re}l>0$, $S>0$. As a quadratic in $l$
the second factor has positive linear coefficient $2AS+q$ and
constant term $AS^2+(q-C)S+p$, with two simple positive zeros
$S_*/6$ and $S_*$. The conservation slope is $-1$ in the limit.
No unstable roots are missed, by the compactness argument at two
sites with division by $z^3$ instead of $z^2$. Thus the band is
detached and the upper cutoff is
$\mu_c=\epsilon(S_*+O(\epsilon))$.

\paragraph{A scalar stationary equation.}
Write $\xi=\log[(1+r^Ty)/(1+c^Ty)]$ and treat $\xi$ temporarily as
an imposed function of space. The stationary equations at
$\mu=\epsilon S$ amount to
\begin{align}
 Py&=PU(1-e^{-\xi})(\mathbf1+Ey)
       +\epsilon S(1+c^Ty)J_0(I+\epsilon W^{-1}H)y'',\nonumber\\
 w^Ty&=-\epsilon h^T(y-\langle y\rangle),\label{eq:passive-clamp}\\
 0&=\mathcal F(\xi):=\log(1+r^Ty)-\log(1+c^Ty)-\xi .\nonumber
\end{align}
Here the prime denotes a spatial derivative. The first equation follows
by multiplying the stationary equation by $1+c^Ty$ and applying
$J_0W^{-1}$. The second follows from the constancy of the
diffusion-weighted substrate sum under Neumann conditions and the
prescribed integrated mass. It also recovers the missing direction of
the first equation, since $(w+\epsilon h)^Ty''=0$.
For the Taylor coefficients through cubic order at the first mode,
the only harmonics needed have indices $0,1,2,3$. For fixed $\xi$
the linear part of the first two equations in $y$ on each such
harmonic is invertible at $\epsilon=0$. Thus the following expansions
are regular finite-dimensional differentiations. They require no
uniform inversion for arbitrarily large mode indices.

At zero parameter the clamped solution is
$g(\xi)=e^{k\xi}/(w^Te^{k\xi})-\mathbf1$, where exponentiation
is componentwise. The first two derivatives at zero are $v,v_2$.
For $a'=r,c$, set $\widehat a'=a'+(1-\mathbf1^Ta')w$.
Inserting $g$ in the logarithms gives a difference of logarithms of
moment generating functions for the two probability vectors
$\widehat r,\widehat c$. The differences of their second and third
central moments of $k$ at zero parameter are $0$ and
$G_3=-27/25$, respectively. Indeed $\widehat r^Tk-\widehat c^Tk
=\ell^Tv$, and direct summation gives the two centered differences.
Since the first-order variation $c'= (0,-2,7,0)^TX/4$ annihilates
$v$, the first derivative of the variance difference is
$-{c'}^Tv_2=2X$.

The linear term of $\mathcal F$ on mode $j$ is
\[
 -\epsilon^2 m_j(S)+O(\epsilon^3),\qquad
 m_j(S)=p+(q-C)Sj^2+A S^2 j^4,
\]
by \eqref{eq:passive-determinant} at $z=\mu j^2$ for $j>0$.
For $j=0$ it is exactly $-p\epsilon^2$.
The quadratic term of $\mathcal F$ is
\begin{equation}\label{eq:passive-Q}
 \epsilon\big[X\xi^2+Sa(\xi^2)''+Sb\xi\xi''
                 +d(\xi^2-\langle\xi^2\rangle)\big]+O(\epsilon^2).
\end{equation}
Here and below the error bounds are on coefficients of the indicated
degree. To check this formula, the correction to $g$ at order
$\epsilon$ through degree two in $\xi$ is
\begin{align*}
 &S J_0v\xi''+S J_0 v_2(\xi^2)''/2
   +S[(c^Tv)I+M]J_0v\,\xi\xi''\\
 &\hspace{35mm}-\mathbf1(h^Tv_2)(\xi^2-\langle\xi^2\rangle)/2 .
\end{align*}
Apply the differential of the logarithm difference at $g$, namely
$\ell^T-\xi[(r^Tv)r-(c^Tv)c]^T+O(\xi^2)$, and use
$\ell^TJ_0v=0$ at zero parameter. The cubic term before eliminating
the other harmonics tends to $G_3\xi^3/6$.

\paragraph{Direction of the branch.}
Use the coefficient $\alpha$ of $\cos x$ in $\xi$ as amplitude at
the exact upper crossing. The mean and second harmonic of $\xi$ at
order $\alpha^2$ have coefficients
\[
 H_0=O(1),\qquad
 H_2=\frac{d-4S_*a}{2\epsilon m_2(S_*)}+O(1).
\]
Indeed $X=S_*b$ cancels the leading mean forcing in
\eqref{eq:passive-Q}, and $m_0,m_2$ are positive. Returning these
two terms to the first harmonic using
$2\cos x\cos2x=\cos x+\cos3x$ gives its cubic coefficient in
$\mathcal F$ as $N+O(\epsilon)$, where
\[
 N=\frac{G_3}{8}+
 \frac{(d-4S_*a)(d-S_*a-3S_*b/2)}{2m_2(S_*)}
 =-\frac{12405146573053}{104507209794600}<0.
\]
The derivative of the first harmonic linear term with respect to $S$
is $-\epsilon^2 m_1'(S_*)+O(\epsilon^3)<0$. Thus the small stationary
branches lie below the upper cutoff. The amplitude is a valid local
coordinate since $y=v\xi+O(\epsilon\xi)+O(\xi^2)$ on the first
harmonic. Simplicity, reflection symmetry and the stable complement
give local exponential stability of both branches on the fixed mass
space as in Section~\ref{sec:stationary-nonlinear}. All amplitude neighborhoods may shrink with
$\epsilon$.

\begin{proof}[Completion of Theorem~\ref{thm:passive-contrast}]
Fix the site count and choose $\epsilon>0$ small enough for the
preceding sign tests and $10\epsilon<\eta$. In
Lemma~\ref{lem:passive-lift} first restore positive occupancies,
then fix a sufficiently small enzyme total $\delta>0$.
For any higher fixed site count append
edges one at a time as in Lemma~\ref{lem:block-limit}, with unit
diffusion on the added species before making the final strict passive
perturbation. The limiting extra blocks have eigenvalues
$-2,-2\pm\sqrt2$ before the spatial shift. The limiting conservation
splitting is unchanged, as the right kernel has zero added components.
The face with no added species is invariant in the limit, so the
stationary cubic calculation on the base block is unchanged as well.
The strict gaps near zero, on compact sets away from the crossings
and in the diffusion tail persist for small positive embedding
parameter. Finally decrease all complex speeds to $1-\nu$ for
$\nu>0$ small enough to preserve these gaps and keep the contrast
at most $(1+10\epsilon)/(1-\nu)<1+\eta$. Scalar diffusion cannot
destabilize any mode of a chemically stable equilibrium because
the spectrum shifts strictly left. The one- and two-site exclusions
in Propositions~\ref{prop:one-site} and~\ref{prop:two-site} give the two necessary site counts.
\end{proof}

\part{Counting bands and prescribing their endpoints}
\section{Separated bands with two diffusivities}
\label{sec:unbounded-band-capacity}

We now allow the complexes to outrun the free enzymes. This gives
two ways to produce many bands. Here we prescribe their upper
cutoffs by coupling three-site blocks through the two free enzymes.
In Section~\ref{sec:terminal-stationary-bands} we give up control of
the cutoffs to obtain more bands at the same site count.

Write $s>0$ for the scalar spatial strength in~\eqref{eq:dispersion},
reserving $q_i$ for the edge fluxes. A matrix is \emph{positive-stable}
when all its eigenvalues have strictly positive real parts.

\paragraph{The shared-enzyme transfer.}
Put all substrate and complex coordinates first, writing them as $x$, and
write $e=(K,F)^T$.  Let $C$ be the $2\times(3n+1)$ matrix summing kinase
and phosphatase complexes separately.  Introduce auxiliary positive reciprocals $\eta$, as in
\eqref{eq:closure} for general $n$. We call $1/\eta_j$ the capacity
of species $j$ and later set $h_j=\eta_j D_{jj}$. For the auxiliary
Jacobian $J(\eta,v)$ conservation gives the exact block form
\begin{equation}\label{eq:unbounded-enzyme-block}
 J(\eta,v)=\begin{pmatrix}A&B\\-CA&-CB\end{pmatrix},
 \qquad \boldsymbol1^TA=0,\quad\boldsymbol1^TB=0.
\end{equation}
With free enzyme concentrations fixed, the remaining reactions are
first order. The matrix $A$ has nonnegative off-diagonal entries and
its directed graph is strongly connected because each neighboring
substrate pair communicates in both directions through complexes.
Thus for $t>0$ the matrix $\exp(tA)$ is strictly positive and
column-stochastic. Perron--Frobenius gives a simple zero of $A$ with
positive right vector $\pi$, normalized by $\boldsymbol1^T\pi=1$,
and all other eigenvalues strictly in the left half-plane.
In this network
$\pi$ is proportional to the capacities $1/\eta_j$ of the substrate and
complex species, since every edge is balanced at these concentrations
and the prescribed free enzyme levels.
Define
\begin{equation}\label{eq:unbounded-transfer}
 H(z)=C(zI-A)^{-1}B,\qquad z>0.
\end{equation}
The zero pole is removable because $\boldsymbol1^TB=0$.  Consequently
$H$ is a real rational matrix, continuous on $[0,\infty)$, with
$H(z)\to0$ as $z\to\infty$.  Block elimination gives
\begin{equation}\label{eq:unbounded-determinant-return}
 \det(zI-J(\eta,v))
 =z^2\det(zI-A)\det(I_2+H(z)).
\end{equation}
Indeed, $I+A(zI-A)^{-1}=z(zI-A)^{-1}$ gives the Schur complement
$z(I_2+H(z))$. The other factors are positive for $z>0$, so the
last determinant determines the sign and all positive roots with
their multiplicities.

\paragraph{Returning to physical diffusion.}
For the connected chain choose $0<\delta<1$ and put
\[
 D_\delta=\diag(I_{3n+1},\delta I_2),\qquad
 h_j=\eta_j(D_\delta)_{jj}
\]
with free enzymes ordered last. The physical equilibrium is
$c_j^*=1/h_j$, so each free enzyme concentration is its auxiliary
capacity divided by $\delta$. The physical reaction
Jacobian is $J(h,v)=J(\eta,v)D_\delta$, so
\begin{equation}\label{eq:unbounded-slow-enzyme-dispersion}
 L_\delta(s)=J(h,v)-sD_\delta
 =\begin{pmatrix}A-sI&\delta B\\-CA&-\delta(CB+sI)\end{pmatrix}.
\end{equation}
Thus $\det L_\delta(s)=\det(D_\delta)\det(J(\eta,v)-sI)$.
\paragraph{Homogeneous and long-wave stability.}
At $s=0,\delta=0$, the change of variables
$(x,e)\mapsto(x,e+Cx)$ transforms the reaction matrix to
$\diag(A,0_2)$.  It has precisely three semisimple zeros and a Hurwitz
complement.  Conservation retains the three zeros as $\delta>0$ varies,
and spectral continuity keeps the complementary eigenvalues stable for
small $\delta$.  The rank is always $3n$, since $A$ already has rank
$3n$ and all reaction columns lie in the $3n$-dimensional stoichiometric
space.  Thus the three zeros remain semisimple, the image of the reaction
Jacobian equals the mass-leaf tangent, and its restriction there is
Hurwitz.

For the remaining uniform limit $s\downarrow0$, use a spectral parameter
$z$.  The exact enzyme Schur factor of
$zI-L_\delta(s)$ is
\begin{equation}\label{eq:unbounded-dynamic-schur}
 S(z,s)=z[I_2+\delta H(z+s)]+\delta s[I_2+H(z+s)].
\end{equation}
The factor $\det((z+s)I-A)$ supplies the exact eigenvalue $z=-s$,
with eigenvector $(\pi,0)$.  For the other two eigenvalues put $z=s\rho$.
The removable extension of $H$ gives
\[
 s^{-1}S(s\rho,s)\longrightarrow
 \rho[I_2+\delta H(0)]+\delta[I_2+H(0)].
\]
The other two conservation slopes are therefore the eigenvalues of
\[
 -\delta[I_2+\delta H(0)]^{-1}[I_2+H(0)].
\]
If $I_2+H(0)$ is positive-stable, both slopes have negative real
parts for sufficiently small $\delta>0$. Semisimplicity then gives
stability for all sufficiently small $s>0$. The tail is stable
because $D_\delta$ is positive diagonal.

\subsection{Simultaneous stationary crossings}
\label{sec:stationary-simultaneous-crossings}

We tune each band almost to the point where it disappears.
This keeps the band narrower than
the gap between neighboring Neumann strengths even at high frequencies.

\begin{theorem}[Prescribing separated modes]\label{thm:stationary-simultaneous-crossings}
For each $m\ge1$ there is $r_m\in(0,1)$ with the following property.
Let $k_1>\cdots>k_m\ge1$ be integers with $k_{j+1}/k_j<r_m$ for
$j<m$.  There is a connected distributive chain on $n=4m-1$ sites
with a single shared kinase and phosphatase, positive mass-action
rates and a positive equilibrium.  Give all substrates and complexes
diffusivity one and both free enzymes diffusivity $\delta\in(0,1)$.
The data, including $\delta$, can be chosen real algebraic.
Write $J$ for the physical reaction Jacobian and $D_\delta$ for this
diagonal diffusion matrix.  Then
\begin{enumerate}
\item $J$ has three semisimple conservation zeros and is Hurwitz
on the tangent space at fixed masses.
\item For $s>0$ the instability set of $J-sD_\delta$ is precisely
the disjoint union of $m$ intervals
\[
 (a_j,k_j^2),\qquad (k_j-1)^2<a_j<k_j^2 .
\]
Inside each, one simple real eigenvalue is positive and the rest
are strictly stable. At each endpoint there is a simple transverse
zero with strictly stable complement. Away from the closed
intervals the matrix is Hurwitz.
\item On $(0,\pi)$ with Neumann conditions and diffusion multiplier
$\mu=1$, the fixed-mass linearization has precisely the $m$ critical
cosines of indices $k_j$, with a strictly stable complement.
Each growth rate decreases through zero as $\mu$ increases.
The $m$ growth rates are independent local coordinates under $m$
kinetic variations preserving the equilibrium, masses and diffusion.
\end{enumerate}
\end{theorem}

For example, the eleven-site case gives modes $1,N,N^2$ for every
sufficiently large integer $N$. The theorem concerns the spectrum.
Stability of mixed nonlinear branches requires further information.

\begin{proof}
We tune the upper cutoffs before connecting the modules, then restore
the missing edges and finally choose the free-enzyme diffusivity.

\emph{The clamped transfer.}
On edge $i$, kinase binds $S_i$ to form $C_i$, and phosphatase binds
$S_{i+1}$ to form $Q_{i+1}$. The respective dissociation fluxes are
$p_i,q_i$ and each catalytic flux is $t_i$, producing the opposite
substrate and releasing the enzyme. Association fluxes are thus
$p_i+t_i,q_i+t_i$. Write $v$ for these flux data.
Use the capacities, block order and transfer in
\eqref{eq:unbounded-enzyme-block}--\eqref{eq:unbounded-transfer}.

\emph{A seed with a movable quadratic contact.}
Use three edges with
\[
 p=(100,10,1),\quad q=(1/10,1/10,1/10),\quad t=(1/100,1,10).
\]
In the order $(S_0,\ldots,S_3,K,F,C_0,\ldots,C_2,Q_1,\ldots,Q_3)$
the capacities are
\[
 (100,10,10,1/100,\ 10,1,\ 100,10,10,\ 100,1/100,10).
\]
In particular the free phosphatase capacity is one. For this seed
put $M=H(0)$ and define
\[
 d=\det(zI-A)/z,\quad T=d\operatorname{tr}H,\quad
 U=d\operatorname{tr}((\operatorname{adj}M)H),\quad V=d\det H .
\]
The following finite arithmetic is replayed by
\path{code/stationary_simultaneous_crossings.py}.
The polynomials $d,T,U$ have degrees $9,8,8$ and every coefficient
is positive. The degree-seven polynomial $V$ has ascending signs
$+,+,-,+,+,+,+,+$ and $V(1/5)<0$.
For a direct recipe compute $M=C(\pi{\boldsymbol 1}^T-A)^{-1}B$.
For $P=I+bM$ use the determinant identity
\begin{align*}
 p_b(z,w)&=d\det(P+wH(z))\\
 &=\det(P)\det(zI-A+wBP^{-1}C)/z\\
 &=d\det(P)+w(T+bU)+w^2V .
\end{align*}
The half-difference at $w=\pm1$ gives $T$ at $b=0$ and $T+U$
at $b=1$. The half-sum less $d\det(P)$ gives $V$ at either load.
The constant coefficients give $\operatorname{tr}M,\det M>0$,
so $\det P>0$ for all $b\ge0$.

Fix such a $b$. For every $w\ge0$ the trace of $P+wH(z)$ is
positive for $z\ge0$. As a function of $x=\log z$,
$e^{-2x}p_b(e^x,w)$ has strictly positive second derivative.
Indeed all exponential coefficients except possibly the constant
are strictly positive. The function tends to infinity at both ends,
uniformly for $w$ in bounded intervals. Its minimum is continuous
in $w$, positive at zero and eventually negative by $V(1/5)<0$.
At the first zero of the minimum we obtain a unique contact
$(t_*,w_*)$, with $t_*=e^x>0$ and $w_*>0$. Everywhere else in $z$
the determinant at $w_*$ is positive. At the contact $V(t_*)<0$
and $\partial_w p_b<0$, since the quadratic in $w$ has positive
constant and linear terms. Thus the minimum remains negative for
larger $w$. Division by $d$ preserves the negative weight derivative
and strictly positive second log derivative at this double zero.

\emph{Tuning the disconnected chain.}
Place module $j$ on substrate indices $4(j-1)$ through $4(j-1)+3$.
Multiply its substrate and complex capacities by $w_j>0$ and its
internal fluxes by $w_j\sigma_j>0$. Keep one shared enzyme pair
at the seed capacities. The clamped blocks become $\sigma_j A$
and $w_j\sigma_j B$, so the matrix entering the stationary determinant
before inserting separator edges is
\[
 F_0(s)=I+\sum_{i=1}^m w_i H(s/\sigma_i).
\]
Its trace is positive. Put $s_j=k_j^2$, $u_j=\log(s_j/\sigma_j)$,
$\rho_j=k_{j+1}/k_j$ for $j<m$ and
$G_j(x)=\det F_0(s_j e^x)$. The equations
\[
 G_j(0)=0,\qquad G_j'(0)=\tau\qquad(1\le j\le m)
\]
extend analytically to $\rho=0$. Indeed the argument of the $i$th
transfer is $e^{x+u_i}s_j/s_i$. For $i<j$ the ratio is a product of
squared $\rho$'s and for $i>j$ its reciprocal is such a product.
The rational transfer is regular at zero and infinity.
At $\rho=0$ this gives
\[
 G_j(x)=\det(I+b_j M+w_j H(e^{x+u_j})),\qquad
 b_j=\sum_{i<j} w_i .
\]
At $\tau=0$ solve successively by the contacts just proved, taking
$w_j=w_*$ and $u_j=\log t_*$ for load $b_j$.
The Jacobian in pairs $(w_j,u_j)$ is block lower triangular.
Each diagonal block has first row $(\partial_{w_j}G_j(0),0)$ with
negative first entry and bottom right entry $G_j''(0)>0$.
The analytic implicit function theorem supplies positive weights and
finite $u_j$ for all sufficiently small $(\rho,\tau)$.

Fix small neighborhoods $|x|<c$ where $G_j''>0$ persists.
For small positive ratios the neighborhoods in $s$ are disjoint.
Outside them $\det F_0(s)$ stays strictly positive for all sufficiently
small $(\rho,\tau)$. Otherwise, along a sequence tending to $(0,0)$
with offending strengths $s$, pass to limits of every $s/s_j$ in
$[0,\infty]$. At most one limit is positive and finite. With none,
the limiting determinant is $\det(I+bM)>0$ for a sum $b$ of the
earlier weights. With one, it is the corresponding single contact
determinant at $|x|\ge c$, also positive.

\emph{Independent variations at fixed capacities.}
Evaluate
\[
 \Delta(\rho,\tau)=
 \det\left[\left.\frac{\partial\,\det F_0(s_j)}
                 {\partial\log\sigma_i}\right|_{w\ \mathrm{fixed}}
     \right]_{j,i=1}^m
\]
at the tuned parameters. This is analytic by the same extension,
since the partial derivative is $-\partial_{u_i}$ before substitution.
At $\rho=0$ only the current transfer has scale dependence and
$\Delta(0,\tau)=(-\tau)^m$. Fix one small $\tau_0>0$.
After reducing $r_m$, $\Delta(\rho,\tau_0)\ne0$ whenever all
ratios are below $r_m$. Now fix the integers. Analyticity in $\tau$
gives arbitrarily small positive rational $\tau$ with $\Delta\ne0$.

For such $\tau$, strict convexity near each $x=0$, positive values
at $\pm c$ and the positive slope at zero give exactly one further
root in $(-c,0)$. It is simple and tends to zero as $\tau\downarrow0$
by uniqueness of the minimum at $\tau=0$. Choose $\tau$ small enough
that every resulting lower cutoff exceeds $(k_j-1)^2$. Thus the
widths can accommodate even small relative gaps between adjacent
lattice strengths.

\emph{Restoring all separator edges.}
On the missing edges set $p_i=q_i=t_i=\varepsilon$ and both complex
capacities equal to $\varepsilon$. Write $A_\varepsilon,B_\varepsilon$
for the resulting clamped blocks, $H_\varepsilon$ for their transfer
and $F_\varepsilon=I+H_\varepsilon$. At $\varepsilon=0$ each
separator complex has diagonal entry $-2$, vanishing input and finite
output. Thus the limiting clamped block is triangular by blocks and
for $s>0$ the transfer extends analytically with $I+H_0(s)=F_0(s)$.
Keep the weights fixed. By $\Delta\ne0$ the scales alone can now be
retuned analytically so that $\det F_\varepsilon(s_j)=0$ for every
$j$. The scale Jacobian stays nonsingular. Simple zeros, their
crossing directions, the strict lattice inequalities and trace
positivity persist on compact positive strength intervals by
$C^1$ convergence. At infinity the transfer is uniformly $O(1/s)$
because the blocks remain bounded.

It remains to exclude extra roots approaching zero with the connector.
For $\varepsilon>0$ solve
\[
 -A_\varepsilon X_\varepsilon=B_\varepsilon,\qquad
 {\boldsymbol 1}^T X_\varepsilon=0 .
\]
The matrices $X_\varepsilon$ are bounded. Indeed for a free-enzyme
increment $(\Delta K,\Delta F)$ put $e=\eta_K\Delta K$,
$f=\eta_F\Delta F$. Give $S_i$ relative increment $z_0+i(e-f)$
and both complexes of edge $i$ relative increment $z_0+(i+1)e-if$.
These solve the clamped balances because each binding pair has the
relative increment of its complex and the catalytic currents on each
edge have equal increments. Choose $z_0$ by zero total substrate
increment, subtracting the capacity-weighted mean of the other terms.
This is bounded and gives precisely $X_\varepsilon$ applied to the
increment.

Every vector in $\ker A_0$ vanishes on separator complexes and is a
linear combination of the individual stationary vectors normalized
to unit substrate total. They all have identical images under $C$
because the module capacities differ only by a common factor within
each module. Thus $C$ kills $\ker A_0\cap\ker{\boldsymbol 1}^T$.
Any limit of $X_\varepsilon$ differs from the stacked module
responses of individual zero total, extended by zeros at separators,
by columns in this intersection. Hence
$CX_\varepsilon\to(\sum_i w_i)M$. Moreover
\[
 H_\varepsilon(s)=CX_\varepsilon-CY,\qquad
 Y=s(sI-A_\varepsilon)^{-1}X_\varepsilon .
\]
The scaled resolvent is column stochastic, being the integral of
$e^{tA_\varepsilon}$ against $s e^{-st}\,dt$ over $t\ge0$.
Consequently $Y$ is bounded with zero column sums.
Since $A_\varepsilon Y=s(Y-X_\varepsilon)$, every joint limit as
$(s,\varepsilon)\to(0,0)$ has columns in the same intersection.
Thus $F_\varepsilon(s)\to I+(\sum_i w_i)M$ jointly, with positive
trace and determinant. This proves the claimed sign control on the
entire strength axis. Fix a sufficiently small rational
$\varepsilon>0$.

\emph{Return to the physical spectrum.}
Use \eqref{eq:unbounded-slow-enzyme-dispersion} with the connected
data. Divide each reaction flux by its equilibrium reactant monomial
to recover positive rates. The homogeneous argument above gives three
semisimple zeros and stability at fixed masses. For $s>0$ any spectral
root $z$ with $\operatorname{Re}z\ge0$ must make the Schur matrix
$S(z,s)$ in \eqref{eq:unbounded-dynamic-schur} singular, since the
clamped factor is invertible. Here $H=H_\varepsilon$.
The transfer is bounded by some $L$ on the closed right half-plane,
including the removable pole at zero. Applying $S$ to a unit
null vector gives, for $\delta L<1$,
\[
 |\lambda|\le(1+L)/(1-\delta L),\qquad \lambda=z/(\delta s).
\]
Along any sequence $\delta\downarrow0$ we can therefore pass to
limits of $\lambda$ and $s\in[0,\infty]$. The scaled matrix
$S/(\delta s)$ tends to $\lambda I+F_\varepsilon(s)$, taking
$F_\varepsilon(\infty)=I$ since $\operatorname{Re}(s+z)\ge s$.
Neither end of the strength axis allows a right-half-plane root.
At an interior strength positive trace excludes all such limiting
roots except the simple positive root where the determinant is
negative, or the simple zero at a cutoff.

Each allowed root continues uniquely and remains real by the implicit
function theorem in $(s,\delta)$. At a cutoff the scaled determinant
at $\lambda=0$ equals $\det F_\varepsilon(s)$ exactly, and its
$\lambda$ derivative tends to $\operatorname{tr}F_\varepsilon(s)>0$.
The continued root therefore crosses transversely, positive on the
negative determinant side. These local conclusions hold for all
strengths for sufficiently small $\delta>0$. Otherwise a sequence
of exceptions would have a limiting strength. Missing positive
roots contradict local continuation at an interior band point or
cutoff, and extra roots contradict the preceding bound and uniqueness.
Fix such a rational $\delta<1$.

At $\mu=1$ the strengths are $k^2$ for $k\ge1$. Exactly the upper
cutoffs are attained. Their slopes in $\mu$ have the signs of the
upper slopes in $s$, since $s=\mu k^2$. The symmetric part of
$J-k^2D_\delta$ is bounded above by
$(\|(J+J^T)/2\|-k^2\delta)I$, giving a uniform gap in the tail.
Implicit differentiation of the scaled determinant at each zero
multiplies the corresponding row of the retuned scale Jacobian by
a nonzero scalar to give the physical growth-rate derivative.
This proves independent unfolding. Changing the internal flux
scales preserves each balance and leaves the concentrations fixed.

Finally the disconnected tuning equations in $(w_j,\sigma_j)$,
including the log-strength derivatives $s_j\partial_s$, are rational
over the rationals. Their Jacobian remains nonsingular under the
change from $u_j$ to $\sigma_j$. The connected retuning equations
are likewise rational over the field of the first solution and have
nonsingular Jacobian. In each step the coordinates are algebraic
over the coefficient field. Indeed, if the generated field had a
nonempty transcendence basis, differentiation in one basis variable
would extend to the algebraic extension by implicit differentiation
of minimal polynomials in characteristic zero. Applied to the
equations it would annihilate every coordinate by nonsingularity,
contradicting derivative one on that variable. This proves the data
assertion.
\end{proof}

\subsection{What survives rational approximation?}

\begin{theorem}[At least $m$ instability intervals with two diffusivities]
\label{thm:unbounded-diffusion-components}
For every integer $m\ge1$, the sequential distributive network with
$n=4m-1$ sites admits positive rational mass-action rate constants, a
positive rational homogeneous equilibrium, and positive rational diagonal
diffusion $D$ using only two diffusivities. All substrate and complex
species share one value and the free enzymes share the other.
For the resulting reaction Jacobian $J$ the following properties hold.
\begin{enumerate}[label=(\roman*)]
\item The homogeneous reaction Jacobian is Hurwitz on its three-mass
      stoichiometric tangent space, with exactly three semisimple
      conservation zeros.
\item $J-sD$ is Hurwitz for all sufficiently small $s>0$ and all
      sufficiently large $s$.
\item The open set
      $\{s>0:\max\operatorname{Re}\spec(J-sD)>0\}$ has at least $m$ distinct
      bounded connected components.  Each selected component contains a
      point with exactly one simple positive real eigenvalue and otherwise
      strictly stable spectrum.  Successive selected components are
      separated by open Hurwitz neighborhoods.
\item $\det(J-sD)=0$ has at least $2m$ distinct positive solutions.
\end{enumerate}
\end{theorem}

\begin{proof}
Choose the integers in Theorem~\ref{thm:stationary-simultaneous-crossings}
successively from the smallest upward, with the required separation.
Take one interior sample in each band and each gap, including both
outside gaps. At the samples the spectra are strictly separated from
the imaginary axis. In each band the unique positive eigenvalue is
simple and remains real under small real perturbations. The sign of
$\det(sD-J)$ therefore alternates along the samples.

Perturb the capacities and independent steady fluxes to positive
rationals, preserving the balance equations by reconstructing the
association fluxes. Take the rational $\delta$ in that proof small enough for the slope
test above, and keep it fixed.
Stability on the mass tangent and the signs at the finitely many
samples persist. So do the strictly negative real parts of the
conservation slopes, since $H(0)$ depends continuously on the connected
data by inversion on the zero-sum subspace. This retains both stable
tails. The intermediate value theorem gives a stationary root between
each consecutive pair of samples. Each stable sample has a stable
neighborhood, separating the selected unstable components. Finally,
division by the reactant monomials gives rational rate constants.
\end{proof}

\section{One new stationary band per additional site}
\label{sec:terminal-stationary-bands}

Adding a slow terminal edge introduces a new scale of spatial
strengths. We arrange for two new zeros on each intermediate
scale. The resulting count $n-2$ is sharp within the successive
limits of Proposition~\ref{prop:terminal-stationary-optimal}.
For general data Proposition~\ref{prop:four-positive-stationary-coefficients}
gives the upper bound $\lfloor(3n-4)/2\rfloor$ for bands with
distinct stationary endpoints.

\begin{theorem}[One band per added site]\label{thm:terminal-stationary-bands}
For every $n\ge3$ the sequential distributive chain has positive
rational mass-action data and positive rational diagonal diffusion
with exactly $n-2$ disjoint bounded intervals of instability, separated
from zero and from each other. In each interval just one eigenvalue
is unstable, real and simple. At each endpoint a simple eigenvalue
crosses zero transversely and all other eigenvalues have negative real
part. At all remaining positive strengths the spectrum is strictly
stable. The homogeneous equilibrium is stable on the fixed-mass tangent.
\end{theorem}

\begin{proof}
On edge $i$, $0\le i<n$, take the reactions
\[
 S_i+K\rightleftharpoons C_i\longrightarrow S_{i+1}+K,\qquad
 S_{i+1}+F\rightleftharpoons Q_{i+1}\longrightarrow S_i+F
\]
with steady fluxes $(2a_i,a_i,a_i)$ for each triple. Call the auxiliary
steady concentrations of $S_j,C_i,Q_{i+1}$ their capacities
$s_j,c_i,r_i$, respectively. First clamp both free enzymes. The
substrate and complex Jacobian $A$ is a column Markov generator.
Its directed graph is strongly connected and the capacity vector
$b$ is stationary, by flux balance. Thus its zero is simple and the
restriction to vectors of sum zero is strictly stable. This includes
the initial single vertex $S_0$.

Let $\widetilde B$ denote the forcing of these species by unit
\emph{relative} changes of the two free enzymes. Its columns sum to
zero. Let $C$ have rows summing the kinase and the phosphatase
complexes separately. Define
\[
 R(z)=C(zI-A)^{-1}\widetilde B,\qquad
 \Phi(z)=E+R_{11}(z),\qquad E=\tfrac12 .
\]
The inverse acts on vectors of sum zero, including at $z=0$.
In particular $R$ is rational and bounded on the closed right
half-plane and vanishes at infinity. We first construct $2n-4$
simple positive zeros of $\Phi$ and exclude additional ones.

\paragraph{Static response.}
On a prefix with $k$ edges write
\[
 T=\sum_{j=0}^k s_j+\sum_{i<k}(c_i+r_i),\qquad
 L=\sum_{i<k}c_i,\qquad
 \beta=\frac{\sum_{j=0}^k j s_j+\sum_{i<k}(i+1)(c_i+r_i)}{T}.
\]
For forcing $(1,0)$ write the response in relative coordinates
$X_j,Y_i,W_i$ by dividing each concentration increment by its capacity.
At zero strength the complex balances give $Y_i=1+X_i$ and
$W_i=X_{i+1}$. Zero net catalytic flux across each cut gives
$Y_i=W_i$. Vanishing total substrate increment therefore yields
\[
 X_j=j-\beta,\qquad Y_i=W_i=i+1-\beta,\qquad
 P:=\Phi(0)=E+\sum_{i<k} c_i(i+1-\beta).
\]
In particular $0\le\beta\le k$.

\paragraph{Appending one slow edge.}
Use new capacities $c,r,S$ for $C_k,Q_{k+1},S_{k+1}$ and
flux parameter $a=a_k$. At $z=a\zeta$ put
$y=Y_k$, $w=W_k$, $v=X_{k+1}$. The three new rows are exactly
\[
 (2+\zeta c)y=2(1+X_k),\qquad (2+\zeta r)w=2v,\qquad
 (2+\zeta S)v=y+w .
\]
Consequently $v=V y$ and the new substrate and complexes together
contribute $U y$ to the total increment, where
\[
 V=\left(2+\zeta S-\frac{2}{2+\zeta r}\right)^{-1},
 \qquad U=c+\left(S+\frac{2r}{2+\zeta r}\right)V .
\]
For fixed $\zeta\ge0$ as $a\downarrow0$ the old relative response
approaches its static value plus a common shift $x$. Conservation
gives $Tx=-Uy$. Writing $D=k+1-\beta$ and $\rho=L/T$, we obtain
\[
 y\longrightarrow \frac{D}{1+\zeta c/2+U/T},
 \qquad
 \Phi_{\rm new}(a\zeta)\longrightarrow
 \Psi_r(\zeta):=P+D\,\frac{c-\rho U}{1+\zeta c/2+U/T}.
\]

We justify the limit and the count of zeros across scales. Write the
old absolute increment as $p+bx$ with $\boldsymbol1^Tp=0$ and use
the projection $\Pi=I-b\boldsymbol1^T/T$. The exact old equations
reduce to $Tx=-Uy$ and
\[
 (zI-A)p=\widetilde B(1,0)^T+
 a\Pi e_{S_k}\big[-2(1+X_k)+y+w\big],
\]
where $e_{S_k}$ is the old terminal coordinate vector. The discarded
row follows by summing all rows, with conservation imposed also at
zero. At $a=0$ and bounded $\zeta$ the projected equation fixes $p$
uniquely and the remaining scalar denominator $1+\zeta c/2+U/T$ is
positive. Smooth inversion gives local $C^1$ convergence in $\zeta$.
If instead $a\to0$ and $\zeta\to\infty$, the bound $V\le1$ gives
$U\le c+S+r$ and
\[
 |x|+|y|+|w|+|v|\le
 M(1+|X_k|)/(1+\zeta).
\]
The old restricted resolvent is uniformly bounded for $z\ge0$.
Hence $p$ differs from its old response at $z$ by at most
$M'a(1+|X_k|)$. Since $X_k=p_{S_k}/s_k+x$, these estimates bound
$X_k$ uniformly along the sequence. Thus
$\Phi_{\rm new}(z)-\Phi_{\rm old}(z)\to0$ in this regime. Near any
fixed $z>0$ the convergence is $C^1$ by the same equations written
with $a/z$ as parameter.

It follows that the positive zero counts add whenever the old
response and $\Psi_r$ have only simple positive zeros and neither
vanishes at zero. Indeed each zero persists uniquely on its own
scale. Any extra zeros along $a\downarrow0$ would have a subsequence
with either bounded $\zeta$, or $\zeta\to\infty$ and a limiting
$z\in[0,\infty]$. The limits just proved exclude each possibility,
using $\Phi_{\rm old}(\infty)=E$. The sign at zero becomes that of
$\Psi_r(0)$.

\paragraph{Choosing the capacities.}
We may first count the zeros at $r=0$. In fact $\Psi_r\to\Psi_0$
in $C^1$ on compact intervals and $\Psi_r-P=O((1+\zeta)^{-1})$
uniformly for $0\le r\le1$ with $c,S$ fixed. The formula becomes
\[
 \Psi_0(\zeta)=P+D
 \frac{c(1-\rho)(1+\zeta S)-\rho S}
 {(1+\zeta c/2)(1+\zeta S)+[c(1+\zeta S)+S]/T}.
\]
The denominator is positive and the combined numerator is quadratic
with leading coefficient $PcS/2$. In each step below we choose
$c,S$ first, then $r>0$ sufficiently small and finally $a>0$
sufficiently small. All choices can be rational.

Start with $s_0=1$, $c_0=1$ and $s_1=1$. At this first extension
$P=E$ and $\rho=0$, so no zero occurs and the static sign is positive.
For every subsequent extension $k\ge1$ we have
\[
 \lim_{S\to\infty}\Psi_0(0)=P-DL
 =E-\sum_{i<k}(k-i)c_i<0 .
\]
For $k=1$ take $c=1$ and $S$ sufficiently large. Since
$\Psi_0(\infty)=P>0$, exactly one simple positive zero occurs and
the new static sign is negative. Require also $S>(k+1)(L+c)$.

For $2\le k\le n-1$ the input prefix has $P<0$ and $s_k>kL$.
Since $P\ge E-kL$, $D\ge1$ and $T-L\ge s_k$, we may choose $c$
so large that
\[
 B_c:=P+D\frac{c(1-\rho)}{1+c/T}>0 ,
 \qquad \lim_{c\to\infty} B_c=P+D(T-L)>0 .
\]
If $k<n-1$, take $S$ large. Then $\Psi_0(0)<0$ while
$\Psi_0(S^{-1/2})\to B_c>0$ and $\Psi_0(\infty)=P<0$.
There are exactly two simple positive zeros. Again require
$S>(k+1)(L+c)$, preparing the next step. For $k=n-1$ take $S$
small instead. Now $\Psi_0(0)\to B_c>0$ as $S\downarrow0$, so
exactly one simple positive zero occurs. In total the count is
$1+2(n-3)+1=2n-4$. Both extreme signs are positive.

\paragraph{Restoring the enzymes and the full spectrum.}
Take auxiliary free-enzyme reciprocals $(1/E,\nu)$ and put
\[
 B=\widetilde B\operatorname{diag}(1/E,\nu),\quad
 H(z)=R(z)\operatorname{diag}(1/E,\nu),\quad F(z)=I+H(z).
\]
At $\nu=0$, $\det F=\Phi/E$ and $F_{22}=1$. By boundedness, decay
and local smooth convergence, for small rational $\nu>0$ the same
simple positive zero count and extreme signs hold and $F_{22}>1/2$
on the nonnegative axis. Choose rational $\kappa>0$ sufficiently
small that $G=\operatorname{diag}(\kappa,1)$ satisfies
$\operatorname{tr}(F(s)G)>0$ everywhere on that axis.

Use physical diffusion $\mathcal D=\operatorname{diag}(I,\delta G)$
and physical reciprocal concentrations equal to the auxiliary ones
multiplied componentwise by the diffusion entries. Divide each steady
flux by its physical reactant monomial to obtain the rate constant.
Conservation of the two enzyme totals and the column scaling of the
mass-action Jacobian give
\[
 J=\begin{pmatrix}A&B\\-CA&-CB\end{pmatrix}\mathcal D .
\]
At $\delta=0$, passing from free to total enzyme increments gives
$\operatorname{diag}(A,0_2)$. The three independent conservation
rows retain all three zeros for small positive $\delta$, with the
remaining spectrum strictly stable. The fixed-mass tangent then
equals the stable subspace.

For $s>0$ and $\operatorname{Re}\lambda\ge0$, elimination of the
clamped coordinates in $\lambda I-J+s\mathcal D$ leaves
\[
 \lambda[I+\delta H(s+\lambda)G]+\delta s F(s+\lambda)G .
\]
Apply the compactness argument of
Theorem~\ref{thm:stationary-simultaneous-crossings} with $H$ replaced
by $HG$ in the first term and $F$ by $FG$ in the second.
Indeed, with $M$ bounding $\|HG\|$ on the closed right half-plane,
any root satisfies $|u|=|\lambda/(\delta s)|\le
(\|G\|+M)/(1-\delta M)$ for $\delta M<1$. The limiting matrix
after division by $\delta s$ is $uI+F(s)G$ on $[0,\infty]$,
with $F(\infty)=I$. The matrix $F(s)G$ has positive trace
everywhere and positive determinant at both extremes.
At $u=0$ the scaled determinant is exactly $\det(F(s)G)$ for
every $\delta>0$, and its $u$ derivative at a cutoff tends to
$\operatorname{tr}(F(s)G)>0$. Thus the same continuation gives one
simple positive root precisely where $\det F<0$, with transverse
crossings and stable complement. Choose any sufficiently small
rational $\delta>0$.
\end{proof}

\begin{proposition}[Four positive leading coefficients]
\label{prop:four-positive-stationary-coefficients}
For arbitrary positive data in this chain with $n\ge2$,
write $\det(s\mathcal D-J)=\det(\mathcal D)s^3P(s)$, where $P$ is
monic of degree $3n$. Its first four coefficients below the leading
term are strictly positive. Consequently the number of positive
stationary roots with multiplicity is at most $3n-4$, and $b$ disjoint
bounded bands with distinct stationary endpoints require
$2b\le3n-4$. The fifth coefficient can be negative for every $n\ge2$.
\end{proposition}

\begin{proof}
Right multiplication of $J$ by $\mathcal D^{-1}$ scales columns by
positive factors. So does the passage from unit concentrations to
arbitrary reciprocal concentrations with the steady fluxes unchanged.
It therefore suffices to check principal minors of the negative
unit-concentration Jacobian. The three conservation laws supply the
three zero factors.

Fix a principal submatrix of order at most four, calling the chosen
coordinates retained and setting all other coordinate vectors to
zero. For either reaction triple let $i$ be its source substrate,
$j$ its target, $g$ its enzyme, $d>0$ its association flux and
$t>0$ its catalytic flux. A retained complex has diagonal entry $d$
and can be eliminated, contributing the positive determinant factor
$d$. Indeed its balance sets the complex increment equal to the sum
of the source and enzyme increments. The reduced matrix is the sum
over triples of
\[
 \begin{cases}
 d(e_i+e_g)(e_i+e_g)^T,&\text{complex omitted},\\
 t(e_i-e_j)(e_i+e_g)^T,&\text{complex retained}.
 \end{cases}
\]
If there are no retained complexes, this is positive semidefinite.
If no enzyme is retained, the reduced matrix has nonpositive
off-diagonal entries and is weakly column diagonally dominant with
nonnegative diagonal. Its determinant is nonnegative by the
Gershgorin discs and conjugate pairing.

Otherwise eliminate the retained enzymes. An enzyme with no omitted
complex of its type has a zero row, giving zero determinant. Each
other enzyme has a positive diagonal pivot equal to the sum of the
association fluxes of its omitted complexes. Substitution replaces
$e_g^T$ by $-m_g^T$, where $m_g$ is a nonnegative weighted average
of the source vectors of those omitted triples, with weights
proportional to their association fluxes. Thus $\boldsymbol1^Tm_g\le1$.
Set $m_g=0$ for an omitted enzyme. The omitted complexes contribute
a symmetric matrix $Z$ with nonpositive off-diagonal entries and
nonnegative row sums, since each term becomes $d e_i(e_i-m_g)^T$
and the weights for each enzyme are proportional to $d$. In
particular $Z$ is positive semidefinite. With at most one retained
substrate every retained-complex term $t(e_i-e_j)(e_i-m_g)^T$
is also nonnegative as a scalar, since the nonzero source and target
cannot both be retained.

The only remaining case has two substrates, one enzyme and one
complex retained. The determinant is
\[
 \det Z+t(e_i-m_g)^T\operatorname{adj}(Z)(e_i-e_j).
\]
For a two by two matrix $Z$ of the displayed type its adjugate has
nonnegative entries and is again weakly diagonally dominant. If
$e_i=0$ the correction is nonnegative immediately. Otherwise the
vector $\operatorname{adj}(Z)(e_i-e_j)$ has its largest entry at
$i$ and that entry is nonnegative, whether or not $j$ is retained.
Subtracting the subaverage with weights $m_g$ proves the claim.

Each order from one to four admits a strictly positive minor by
retaining complexes alone. The principal-minor sums therefore give
four positive coefficients. Descartes' rule yields the stated bound.

For sharpness of this initial coefficient segment, retain
$S_0,S_1,K,C_1,Q_1$. With just two edges the kinase increment is
$-X_0$ after elimination. On the two substrates the matrix becomes
\[
 \begin{pmatrix}0&-t_0\\-t_1&t_0+t_1\end{pmatrix},
\]
whose determinant is negative. Further edges with sufficiently
small positive fluxes preserve that sign by continuity. Letting all
reciprocal concentrations outside those five coordinates tend to
zero isolates this negative minor in the fifth coefficient.
\end{proof}

\begin{proposition}[Sharp count for successive slow edges]
\label{prop:terminal-stationary-optimal}
In the successive limits used in
Theorem~\ref{thm:terminal-stationary-bands}, the maximum count for
$n\ge2$ is $n-2$. Here one first takes the scalar response with
$\nu=0$, with arbitrary $E>0$. Each edge has fixed positive capacities
and flux triples $(A_+a,(A_+-1)a,a)$ and $(A_-a,(A_--1)a,a)$ with
$A_\pm>1$, possibly different on each edge. At each extension $a$ is
taken sufficiently small after fixing the preceding prefix. Assume
all static responses are nonzero and the limiting positive zeros on
each scale are simple. Finally restore sufficiently small positive
$\nu$ and the physical diffusion as in the theorem.
\end{proposition}

\begin{proof}
Write $P_k$ for the scalar static value at prefix length $k$.
The shift argument still applies since the complex balance at zero
is unchanged. For the new edge the equations become
\[
 (A_++\zeta c)y=A_+(1+X_k),\qquad (A_-+\zeta r)w=A_-v,\qquad
 (A_-+\zeta S)v=y+(A_--1)w .
\]
Thus $w/y=1/Q$, where
$Q=1+(S+r)\zeta+Sr\zeta^2/A_-$. These ratios denote linear response
factors even when $y=0$. Since $\zeta(Sv+rw)=y-w$, the corresponding
quantity $U$ is
\[
 U=c+\frac{1-1/Q}{\zeta}
   =c+\frac{\ell}{1+\ell\zeta}
      +\frac{m}{(1+\ell\zeta)(1+m\zeta)},
 \qquad Q=(1+\ell\zeta)(1+m\zeta).
\]
Here $\ell,m>0$ exist since $(S+r)^2>4Sr/A_-$. In particular $U$
is strictly decreasing and strictly convex. The bounded factors
$v/y,w/y$ and linear denominator for $y$ give the same projection
estimates as before, with the old terminal forcing now proportional
to $-A_+(1+X_k)+(A_+-1)y+w$. Therefore the zeros added at this
step are precisely those of the limiting numerator
\[
 N(\zeta)=P_k(1+\zeta c/A_+)+Dc+(P_k-DL)U/T .
\]
Its denominator $1+\zeta c/A_++U/T$ is positive, so $N(0)$ has
the sign of $P_{k+1}$. If $P_k>0$ and $P_k-DL\ge0$, all terms
are nonnegative with positive sum. If $P_k>0$ and $P_k-DL<0$,
the numerator is strictly increasing. If $P_k<0$ it is strictly
concave and tends to minus infinity. In all cases the added zero
count is at most
\[
 {\boldsymbol1}_{\{P_k<0\}}+{\boldsymbol1}_{\{P_{k+1}<0\}} .
\]
Now $P_0=E>0$ and $P_1=E+c_0(1-\beta)>0$. Stability near zero
requires $P_n>0$ in this nondegenerate regime. Summation gives
at most $2(n-2)$ positive zeros. The theorem attains this bound for
$n\ge3$, while two edges with $E$ sufficiently large give zero bands.
\end{proof}

For unrestricted positive data, the gap between $n-2$ and
$\lfloor(3n-4)/2\rfloor$ remains for $n\ge3$. The count by successive
limits gives no upper bound for comparable edge fluxes or for a
second enzyme response of arbitrary size.

\part{Competition and coexistence of patterns}
\section{Two stable stationary spacings in a seven-site chain}
\label{sec:seven-site-two-spacings}

Can patterns at two scales attract at identical rates and diffusion?
First we vary the multiplier $\mu$ to isolate one Neumann mode
at a time. Section~\ref{sec:competition-cycles} then tunes two
modes to neutrality at a common $\mu$ and tests whether each
nascent pattern suppresses growth of its competitor.

We give the common assembly for the two-band examples. Let $w,v$ denote
the first and second block weights and $\ell$ the connector flux.
In Table~\ref{tab:seven-assembly}, each vector lists the entries in
increasing index order. Let $P=(1/4,8,3/2)$, $Q=(1/4,3,6)$ and
$T=(3/8,12,32)$ be the seed flux vectors of
\eqref{eq:stationary-alternate-flux}. Set $\sigma=3/10000$.

\begin{table}[htbp]
\centering
\caption{Seven-site capacities $1/\eta$ and fluxes. The two free
enzymes have capacities $1/6$ and $2$ in the order $K,F$.
The rows for $p,q,t$ use $X=P,Q,T$, respectively.}
\label{tab:seven-assembly}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
& First block & Connector & Second block\\
\midrule
Substrates & $S_0,\dots,S_3$ & & $S_4,\dots,S_7$\\
Edge indices $i$ & $0,1,2$ & $3$ & $4,5,6$\\
\midrule
$S$ & $w(32/3,1/16,1/2,1/12)$ & & $v(32/3,1/16,1/2,1/12)$\\
$C_i$ & $w(1/32,4,2/3)$ & $\ell$ & $v(1/32,4,2/3)$\\
$Q_{i+1}$ & $w(8,1/16,4)$ & $\ell$ & $v(8,1/16,4)$\\
$p,q,t$ & $wX$ & $\ell$ & $\sigma vX$\\
\bottomrule
\end{tabular}
\end{table}

In the order with the two free enzymes last use
$D_\delta=\diag(I_{22},\delta E)$, where $E$ acts on $(K,F)$.
The equilibrium concentrations are $c_j^*=1/(\eta_j(D_\delta)_{jj})$.
Thus, for example, $K^*=1/(6\delta E_{11})$.
Divide the fluxes in \eqref{eq:fluxes} by their reactant monomials
at this equilibrium. The multiplier $\mu$ enters only through the
physical diffusion matrix $\mu D_\delta$. For the two separate onsets we prove the explicit range
$0<\delta\le10^{-9}$ in Section~\ref{sec:explicit-seven}. For
two examples of coexistence at a common multiplier we prove
$0<\delta\le10^{-8}$ in Section~\ref{sec:joint-finite}.

\subsection{Two separated onsets}
\begin{theorem}[Two spacings at different diffusion multipliers]
\label{thm:two-separate-spacings}
There are positive seven-site rate constants, three fixed masses and a
fixed positive diffusion shape $D_\delta$ such that the same Neumann
interval $(0,\pi)$ supports two families of locally exponentially stable
positive stationary patterns as a common diffusion multiplier $\mu$
varies.  At their respective onsets the leading modes are $\cos x$ and
$\cos 2x$.  The continuum instability set consists of two disjoint bounded
intervals separated from zero. Each has one simple positive real
eigenvalue in its interior and a strictly stable complement.
Each of the four cutoffs has a simple zero eigenvalue with stable
complement. The spectrum is strictly stable at positive strengths
outside the closed bands. The two local branches bifurcate at
different values of $\mu$.
\end{theorem}

\begin{proof}
In Table~\ref{tab:seven-assembly} set $w=0.81055$, $v=100$,
$\ell=3\,10^{-8}$ and $E=I_2$. All these decimals are exact.
Let $F(s)=I_2+H(s)$.
With $d(s)=\det(sI-A)/s>0$ on the nonnegative real axis,
the determinant numerators for $I_2\pm H$ are
$\det(sI-A\pm BC)/s$.  Taking their difference gives
$2d(s)\operatorname{tr}H(s)$.  Rational coefficient signs and bracket
evaluations prove that $\det F$ has precisely four positive simple
zeros $s_1,\ldots,s_4$ in
\[
 (0.00004,0.00005),\quad(0.01126,0.01127),\quad
 (3.54,3.55),\quad(3.62,3.63).
\]
The numerator of $\operatorname{tr} F$ has just two positive zeros,
one in $(0.0001,0.00012)$ and one in $(0.0038,0.0040)$, both between
$s_1$ and $s_2$.  These counts follow from four and two
Descartes variations and opposite endpoint signs in each isolator.
Consequently $F$ is positive-stable outside the closed bands and has
one negative and one positive real eigenvalue inside.  At each cutoff
its nonzero eigenvalue is positive.

The compactness argument for \eqref{eq:unbounded-dynamic-schur}
in Theorem~\ref{thm:stationary-simultaneous-crossings} now applies.
The only change is the possible negative trace inside the first
band. There $\det F<0$ still forces opposite real signs. Thus
every possible limiting root $z/(\delta s)$ in the closed right
half-plane is simple, real and confined to the closed bands.
It continues uniquely, and $S(0,s)=\delta sF(s)$ fixes the
transverse crossings at the same four cutoffs. This gives the
full spectral assertions for sufficiently small $\delta>0$.

At $\mu=s_2$ the lattice strengths $k^2\mu$ for $2\le k\le17$
lie in the gap, and $18^2s_2>s_4$.  At $\mu=s_4/4$ mode one lies
in the gap and all $k\ge3$ are above $s_4$. Only the indicated
critical mode is neutral. To check the branch direction put
$y=D_\delta(c-c_*)$ and $J=J(\eta,v)$. The stationary equations are
\[
 0=Jy+\mu y_{xx}+\tfrac12\mathcal B(y,y),
 \qquad WD_\delta^{-1}\int_0^\pi y\,dx=0,
\]
where $W$ collects the three conservation rows and $\mathcal B$ is the
reaction Hessian in these coordinates. Indeed, the reaction of flux
$v_\ell$ at equilibrium has rate
$v_\ell\prod_j(1+\eta_j y_j)^{(Y_n)_{j\ell}}$ in the new variables,
so its expression is independent of $\delta$.
For $s=k^2\mu$ at either upper root choose right and left nullvectors
$r,l$ of $J-sI$.  Solve
\[
 Jh_0=-\mathcal B(r,r)/4,\qquad (J-4sI)h_2=-\mathcal B(r,r)/4
\]
with the mean constrained by $WD_\delta^{-1}h_0=0$.  Multiplying the
first two mass rows by $\delta$ gives regular limiting constraints
specifying zero free-enzyme coordinates and zero substrate mass.
The bordered mean solve stays nonsingular by the verified limiting
inverse.  For leading amplitude $a r\cos(kx)$, projection of the
stationary equation gives the coefficient of $a^2$ in $s(a)-s(0)$ as
\[
 \frac{l^T[\mathcal B(r,h_0)+ \mathcal B(r,h_2)/2]}{l^Tr}.
\]
Set right vector component 15 and 19 respectively equal to one
in~\eqref{eq:species-order}, counting from zero. The rows dropped
from the critical equations are 22 and 8 respectively. As for
\eqref{eq:stationary-cubic}, invertibility of each complementary
minor and the exact determinant zero certify the nullvectors.  At $\delta=0$ outward solves give the coefficients
in $(-1.942,-1.941)10^{-6}$ and $(-224.127,-224.126)$.
Both signs persist for one sufficiently small fixed $\delta>0$.
The center eigenvalue grows as $\mu$ decreases at each upper cutoff.
There is no quadratic central term because $\cos^2(kx)$ has no $k$th
harmonic. Thus in the reduced flow the cubic equals the negative of
the linear growth derivative with respect to $s$ times the displayed
stationary shift coefficient. It is negative. The nonzero equilibria
are locally attracting for $\mu$ just below the cutoff.  The complementary
spectral gap and parabolic linearized stability return exponential
stability on the fixed-mass space.  Positivity follows by proximity
to the strictly positive equilibrium.  The exact data, isolators and
outward linear solves replay in \path{code/stationary_multiband_certificate.py}.
\end{proof}

Mode isolation matters when attempting this construction at other scales.
If $(a,b)$ is another unstable band above a lower critical strength $s$,
then a lower mode $k$ necessarily has an unstable competitor whenever
$k(\sqrt b-\sqrt a)>\sqrt s$.  Indeed its competing indices lie in
$(k\sqrt{a/s},k\sqrt{b/s})$, an open interval longer than one.
This rules out arbitrary scale separation as a general recipe for stable
local patterns.  Stability at one common multiplier remains a stronger
requirement than the two branch conclusions above.

\subsection{An explicit enzyme mobility interval for two seven-site bands}
\label{sec:explicit-seven}
\begin{proposition}
For the two separate onsets of Theorem~\ref{thm:two-separate-spacings}, with weights $0.81055,100$,
connector $3\cdot10^{-8}$ and $E=I_2$, all conclusions of that theorem hold for
every $0<\delta\le10^{-9}$. The rates and masses are fixed once
$\delta$ is chosen. The two branches use different diffusion
multipliers, and the amplitude intervals remain local.
\end{proposition}

\begin{proof}
Use the clamped generator $A$, binding matrix $B$ and
complex summation matrix $C$. Write
\[
\begin{gathered}
 H(t)=C(tI-A)^{-1}B,\quad F=I+H,\\
 d(t)=\det(tI-A)/t,\quad T=d\operatorname{tr}F,\quad P=d\det F.
\end{gathered}
\]
The zero pole of $H$ is removable by conservation.
The three polynomials have degree $21$. The determinant lemma gives
$P=\det(tI-A+BC)/t$ and
$T=2d+(P-\det(tI-A-BC)/t)/2$.

Let $d_j,T_j,P_j$ denote coefficients of $t^j$. The exact checks in
\path{code/stationary_explicit_seven.py} give
\[
\begin{gathered}
 |T_j|<2800d_j,\qquad |P_j|<330000d_j,\\
 26[u^{2j}]\{d(iu)d(-iu)\}>d_j^2
 \quad(0\le j\le21).
\end{gathered}
\]
Set $a=0.00009$, $b=0.0042$. We also have
\[
 2T>d\ \text{on }[0,a]\cup[b,\infty),\qquad
 P<-d\ \text{on }[a,b].
\]
For a bounded interval $[l,h]$ the check substitutes
$t=(l+hv)/(1+v)$ in the difference and verifies strict positivity of
all coefficients after multiplication by $(1+v)^{21}$, including the
leading coefficient. On the ray it substitutes $t=b+v$.
The four simple positive zeros $s_j$ of $P$ satisfy
$s_1<a<b<s_2$.

The coefficient bounds and Cauchy--Schwarz give
$|T/d|<70000$ and $|P/d|<8\cdot10^6$ on the imaginary axis,
since the loss factor is at most $\sqrt{22\cdot26}$.
The clamped generator is irreducible, so $d$ has no zero on the
closed right half-plane. The maximum modulus principle on expanding
half-disks gives the same bounds throughout it, using the limits
$2,1$ at infinity.

Let $s\ge0$ denote the spatial strength and $z$ the spectral parameter.
Put $t=s+z$ and $r=(1-\delta)z/(\delta t)$ for $t\ne0$.
The dynamic enzyme Schur matrix is $(1-\delta)zI+\delta t F(t)$.
Thus the full characteristic polynomial is
\[
 \delta^2 t^3\{r^2d(t)+rT(t)+P(t)\}.
\]
At any root with $\Rea z\ge0$ and $t\ne0$ the quadratic gives
$|r|<71000$. At $s=0$ we have $r=(1-\delta)/\delta$,
which violates this bound. The factor in braces remains nonzero
at $t=0$ with this value of $r$, giving precisely the three
conservation zeros and a Hurwitz mass tangent.

For $s>0$ put $z=iys$ and $Y=(1-\delta)y/\delta$.
The bound on $r$ forces $|y|<8\cdot10^{-5}$.
Multiplying the expression in braces by $(1+iy)^2/d(s)$ gives
\[
 -Y^2+iY T(s)/d(s)+P(s)/d(s)+\mathcal E,
 \quad
 |\mathcal E|\le24|y|(Y^2+2800|Y|+330000),
\]
because $|(1+iy)^k-1|\le24|y|$ for $0\le k\le23$.
For $|Y|\ge3000$ the first term dominates the others, as
\[
 (1-e)3000^2>(1+e)(2800\cdot3000+330000),
 \qquad e=24\cdot8\cdot10^{-5}.
\]
For $0<|Y|<3000$, $|\mathcal E|<0.43|Y|$.
Outside $[a,b]$ the imaginary part cannot vanish. Inside, the real
part is strictly below $-Y^2-1+0.43|Y|<0$.
At $s=s_j$, dividing the imaginary part by $Y$ and taking the limit
at zero gives a strictly positive derivative. Thus each stationary
zero is simple and its crossing direction is the negative of
$\operatorname{sign}P'(s_j)$. Starting with the stable large-$s$
tail and counting crossings gives precisely one positive real root
in each open band and a stable complement.

The Neumann isolation and spatial eigenvectors of Theorem~\ref{thm:two-separate-spacings} are
unchanged. In its bordered mean equation the enzyme rows now impose
\[
 h_K+\delta\sum_i h_{C_i}=0,\qquad
 h_F+\delta\sum_i h_{Q_{i+1}}=0.
\]
The substrate mass row is unchanged. Outward Gaussian elimination,
allowing each displayed complex coefficient independently in
$[0,10^{-9}]$, bounds the coefficients of amplitude squared in
the critical strength by
$(-1.97,-1.91)\cdot10^{-6}$ and $(-225,-224)$ at $s_2,s_4$,
respectively, in the same normalization.
Both upper-edge crossings have negative growth derivative, so the
reduced cubic is negative in both cases. The stable complementary
spectrum and the local parabolic reduction of Section~\ref{sec:stationary-nonlinear} give positive,
locally exponentially stable stationary branches at both onsets.
\end{proof}

\section{When can several leading modes all attract?}
\label{sec:competition-cycles}

Each attracting branch imposes inequalities on the relative growth
rates of the other modes. Taking logarithms turns them into bounds
on differences. A directed cycle detects when those bounds conflict.

\begin{theorem}[Cycle criterion for strict cubic competition]
\label{thm:competition-cycles}
Consider a smooth semilinear reaction--diffusion system on $(0,\pi)$
with Neumann conditions, constant positive diagonal diffusion,
homogeneous pointwise reactions and fixed linear integral constraints
from conservation. Work about a smooth family of strictly positive
homogeneous equilibria, identifying nearby mass leaves by translation.
Suppose that at the base point the linearization on the mass tangent has
one simple zero in each of $m\ge2$ distinct positive cosine modes $k_i$,
with the remaining spectrum strictly stable. Assume that no signed sum
of three critical indices vanishes, allowing repetitions. Every vanishing
signed sum of four critical indices with a repeated index must split
into cancelling pairs. Successive ratios strictly greater than three
suffice, by considering the largest uncancelled summand.

Use smooth parameter-dependent eigenvectors, divide each center
equation by a positive row factor and denote the resulting linear
growth coefficients by $d_i$. Assume $d$ has rank $m$ in the parameters.
Write $C_{ij}$ for the coefficient of $a_i a_j^2$ in row $i$ at the
base point, and assume $C_{ii}<0$. The following are equivalent.
\begin{enumerate}
\item Some $r\in(0,\infty)^m$ makes the limiting cubic equations
at $d=t^2r$, $a=tu$, hyperbolically attracting at the two nonzero
axial equilibria on every coordinate axis.
\item All $C_{ji}<0$ for $j\ne i$ and every simple directed cycle
$\Gamma$ of length at least two satisfies
\[
             \prod_{(i,j)\in\Gamma}\frac{C_{ji}}{C_{ii}}>1 .
\]
\end{enumerate}
Under these conditions, for all sufficiently small $t>0$ the full PDE
at a single corresponding parameter choice admits at least $2m$ distinct
positive, locally exponentially stable equilibria on the same mass leaf,
counting reflected solutions separately. Their leading spatial frequencies
give $m$ distinct spacings.
\end{theorem}

\begin{proof}
Choose the parameters by a smooth local right inverse of $d$ through
the base point. On the fixed-mass space use a local attracting center
manifold, with coordinates given by spectral projection
\cite[Theorems~6.1.2 and~6.1.7, Corollary~6.1.5]{Henry1981}. The cosine product rule excludes
central quadratic terms. Slaving a pair of modes preserves their sum
and difference frequencies, with the mean solved on the mass tangent.
Thus direct cubic products and products involving a slaved pair obey
the same signed four-index rule. Dividing by $t^3$ gives a smooth
extension to $t=0$ with limit in $C^1$ on bounded sets
\[
 G_i(u)=u_i\left(r_i+\sum_j C_{ij}u_j^2\right)+P_i(u).
\]
Every monomial of $P_i$ uses three distinct indices different from $i$.
Consequently $P$ and its first derivative vanish on each coordinate axis.
At $u=\pm\sqrt{-r_i/C_{ii}}\,e_i$ the derivative is diagonal, with entries
$-2r_i$ on axis $i$ and $r_j-r_i C_{ji}/C_{ii}$ on each axis $j\ne i$.

Strict attraction therefore requires negative cross coefficients and
$x_j-x_i<b_{ij}$ for $x_i=\log r_i$ and $b_{ij}=\log(C_{ji}/C_{ii})$.
Summing around each cycle proves necessity. Conversely subtract from
every edge weight a common positive number smaller than the minimum
mean weight of the finitely many simple cycles. No negative cycle
remains, since every closed walk decomposes into simple cycles.
Shortest distances from an auxiliary source with zero-weight edges
to all vertices now give $x_j\le x_i+b_{ij}$ with strict slack.

Each axial root continues by the implicit function theorem. In the
original amplitudes its correction is $O(t^2)$, so higher-order forcing
of other critical harmonics does not require invariant axes.
Restoring the positive row factors leaves the limiting diagonal
derivatives negative, hence the actual center eigenvalues have negative
real part for small $t>0$ after restoring the common factor $t^2$.
The stable complement stays separated from the imaginary axis.
Parabolic linearized stability gives exponential attraction on the mass
leaf. Distinctness follows from the leading harmonics, and positivity
from uniform proximity to the homogeneous equilibrium.
\end{proof}

The equivalence concerns strict cubic stability. Equality on a cycle
can require higher orders. If the growth map has smaller rank, the
sufficiency argument still works for any feasible direction realized
as $d=t^2r+O(t^3)$ along a smooth parameter curve displaced by $O(t^2)$.

\subsection{A two-mode illustration of the criterion}
\label{thm:coexisting-spacings}

For modes $1,N$ with $N>3$ and all $C_{ij}<0$, the cycle test reads
\[
  C_{22}/C_{12}<d_2/d_1<C_{21}/C_{11}.
\]
At $N=3$ the cubic of the first harmonic forces the third directly.
Figure~\ref{fig:stationary-mode-competition} illustrates the
nonresonant test at $N=22$.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/stationary_mode_competition.png}
\caption{Why two spacings can persist at one setting, for $N=22$.
(A) At the joint onset the Neumann lattice meets the two shaded
instability bands only at their boundaries, $1$ and $22$, in the
coordinate $\sqrt{s/\mu_*}$. All other positive integers, including
$3$ through $20$ omitted in the break, are stable.
(B) In the limiting cubic equations, $R=d_2/d_1=5000$ makes both
patterns stable to the competing mode. The outer band edges use
bracket midpoints and the cubic thresholds are rounded from
\protect\path{data/stationary_multiband_coexistence.json}.
The proof uses the full enclosures.}
\label{fig:stationary-mode-competition}
\end{figure}

Use Table~\ref{tab:seven-assembly} with $v=3$, $\ell=0.03$, $E=I$.
The common onset occurs near $(w,\mu)=(0.27025658759308,0.00334206298663)$.
For the matrices of the shared-enzyme transfer put
$p(w,s)=w\det(sI-A+BC)/s$. The two equations are
$p(w,\mu)=p(w,22^2\mu)=0$. The variable parts in $w,w^{-1}$
have ranks at most two and one, so interpolation at $w=1,2,3,4$
suffices after clearing the denominator. The exact replay in
\path{code/stationary_multiband_coexistence.py} uses a rational
Newton center, inverse derivative $T$ and radius $10^{-45}$.
For the pair $P$ of equations it checks that the absolute Newton
correction plus the radius times the interval row sums of
$|I-TP'|$ is strictly less than the radius. The root is simple.
The determinant and trace brackets isolate the other lattice modes
as in Theorem~\ref{thm:two-separate-spacings}. In particular the
trace at mode one lies between $0.00976$ and $0.00977$ and its
nearby zero lies between $0.9988\mu$ and $0.9989\mu$.

Use the right eigenvectors with unit entries at zero-based indices
$4,19$ respectively, left eigenvectors paired to one, and divide
the rows by the absolute values of their growth derivatives in
strength. The quadratic response formulas in
Section~\ref{sec:stationary-quadruple} give four negative entries
with limiting ratios in $(2409,2410)$ and $(12547,12548)$,
respectively. The inequalities at ratio $5000$ persist for small
positive $\delta$. The two derivatives and the joint Jacobian
are nonsingular, so Theorem~\ref{thm:competition-cycles} applies.

\subsection{Conditioning and finite mobility at a joint onset}
\label{sec:joint-finite}

The wide interval of admissible ratios conceals a small spectral
gap. We quantify it and give an example where weighting the two
enzymes differently is essential.

\begin{proposition}
For each fixed $0<\delta\le10^{-8}$ one can choose $(w,\mu)$
arbitrarily close to the joint root above so that two positive
stationary patterns with leading modes $1,22$ are locally
exponentially stable on the same mass leaf of the Neumann problem
on $(0,\pi)$. The same holds for $1,30$ if we use
$v=1$, $\ell=0.03$, $E=\diag(1/2,1)$ and the joint root near
$(w,\mu)=(0.248306253394,0.001629280739)$.
The admissible detuning in each case is local and may depend on $\delta$.
\end{proposition}

\begin{proof}
Use the notation of Section~\ref{sec:explicit-seven} and put
$H_E=d\operatorname{tr}(FE)$, $e=\det E$,
$\alpha=\det(I-\delta E)$. Interpolation uses $w$ times each of
$d,T,P,H_E$. This positive factor cancels from the sign tests
and ratios below. We use the unscaled polynomials in the determinant.
The joint root for $N=30$ is isolated by the same two-variable
Newton test with $22$ replaced by $30$. At each lattice strength
$s=k^2\mu$, $P(s)>0$ off the two critical modes. Its derivatives
at the two zeros have signs $(+,-)$ for $N=22$ and $(+,+)$
for $N=30$. The checks evaluate at $k=1,\ldots,N$ and use
positive shifted coefficients from $(N+1)^2\mu$ onwards.
At either simple zero the other slow eigenvalue divided by $\delta$
tends to $-s\operatorname{tr}(FE)$. The following enclosures
explain the difference in conditioning.
\[
\begin{array}{cc|cc}
 N& k & \operatorname{tr}(FE)&s\operatorname{tr}(FE)\\ \hline
22&1&(.009765,.009766)&(.000032635,.000032636)\\
22&22&(1.18583,1.18584)&(1.918,1.919)\\
30&1&(1.43699,1.43700)&(.002341,.002342)\\
30&30&(1.04191,1.04192)&(1.527,1.528)
\end{array}
\]
For $N=30$ at mode one the unweighted trace lies in
$(-0.26570,-0.26569)$. Replacing $E$ by the identity would
destabilize the complement.

To control finite $\delta$, set $t=s+z$ and $r=z/(\delta t)$.
Eliminating the clamped species gives
$z(I-\delta E)+\delta t F(t)E$. The characteristic determinant
is therefore
\[
 \delta^2 t^3\{\alpha r^2 d(t)+r L(t)+eP(t)\},
 \qquad L=H_E-\delta eT.
\]
The replay in \path{code/stationary_conditioning.py} checks
$|P_j|<433d_j$, $|(H_E)_j|,|T_j|<93d_j$ and
$28[u^{2j}]d(iu)d(-iu)>d_j^2$ for every coefficient.
Also $H_E(s)>.009d(s)$ on the positive lattice by the same
finite and shifted tests. Thus $L(s)>.0089d(s)$ there.
The maximum modulus argument of Section~\ref{sec:explicit-seven}
costs a factor below $25$ since $22\cdot28<25^2$.
Thus any root in the closed right half-plane with $t\ne0$
satisfies $.999|r|^2<25(94|r|+433)$, whence $|r|<2400$.
For $s=0$ this contradicts $r=1/\delta$, leaving only the three
conservation roots.

For $s>0$ put $z=iys$ and $Y=y/\delta$. Thus
$|y|<25\cdot10^{-6}$. Multiplying the braces by $(1+iy)^2/d(s)$
gives
\[
 -\alpha Y^2+iY L(s)/d(s)+eP(s)/d(s)+\mathcal E,\quad
 |\mathcal E|\le24|y|(Y^2+94|Y|+433).
\]
For $|Y|\ge100$ the quadratic dominates. For $0<|Y|<100$
the error is below $.0048|Y|$, so the imaginary part has the
sign of $Y$. The same bound in the limit proves simplicity at zero.
For each fixed lattice mode, continue from small positive $\delta$,
where the clamped spectrum and the two slow roots give the claimed
signs. No other root can cross. This argument concerns the sampled
lattice, not every intervening strength.

In the stationary variables the nonconstant harmonic solves
are unchanged. For the mean solve replace the two enzyme constraints
by the free enzyme perturbation plus $\delta E$ times the sums
of its complex perturbations. Interval inversion of this bordered
system over $[0,10^{-8}]$ gives the following bounds after orienting
each row toward positive growth, as in the cycle test.
\[
\begin{array}{c|ccc}
N& C_{22}/C_{12} & d_2/d_1\ \text{chosen} & C_{21}/C_{11}\\ \hline
22&(2408,2410)&5000&(12422,12676)\\
30&(3542,3543)&10000&(59471,60142)
\end{array}
\]
All four oriented entries are strictly negative in each case.
The simple crossings and invertible joint Jacobian allow these
directions of detuning. Theorem~\ref{thm:competition-cycles}
now gives both attracting branches.
\end{proof}

\section{Four stable stationary spacings on one seven-site chain}
\label{sec:stationary-quadruple}

We place both edges of each band at consecutive Neumann modes.
This doubles the number of neutral modes without admitting an
unstable lattice point. The resonance $3+46=4+45$ leaves the
axial stability test unchanged, but enters the count of mixed
solutions in Section~\ref{sec:stationary-quadruple-inventory}.

\begin{theorem}[Four attracting spacings]\label{thm:stationary-quadruple}
There is a positive sequential distributive seven-site chain with one
shared kinase and one shared phosphatase on the Neumann interval
$(0,\pi)$, with just two distinct diffusivities, having at least
eight distinct positive locally exponentially stable stationary
solutions on one mass leaf at identical rates and diffusion.
Their leading Fourier indices are $3,4,45,46$, with each index
represented twice, counting reflected solutions separately.
One can select any subset of these four indices as the leading
indices of stable axial branches by varying four binding and
release flux pairs while preserving the homogeneous equilibrium,
all masses, catalytic currents and diffusion.
\end{theorem}

\begin{proof}
We use the network, equilibrium fluxes and auxiliary concentration
coordinates of Section~\ref{sec:seven-site-two-spacings}. Put $\mu=1/10000$ and take the physical
diffusion matrix $\mu D_\delta$ with $D_\delta$ equal to the identity
except for entries $\delta$ at $K,F$. First specify the following
exact rational capacities $a=1/\eta$ and flux vectors, each listed
in increasing species or edge index.
\[
\begin{array}{c|rrrrrrrr}
 S&6.9&.0161&.13&.0205&6.76&.0546&.471&.0802\\
 K,F&.783&3.53\\
 C&.00776&1.655057&.119&.0243&.0321&3.1&.699121\\
 Q&1.13&.0158&3.767414&.0295&8.07&.0607&2.030964
\end{array}
\]
\[
\begin{array}{c|rrrrrrr}
 p&.0627&1.96&.372&.0304&.0000745&.00235&.000443\\
 q&.0493&.743&1.49&.0299&.0000832&.000899&.0018\\
 t&.0453&1.83&6.25&.0388&.000161&.00316&.0072
\end{array}
\]
Multiply the inverse capacities $\eta$ at $(Q_3,C_1,Q_7,C_6)$ by
$(1+x_1,1+x_2,1+x_3,1+x_4)$ respectively. The physical equilibrium is
$c^*_j=1/(\eta_j(D_\delta)_{jj})$. On edge $i$, the six fluxes
are $(p_i+t_i,p_i,t_i,q_i+t_i,q_i,t_i)$ in binding, release,
catalysis order on the kinase and then phosphatase arm.
Dividing by reactant monomials at $c^*$ gives the rates. The
catalytic currents balance on every edge, so $c^*$ is stationary.

\emph{The simultaneous crossing.}
Let $J$ be the auxiliary Jacobian at the stated capacities, so the physical
linearization in $y=D_\delta(c-c^*)$ on mode $k$ is
$D_\delta(J-\mu k^2I)$. Write
\[
 J=\begin{pmatrix} A&B\\-CA&-CB\end{pmatrix},\qquad
 F(s)=I_2+C(sI-A)^{-1}B
\]
in the order with the two enzymes last, where $C$ sums the
respective bound complexes. The clamped block $A$ is an irreducible
column Markov generator, since all the association, release and
catalysis fluxes are positive on the connected chain. Thus
$d(s)=\det(sI-A)/s$ is positive on $s\ge0$. Put
\[
 p_\pm(s)=\det(sI-A\pm BC)/s,\qquad
 h(s)=2d(s)+(p_+(s)-p_-(s))/2 .
\]
The common zero removed by division by $s$ follows from conservation
of substrate in the clamped rows. The determinant lemma gives
$p_+=d\det F$ and $h=d\operatorname{tr}F$. Only four columns
of $A$ change, each linearly in a different $x_i$, and $B,C$ are
constant. All three polynomials in $s$ therefore have multiaffine
coefficients in $x$, recovered by exact interpolation at
$x_i\in\{-1,0\}$. The zero column multipliers at interpolation
points are only algebraic evaluations.

Let $k=(3,4,45,46)$ and $P(x)=(p_+(\mu k_i^2))_{i=1}^4$.
Starting from zero, perform five rational Newton steps, rounding
each iterate to the nearest multiple of $10^{-68}$. Denote the
last iterate by $u$, put $T=DP(u)^{-1}$ and $r=10^{-45}$.
The exact rational checks in \path{code/stationary_quadruple.py} give
\[
 \|TP(u)\|_\infty<r/4,\qquad
 \max_{i,j}|(I-TDP(v))_{ij}|<1/16
 \quad(v\in u+\{-r,r\}^4).
\]
The entries in the second test are multiaffine. The row sum norm
throughout the box is therefore below $1/4$. The map
$x\mapsto x-TP(x)$ contracts the closed box strictly into itself,
giving a unique zero there with nonsingular Jacobian. Its approximate
location is $(8.353\,10^{-8},2.894\,10^{-7},-1.038\,10^{-7},-6.776\,10^{-7})$.

The descending signs of $p_+$ throughout this box are
\[
   +^{9}\ {-}^{3}\ +^{6}\ {-}^{2}\ +^{2}
\]
and every coefficient of $h$ is positive. Here superscripts denote
run lengths. Descartes' rule at the simultaneous zero of $P$ now
accounts for exactly four positive roots, all simple, namely
$\mu$ times $9,16,2025,2116$. The determinant is negative only in
$(9\mu,16\mu)$ and $(2025\mu,2116\mu)$.
Neither open interval contains any Neumann
strength $\mu j^2$. The positive trace gives a strictly stable
complement in the slow limit, including at the four critical strengths.

For completeness let $H(z)=C(zI-A)^{-1}B$. It has a removable
pole at zero because $\boldsymbol 1^TB=0$ and is bounded on the
closed right half-plane. For a spectral root $z$ with $\Re z\ge0$
at $s=\mu j^2>0$, clamped elimination gives a singular matrix
\[
 z[I+\delta H(z+s)]+\delta s[I+H(z+s)].
\]
Consequently $z/(\delta s)$ stays bounded as $\delta\downarrow0$.
Along $s\to\infty$ the rescaled matrix then limits to
$\lambda I+I$ for a subsequential limit $\lambda$ of this quotient,
impossible. Otherwise pass to a fixed lattice index. The limiting
matrix $\lambda I+F(s)$ has no possible right-half-plane root
except zero at the four stated indices. Each zero is simple and
persists exactly at zero for every positive $\delta$, so local
uniqueness by the analytic implicit function theorem excludes
additional roots. At $s=0$ the physical Jacobian in original
concentration coordinates limits to
$\left(\begin{smallmatrix}A&0\\-CA&0\end{smallmatrix}\right)$.
The change $(z,e)\mapsto(z,e+Cz)$ conjugates this to
$\operatorname{diag}(A,0_2)$ with three semisimple zeros. Conservation retains
the three zeros and the complementary spectrum is strictly stable
for small positive $\delta$. Its image has dimension 21 and equals
the mass tangent. This proves the claimed spectral isolation.
At each positive critical strength the full characteristic
determinant at zero equals
$\det(D_\delta)s^3 p_+(s)$ by block elimination. Each simple
central growth rate thus differs locally from the corresponding
component of $P$ by a smooth nonvanishing factor. The four
growth rates vary independently. We next show that they can also
be varied independently with all capacities held fixed.

\emph{The cubic test.}
No signed sum of three critical indices vanishes. All vanishing
signed sums of four split into cancelling pairs except permutations
of $3+46=4+45$ and its reverse, as direct enumeration with repetitions
verifies. Terms with four distinct indices multiply three distinct
amplitudes in one equation and hence have zero value and zero first
derivative on every coordinate axis. Write $\mathcal B$ for the auxiliary
reaction Hessian. For $s_i=\mu k_i^2$ take right and transposed
left nullvectors $v_i,l_i$ of $s_iI-J$, initially setting the free
kinase component of each to one. Divide $l_i$ by
$l_{i,e}^Tv_{i,e}$, where $e$ selects both free enzymes. These
normalizations are defined by the nonzero pivots and nonzero
pairings in the interval replay. For the physical projection, the
left eigenvector in $y$ coordinates is proportional to
$l_i^TD_\delta^{-1}$. On applying it to $D_\delta\mathcal B$ and
dividing the projected equation by $\delta$, the normalization
denominator tends to $l_{i,e}^Tv_{i,e}=1$.

Vary the four release fluxes $p_j$ for $j=0,1,4,5$ together
with their corresponding binding fluxes $p_j+t_j$. This preserves
all steady concentrations and catalytic currents. The derivative
matrix of the four physical growth rates divided by $\delta$
has limiting entries
\[
 (l_{i,C_j}-l_{i,S_j}-l_{i,K})
 (\eta_{S_j}v_{i,S_j}+\eta_Kv_{i,K}-\eta_{C_j}v_{i,C_j}).
\]
Indeed only a pair of opposing reaction arrows changes. Outward
elimination verifies four nonzero pivots, so the four rates remain
independently adjustable with fixed masses at small positive $\delta$.

Let $R_j=(\mu j^2 I-J)^{-1}$ at noncritical positive indices.
The constrained mean $b_i$ solves
$-Jb_i=\mathcal B(v_i,v_i)/4$ with zero total substrate and
zero free enzyme entries in the limit $\delta=0$. These constraints
come from multiplying the two physical enzyme mass equations by
$\delta$ before passage to the limit. The mean is solved by
replacing the rows of $S_0,K,F$ by these three constraints.
Conservation recovers the omitted equations, and nonsingularity
at the limit gives continuity through small positive $\delta$.
Put
\[
 u_{ii}=R_{2k_i}\mathcal B(v_i,v_i)/4,\qquad
 u_{ij}=(R_{k_i+k_j}+R_{|k_i-k_j|})\mathcal B(v_i,v_j)/2
 \quad (i\ne j).
\]
Quadratic forcing has no central projection. The cosine product
rule gives the limiting cubic coefficients in the divided equations
\[
 C_{ij}=l_i^T\big[\mathcal B(v_i,b_j)
                  +\mathcal B(v_j,u_{ij})/2\big].
\]
Outward decimal interval elimination with 100 significant digits
on the entire Newton box verifies that all sixteen entries are negative.
Each entry of $-10^6 C$ differs by less than one from the
corresponding entry of
\[
 \begin{pmatrix}
 143&2049&4031&2712\\
 2903&3219&5261&4161\\
 967531&890317&78269&246263\\
 1003962&923720&253157&82466
 \end{pmatrix}.
\]
All twenty simple directed cycle products of $C_{ji}/C_{ii}$
exceed nine. More directly, with $r=(1,5,500,500)$, the twelve
strict inequalities $C_{ji}r_i/C_{ii}>2r_j$ hold for $i\ne j$.
Thus for sufficiently small fixed $\delta>0$ the equations divided
by $\delta$ still satisfy strict competition. Choose a common
detuning of the four release fluxes where the four
physical linear growth rates equal $\delta t^2r$ for sufficiently
small $t>0$. Theorem~\ref{thm:competition-cycles} gives eight locally
exponentially stable equilibria on this mass leaf. Their positivity follows by continuity
from the strictly positive homogeneous equilibrium. Distinct indices
give distinct leading spacings, independently of reflection.

For any subset keep $r_i$ positive on it and negate the remaining
$r_i$. The limiting axial pair on each retained axis stays strictly
attracting since every omitted transverse growth rate decreases.
An omitted axis has no nonzero limiting axial root. In fact no
small equilibrium along this detuning can be asymptotically led by
that axis alone. If its amplitude is $a_i$ and all other amplitudes
are $o(|a_i|)$, division of row $i$ by $a_i$ would give
$0=-t^2|r_i|+C_{ii}(\delta)a_i^2+o(a_i^2)$
with $C_{ii}(\delta)<0$. This selection statement leaves
mixed leading profiles unrestricted.
\end{proof}

\subsection{The complete local stationary count}
\label{sec:stationary-quadruple-inventory}

\begin{theorem}[All nearby stationary solutions]\label{thm:stationary-quadruple-inventory}
In the four-mode construction, fix sufficiently small $\delta>0$
and choose the four physical growth rates $\delta t^2(1,5,500,500)$.
For every sufficiently small $t>0$ the homogeneous equilibrium has
a neighborhood, independent of $t$ at this fixed $\delta$, containing
exactly 49 stationary solutions on its mass leaf, including itself.
All are positive and hyperbolic on the leaf. Their distribution by unstable dimension is
\[
\begin{array}{lrrrrr}
\toprule
\text{Unstable directions} &0&1&2&3&4\\
\text{Stationary solutions} &8&16&16&8&1\\
\bottomrule
\end{array}
\]
In particular the eight stable solutions exhaust
the locally stable stationary patterns in this neighborhood.
\end{theorem}

\begin{proof}
The resonance $3+46=4+45$ matters away from the axes.
At the simultaneous crossing, in the same normalization as above,
the full limiting cubic in row $i$ is
\[
 a_i\sum_j C_{ij}a_j^2+g_i\prod_{j\ne i}a_j.
\]
To compute $g_i$ sum over $h\ne i$. Denote the two remaining
indices by $u,v$. For each
$m\in\{k_u+k_v,|k_u-k_v|\}$ such that
$k_i\in\{k_h+m,|k_h-m|\}$, include the term
\[
 \tfrac14 l_i^T\mathcal B(v_h,R_m\mathcal B(v_u,v_v)).
\]
The two factors of $1/2$ are the projections onto the intermediate
and output cosine, respectively. All four $g_i$ are strictly
negative in the interval calculation.

Put $b=(80,40,80,80)$, $r=(1,5,500,500)$ and set
$a_i=t b_i z_i$. Dividing the center equations by $\delta t^3 b_i$
gives the limiting polynomial
\[
 G_i(z)=z_i\left(r_i+\sum_j C_{ij}b_j^2z_j^2\right)
       +g_i\frac{\prod_h b_h}{b_i^2}\prod_{j\ne i}z_j .
\]
Here first $t\downarrow0$ at fixed $\delta$, then
$\delta\downarrow0$. This limit is in $C^1$ on bounded sets.
Indeed the parameters vary by $O(t^2)$ at fixed $\delta$,
quadratic center terms vanish identically by spatial selection,
and the cubic coefficients of the divided equations converge by
the constrained inversions above. We claim that $G$ has 81 simple
complex zeros and that its homogeneous cubic part has no nonzero
complex zero.

\emph{The isolated roots.}
The origin and eight axial zeros are simple by strict competition.
For the other zeros the replay in \path{code/stationary_quadruple.py},
function \path{branches}, uses six real centers supported on pairs,
two real centers with all entries nonzero and two nonreal centers
with all entries nonzero. Their coordinates are integers multiplied
by $10^{-8}$. For each center $w$ the box $X$ has radius
$e=10^{-7}$ in each real and imaginary component.
Let $T$ invert the exact rational complex midpoint of the interval
derivative at $w$. For a complex entry write
$|u|_1=|\Re u|+|\Im u|$, using the corresponding componentwise
upper bound on rectangles. The replay verifies
\[
 \max_i |(TG(w))_i|_1<e/2,\qquad
 \max_i\sum_j\sup_X |(I-TDG)_{ij}|_1<1/2 .
\]
Thus $z\mapsto z-TG(z)$ contracts $X$ into itself in the maximum
norm on the eight real coordinates, giving a unique simple root.
Real centers give real roots by conjugation. Simultaneous sign
changes of an even number of coordinates commute with $G$.
For a pair center, negating both omitted coordinates fixes the
box and hence the root, so those coordinates vanish.
The boxes obtained by these sign changes and conjugation are
checked to be pairwise disjoint after identifying equal centers.
All avoid the axes. Thus they yield $6\cdot4+2\cdot8=40$ further
real roots and $2\cdot16=32$ nonreal roots.

The characteristic polynomial of $DG$ at each real nonaxial
representative has alternating strict signs $+,-,+,-,+$ at
five increasing rational probes including zero, by outward
interval evaluation on the real slice of its box. This isolates
four simple real eigenvalues bounded away from zero. For the
pair supports $(12),(13),(23),(14),(24),(34)$ the counts of
positive eigenvalues are $1,2,2,2,2,1$, respectively. The two
full-support real representatives have counts three and one.
The sign symmetries preserve these indices. Together with the
origin and the axial roots these give the asserted counts.

\emph{Exhaustion.}
Here is an elementary degree argument covering roots at infinity
and possible positive-dimensional components. Homogenize the
four cubics in five variables. A generic quadruple of homogeneous
cubics has at most 81 distinct projective zeros. Indeed in degree
81 the quotient of homogeneous forms by the span of products of
the four cubics with forms of degree 78 has dimension at most 81
on a dense open set. For the four coordinate cubes
$z_1^3,\ldots,z_4^3$, the surviving monomials have exponents
$0,1,2$ on each of $z_1,\ldots,z_4$ and the remaining degree on
$z_0$, giving $3^4$ choices. A nonzero matrix minor preserves
this rank lower bound generically. On the other hand, 82 distinct
projective zeros would give 82 independent evaluations in degree
81, by taking for each one the product of linear forms vanishing
at each of the others but nonzero there.

The 81 simple affine zeros persist in disjoint neighborhoods under
small perturbations of the homogeneous coefficients. If there were
any additional projective zero, choose coordinates putting that
point at $[1:0:0:0:0]$. Arbitrarily small additions of linear
combinations of $z_0^2z_j$, $1\le j\le4$, to the four forms
preserve that zero and can make its affine derivative nonsingular.
All 82 simple roots would then persist under a further generic
perturbation, contradicting the rank bound. Hence there are no
other zeros, including at infinity.

\emph{Return to the PDE.}
The absence of roots at infinity bounds the norm of the homogeneous
cubic part below by $c\|z\|^3$ for some $c>0$, by compactness of
the unit sphere. This lower bound with $c/2$ persists for small
positive $\delta$ and small detunings. The limiting polynomial at
each fixed sufficiently small $\delta$ therefore has all its real
zeros in a common compact set. They are exactly the continuations
of the 49 simple real roots, by compactness and the implicit
function theorem. All unstable dimensions persist by hyperbolicity.

Fix such a $\delta$. All sufficiently close stationary solutions
lie on the local center manifold. In its divided equation, before
the amplitude scaling by $t$, the cubic lower bound and a remainder
of order $O_\delta(\|a\|^4)$ imply
$\|a\|^3\le C_\delta t^2\|a\|$ on a sufficiently small fixed
neighborhood, using equivalence of the fixed diagonal norms.
Thus the scaled roots stay bounded as $t\downarrow0$, ruling out
additional roots at intermediate scales. The same compactness and
implicit-function argument now gives exactly 49 continuations.
The physical center derivative is similar to the rescaled derivative
times $\delta t^2$, and the complement remains strictly stable
at fixed $\delta$. This proves the index and stability assertions.
The count concerns stationary solutions only.
\end{proof}

\paragraph{Nonlinear stability at simultaneous neutrality.}
The homogeneous state at the exact fourfold crossing is locally
asymptotically stable on its mass leaf, despite its four zero
eigenvalues. Indeed, denote the limiting cubic in the original
amplitude coordinates by $Q(a)$.
The enclosures above and the four mixed coefficients give
\[
 -(C_{13}+C_{31})>.97,\qquad
 -(C_{24}+C_{42})>.92,\qquad
 \sum_i |g_i|<1.87 .
\]
The two indicated terms in $-a^TQ(a)$ alone contribute at least
$2\sqrt{.97\cdot .92}\,|a_1a_2a_3a_4|$, enough to absorb the
entire mixed product. Keeping the diagonal terms gives
\[
 a^TQ(a)\le -10^{-4}\sum_i a_i^4
 \le -\tfrac1{40000}\|a\|_2^4 .
\]
This estimate with a smaller positive constant persists for
sufficiently small fixed $\delta>0$. The higher order remainder
is absorbable near zero. In particular
$d\|a\|_2^2/dt_{\rm phys}\le -c\delta\|a\|_2^4$ on the local center
manifold for some $c>0$. The center dynamics therefore converge
to zero, with amplitude $O(t_{\rm phys}^{-1/2})$ for fixed
$\delta$, and the strictly stable parabolic complement transfers
local asymptotic stability to the mass leaf.
Under a detuning with divided linear growth rates $O(t^2)$
the same estimate has only an additional term
$O(\delta t^2\|a\|_2^2)$ on the right. Thus the center dynamics
are trapped at amplitude $O(t)$ and higher-order stationary
solutions cannot escape the rescaling used in the count.

\section{Arbitrarily many attracting spacings at three sites}
\label{sec:stationary-spacing}

A single narrow interval of unstable wavenumbers can supply many
attracting patterns. The critical issue is stability to perturbations
whose wavelength is much longer than the pattern. Two slowly diffusing
conserved enzyme totals couple to the amplitude even after the
homogeneous mass constraints are imposed. We keep both of these
variables in the spectral calculation.

\begin{theorem}[Many spacings on long intervals]\label{thm:stationary-spacing}
There are positive rate constants, two positive diffusivities and
three positive conserved masses per unit length for the three-site
sequential distributive chain with one shared kinase and one shared
phosphatase, and an open interval $I\subset(0,\infty)$, with the
following properties. Every nonnegative well-mixed trajectory on the
prescribed mass leaf converges exponentially to the same equilibrium.
For every $L>0$ and each integer $j\ge1$ with
$j\pi/L\in I$, the Neumann problem on $(0,L)$ has a positive,
locally exponentially stable stationary solution on the prescribed
mass leaf with leading cosine index $j$. Its even periodic extension
has least period $2L/j$. Hence the number of stable spacings at
identical data on one interval grows at least linearly with $L$.
Equivalently, on $(0,\pi)$ any prescribed finite count is possible by
rescaling both diffusion coefficients by the same factor.
\end{theorem}

These spacings sample a single band. The kinetic constants,
diffusivities and mean concentrations are fixed before $L$ is
chosen. The integrated masses scale with $L$, and the decay rate
may tend to zero as $L$ grows. The free enzymes diffuse more slowly
than their complexes.

\subsection{A quadratic contact with a stabilizing mean response}

Use the reactions
\[
 S_i+K\rightleftharpoons C_i\longrightarrow S_{i+1}+K,\qquad
 S_{i+1}+F\rightleftharpoons Q_{i+1}\longrightarrow S_i+F,
 \quad 0\le i<3 .
\]
In each forward and reverse arm the association, dissociation and
catalytic fluxes at equilibrium are respectively
$w(p_i+t_i,p_i,t_i)$ and $w(q_i+t_i,q_i,t_i)$, with
\[
 p=(100,10,1),\qquad q=(1/10,1/10,1/10),\qquad
 t=(1/100,1,10).
\]
In the order $(S_0,\ldots,S_3,C_0,\ldots,C_2,Q_1,\ldots,Q_3,K,F)$
choose capacities
\[
 c_{\rm aux}=(100w,10w,10w,w,100w,10w,10w,100w,w/100,10w,10,1).
\]
Put $D=\operatorname{diag}(I_{10},\delta I_2)$, take equilibrium
$c_*=D^{-1}c_{\rm aux}$ and divide the specified fluxes by the
equilibrium reactant monomials to obtain the rate constants.
The parameters $w,\delta$ will be fixed positive numbers.

Write $(x,e)=D(c-c_*)=y$ and use time $\tau=\delta t_{\rm phys}$ and
space $\xi$. With $C$ summing the kinase and phosphatase complexes
in separate rows, the equations are
\begin{align*}
 \delta x_\tau &= f(y)+x_{\xi\xi},&
 e_\tau &=-Cf(y)+e_{\xi\xi},\\
 f(y)&=Ax+Be+\tfrac12 b(y,y),&
 (e+\delta Cx)_\tau&=(e+Cx)_{\xi\xi}.
\end{align*}
Here $A,B$ are the derivatives of the first ten components of the reaction field in
the indicated coordinates. In particular $A$ is independent of $w$,
$B=w B_0$, and $b$ is independent of both parameters. Each association
contributes to $b(u,v)$ the product
$(u_{S}v_E+v_{S}u_E)$ times its flux divided by the product of the
two auxiliary reactant capacities, with a minus sign at $S$ and a
plus sign at the complex. The total $\boldsymbol1^Tx$ obeys the
autonomous heat equation with diffusivity $1/\delta$. It vanishes
pointwise for the stationary profiles. On a fixed mass leaf its
quotient spectrum on any given bounded interval is strictly negative.
We can therefore work on $\boldsymbol1^Tx=0$. The remaining conserved
quantity is the mean of the two-vector $e+\delta Cx$.

The clamped matrix $A$ is an irreducible Markov generator in column
convention with stationary probability vector $\pi$ proportional to
the first ten capacities. Its restriction to the zero-sum subspace
is Hurwitz. In fact for the well-mixed problem the mass constraints
impose $e=-\delta Cx$ everywhere on the given leaf. The nonnegative
substrate simplex bounds $|x|$ independently of $\delta$ and uniformly
for $w$ in a compact neighborhood of the contact weight below. Since
each quadratic term contains an enzyme factor, $|f(y)-Ax|\le
c\delta |x|$ there for a fixed $c$. On the zero-sum subspace take
$P_0>0$ solving $A^T P_0+P_0 A=-I$. Thus
\[
 \delta\frac{d}{d\tau}(x^TP_0 x)
 \le -(1-2c\delta\|P_0\|)|x|^2.
\]
The nonnegative mass leaf is compact and forward invariant by mass
action, proving global exponential convergence for small $\delta$.

Write $R_s=(sI-A)^{-1}$ for $s>0$ and
$R_0=(\pi\boldsymbol1^T-A)^{-1}$, used at zero only on zero-sum
right sides. The quantities
\begin{gather*}
 F_s=I+CR_sB,\qquad d(s)=\det(sI-A)/s,\\
 P(s,w)=d(s)\det F_s=d(s)+wT_1(s)+w^2 V(s)
\end{gather*}
extend regularly to zero, since $\boldsymbol1^TB=0$.
The polynomial identity follows by the determinant lemma applied
to $sI-A+wB_0C$. The polynomials $d,T_1,V$ have degrees $9,8,7$.
All their coefficients are positive except that of $s^2$ in $V$,
which is negative. In particular $\operatorname{tr} F_s>0$.
There is a contact $(z,w_*)$ with
\[
 0.117<z<0.118,\quad 11<w_*<12,\qquad
 P=P_s=0,\qquad P_w<0,\qquad P_{ss}>0.
\]
To reproduce the contact, set
$N=dV'-d'V$ and $E=T_1' V-T_1 V'$. Then $z$ is a root of
$dE^2+T_1 EN+VN^2$ and $w_*=N(z)/E(z)$.
The exact bracket and coefficient checks are given below.
For this weight $\exp(-2u)P(\exp u,w_*)$ has strictly positive
second derivative everywhere by the coefficient signs. Thus
$\det F_s>0$ at every $s\ge0$ except $s=z$.

We record the spectral return to $\delta>0$. At zero frequency the
coordinates $(x,e+\delta Cx)$ make the constrained fast block
$(A-\delta BC)/\delta$, strictly stable on $\boldsymbol1^Tx=0$
for small $\delta$. The two conserved zeros are semisimple.
For frequency $q>0$ set $s=q^2$. Eliminating $x$ for an eigenvalue
$\lambda$ in slow time with $\operatorname{Re}\lambda\ge0$ gives
\[
 \left[\lambda(I+\delta C R_{s+\delta\lambda}B)
                 +s F_{s+\delta\lambda}\right]e=0.
\]
The transfer $CR_\zeta B$ is bounded on the closed right half-plane,
with removable singularity at zero. Thus $\lambda/s$ is bounded
uniformly as $\delta\downarrow0$. At the contact weight, any sequence
of such roots as $\delta\downarrow0$ has, on taking subsequences,
$s\to s_0\in[0,\infty]$ and $\lambda/s$ tending to an eigenvalue of
$-F_{s_0}$, using $F_\infty=I$. This forces $s_0=z$ and $\lambda\to0$.
There the scaled determinant has a simple zero in $\lambda/s$
because $\operatorname{tr}F_z>0$. The simple real eigenvalue continues
analytically with sign opposite to $\det F_s$ nearby, since the
determinant at $\lambda=0$ after dividing the matrix by $s$ is
exactly $\det F_s$. This proves stability at all other positive
frequencies for fixed sufficiently small $\delta>0$. At $q_0=\sqrt z$
the eigenvalue has the expansion
\[
 \lambda(q,w)=\alpha_\delta(w-w_*)-G_\delta(q-q_0)^2+
 O\big((w-w_*)^2+|w-w_*||q-q_0|+|q-q_0|^3\big)
\]
with $\alpha_\delta>0$, $G_\delta\to G>0$ and
\[
 G=\frac{2z^2 P_{ss}(z,w_*)}{2d(z)+w_*T_1(z)} .
\]
Indeed at $\delta=0$ the small eigenvalue is
$-s\det F_s/\operatorname{tr}F_s+O((\det F_s)^2)$.

All coefficients in the next calculation are evaluated at $w=w_*$.
Let $e_*$ be the first column of $\operatorname{adj}F_z$ and let
$\phi$ be its first row normalized to $\phi e_*=1$. Put
\begin{gather*}
 r=(R_zBe_*,e_*),\quad X=R_0 B,\quad u=b(r,r)/4,\\
 e_2=-F_{4z}^{-1} C R_{4z}u,\quad h_2=(R_{4z}(u+Be_2),e_2).
\end{gather*}
The mean response $h_0^\delta=(x_0,e_0)$ and homogeneous changes
$Y_\delta M$ at prescribed mean $M$ are given by
\[
 x_0=R_0u+Xe_0,\quad e_0=-\delta Cx_0,\qquad
 Y_\delta=\binom X I (I+\delta CX)^{-1}.
\]
Thus $h_0^\delta$ has zero conserved mean. The actual diffusion flux
of the conserved quantities responds through
\[
 F^\delta=(C,I)Y_\delta,\qquad v^\delta=(C,I)h_0^\delta .
\]
For the critical Fourier projection define
\[
 \mathcal L_\delta(h)=
 \frac{-z\phi C R_z b(r,h)}
 {1+\delta\phi C(I-zR_z)R_z B e_*},\qquad
 H_\delta=-\mathcal L_\delta(h_0^\delta+h_2/2),\qquad
 L_\delta=\mathcal L_\delta Y_\delta .
\]
Indeed a stationary left null row is $(\phi C(I-zR_z),\phi)$.
The time derivative multiplies the first block by $\delta$ and
the second by one, giving exactly the displayed denominator when
paired with $r$. The projected quadratic forcing with $r$ and $h$
is therefore $\mathcal L_\delta(h)$. The cosine square rule gives
the factor $1/4$ in $u$ and the product with the second harmonic
gives the factor $1/2$ in $H_\delta$.

In the following inequalities take $\delta=0$ and abbreviate
$H=H_0$, $L_0=\mathcal L_0 Y_0$, $v=v^0$,
$T=\operatorname{tr}F^0$, $U=\det F^0$. Define
\[
 \beta=HT+L_0 v,\qquad
 \gamma=HU+L_0\operatorname{adj}(F^0)v,\qquad
 J_*=H(U+GT)+\beta(T+G)-\gamma .
\]
Exact rational and outward interval operations give
\begin{align*}
 4<H<5,\quad 21<G<22,\quad 121<T<122,\quad 4303<U<4304,\\
 379<\beta<380,\qquad 5601<\gamma<5602,\qquad
 79554<J_*<79555 .
\end{align*}
The replay \path{code/stationary_spacing.py} obtains $T_1,V$ by
evaluating the determinant at $w=0,\pm1$. It checks opposite signs
of $dE^2+T_1EN+VN^2$ at the rationals
\[
 z_- = 117088641626738716178441791118947095157\,10^{-39},
 \qquad z_+=z_-+10^{-39}.
\]
On that interval $E,V$ are nonzero, so substitution gives both
contact equations. The script evaluates the resolvents by
Cayley--Hamilton on the full clamped block, inverts the constrained
zero block over the rationals and checks the indicated enclosures
on the entire bracket. Nonvanishing of every interval denominator
is required. All strict signs persist at sufficiently small fixed
$\delta>0$. From now on suppress the dependence on this fixed
$\delta$, writing $H,G,L_c,v,F$ for $H_\delta,G_\delta,L_\delta,
v^\delta,F^\delta$ and taking $T,U,\beta,\gamma,J_*$ with these
coefficients.

\subsection{Periodic profiles and their long-wave spectrum}

\begin{proof}[Proof of Theorem~\ref{thm:stationary-spacing}]
For $\epsilon>0$ small put
\[
 w=w_*+\epsilon^2/\alpha_\delta,\qquad
 q=q_0+\epsilon\nu,\qquad
 A_\nu=\sqrt{(1-G\nu^2)/H}.
\]
Take $|\nu|$ small. In the variable $\theta=q\xi$ seek an even
$2\pi$-periodic stationary profile with the original masses. At
$\epsilon=0$ the linearization on this subspace has just the simple
kernel $r\cos\theta$. The complement is invertible from its range
in $L^2$ to $H^2$, by the separate Fourier blocks and the quadratic
high-frequency decay of their inverses. Solve the complementary
equations analytically with the implicit function theorem. Use an
analytically continued right eigenvector in mode one, equal to $r$
at contact, to measure amplitude $a$. The order $a^2$ complementary
terms at contact are $h_0^\delta+h_2\cos(2\theta)$. Translation
by $\pi$ changes the sign of $a$, so the projected scalar stationary
equation factors as
\[
 a\left[\lambda(q,w)-Ha^2+
      O\big((|q-q_0|+|w-w_*|)a^2+a^4\big)\right]=0 .
\]
Thus $a=\epsilon A_\nu+O(\epsilon^2)$ gives a positive profile
after adding the equilibrium and returning to physical variables.
This branch is analytic in $\epsilon,\nu$ near zero after division
by the appropriate powers of $\epsilon$. It has a nonzero first
harmonic, hence least period $2\pi/q$.

We now prove simultaneous stability on all sufficiently small
detunings. The proof uses the periodic linearization with
$\partial_\xi$ replaced by $q\partial_\theta+i p$, where
$|p|\le q/2$. This gives the spectrum on each Fourier class
$e^{i p\xi}\sum_{l\in\mathbb Z}y_l e^{i l q\xi}$. For $p=0$
the constrained mean and evenness will be imposed at the end.
At contact only $p=0$ has imaginary-axis spectrum. Its zero
eigenspace on $\boldsymbol1^Tx=0$ is semisimple of dimension
four, with vectors $r\cos\theta$, $ir\sin\theta$ and $Y_\delta M$.
Away from this cluster the spectrum stays uniformly to the left
under small perturbations. Indeed the diagonal diffusion operator
with bounded potential has imaginary parts of eigenvalues bounded
by the norm of the potential, by the $L^2$ inner product. The
large Fourier blocks have a uniform resolvent estimate of order
$l^{-2}$ in any fixed right half-plane. Compactness in $p$ and
continuity of the resolvent from $L^2$ to $H^2$ on the remaining
closed spectral region give the asserted separation.

For $p,\epsilon$ near zero the contour projection around zero
therefore gives an analytic four-dimensional invariant subspace.
Represent a vector there by its radial and phase coefficients
$b_1,b_2$ in $r\cos\theta,ir\sin\theta$ and the mean
$M$ of $e+\delta Cx$ in its periodic part. More precisely use the
contact spectral rows on the two first harmonics, normalized so
these coordinates are the identity on the four contact vectors.
This coordinate map stays invertible on the projected subspace.
Write $\mathcal M$ for the matrix of the slow-time generator there.
It is real in Fourier coefficients since the profile is real even.
Replacing $p$ by $-p$ conjugates $\mathcal M$ by
$\operatorname{diag}(1,-1,I_2)$. In addition the entire last block
row is exactly $-p^2$ times the mean of $e+Cx$ evaluated on the
chosen basis. The phase column at $p=0$ is zero by translation
invariance.

Here are the Taylor terms needed below. For $p=\epsilon k$,
use $M=\epsilon m$ and divide the matrix in $(b_1,b_2,m)$ by
$\epsilon^2$. The limit for bounded $k$ is
\[
 \mathcal M_*(k,\nu)=
 \begin{pmatrix}
 -2HA_\nu^2-Gk^2 & -2G\nu k & A_\nu L_c\\
 -2G\nu k & -Gk^2 & 0\\
 -2k^2 A_\nu v & 0 & -k^2 F
 \end{pmatrix}.
\]
For clarity, we justify this expansion directly on the invariant
subspace. At the homogeneous state, the critical two-by-two block
in the basis of exponentials is diagonal with entries
$\lambda(q+p,w)$ and $\lambda(q-p,w)$. Switching to the sum and
difference gives the two displayed mixed terms. A single
insertion of the profile's first harmonic shifts either exponent
out of the critical pair. Equivalently translation by $\pi$
conjugates the matrix for opposite profile amplitudes by
$\operatorname{diag}(-1,-1,I_2)$. Thus the correction in the
critical block starts at $a^2$. These assertions can be applied
with $a,q,w$ independent by using the profile from the
complementary equations, whether or not its scalar equation
vanishes. At $p=0$ the phase eigenvalue on the branch is zero.
The radial entry there is $-2Ha^2+o(a^2)$. To see this, eliminate
the stable complement at spectral parameter zero on the even
fixed-mass subspace. The resulting scalar derivative is the
derivative of the stationary equation above. Its Schur complement
at eigenvalue $\lambda'$ has derivative $-1+o(1)$ in $\lambda'$
since both off-diagonal blocks vanish at contact. This gives
the stated radial eigenvalue. Analyticity and the even dependence
on $a$ permit these order $a^2$ corrections to be taken at $p=0$
when computing the limit.

At first order in $a$ the map from $M$ to the radial coordinate
comes from projecting the Hessian on $r\cos\theta$ and $Y_\delta M$,
giving $aL_c$. The contact projection annihilates the image of
the contact generator, so changes of basis contribute nothing
to this derivative. To calculate the mean flux from the radial
coordinate, its basis vector has prescribed $M=0$. The constant
term of its first correction solves
$Ax+Be=-b(r,r)/2$, $e+\delta Cx=0$ at zero substrate sum,
since the first harmonic projection has no first-order radial
growth. This gives $2a h_0^\delta$ in the constant term.
The phase corrections to both couplings vanish at $p=0$ by parity.
At $a=0$ the mean and first harmonics decouple for every $p$.
Consequently these expansions, including the factor $-p^2$ in
the last row, have analytic remainders after the indicated scaling.
In particular the limit holds with all derivatives on compact
$k$-intervals.

At $\nu=0$, put $t=k^2$ and $A=A_0$. The phase eigenvalue is
$-Gt$. The characteristic polynomial of the other three coordinates
is
\begin{align*}
 &(\lambda+2HA^2+Gt)(\lambda^2+Tt\lambda+Ut^2)
      +2tA^2L_c\operatorname{adj}(\lambda I+tF)v\\
 &=\lambda^3+[2HA^2+(T+G)t]\lambda^2
       +[2A^2\beta t+(U+GT)t^2]\lambda
       +2A^2\gamma t^2+GU t^3 .
\end{align*}
Its coefficients are positive for $t>0$. The remaining cubic
Hurwitz inequality has left side
\[
 4HA^4\beta t+2A^2 J_* t^2+
 [(T+G)(U+GT)-GU]t^3>0 .
\]
This proves stability on every compact subinterval of
$0<|k|<\infty$ for small $|\nu|,\epsilon$. Two limiting regimes
require care.

\emph{Long modulations.}
For $k\ne0$ change the phase coordinate to $k b_2$.
Parity in $k$, vanishing of the phase column at zero and the
factor $k^2$ in the mean row make the exact scaled matrix in
these coordinates analytic in $t=k^2$ at zero. In fact it has
block form
\[
 \begin{pmatrix}a_0&B_1\\ t C_1&tD_1\end{pmatrix}
\]
with a scalar $a_0$ strictly negative near the origin. At
$t=\epsilon=\nu=0$ the slow Schur matrix
$D_1-C_1 a_0^{-1} B_1$ is
$\operatorname{diag}(-G,-F-vL_c/H)$. Its second block has
trace $-\beta/H$ and determinant $\gamma/H$, so both blocks
are Hurwitz. This proves stability uniformly for small $t>0$,
$|\nu|$ and $\epsilon$. Indeed a nonnegative-real-part eigenvalue tending
to zero would be $O(t)$ by elimination of the radial coordinate,
and its quotient by $t$ would limit to the spectrum of the
strictly stable Schur matrix.

\emph{Shorter modulations.}
If $p\to0$ and $|p|/\epsilon\to\infty$, scale $M=|p|m$ instead
and divide the matrix by $p^2$. The homogeneous first harmonic
block tends to $-GI_2$ by the dispersion expansion. Its profile
correction is $O(\epsilon^2/p^2)$ after scaling. Both coupling
blocks are $O(\epsilon/|p|)$, since they vanish at $a=0$ and
the mean row carries $p^2$. The mean block tends to $-F$.
The limiting matrix is Hurwitz. Together with the compact
regions already treated, a subsequence argument now gives
$\epsilon_0,\nu_0>0$ such that the entire spectrum for every
$0<|p|\le q/2$ lies strictly on the left whenever
$0<\epsilon<\epsilon_0$, $|\nu|<\nu_0$.

Finally fix one such $\epsilon$ and take
$I=(q_0-\epsilon\nu_0,q_0+\epsilon\nu_0)$, shrinking $\nu_0$ if
needed. For $q=j\pi/L\in I$, extend the Neumann problem evenly
to the circle of length $2L$. Its Fourier series splits into
the finitely many residue classes modulo $j$, represented by
$p$ in the preceding range including zero. The $p=0$ class is
even on the original cell, excluding the phase, and the prescribed
masses impose $M=0$. Its radial eigenvalue is strictly negative.
The other classes have already been treated without parity
restrictions. The independent substrate heat quotient adds only
strictly negative eigenvalues on the fixed leaf. Compact resolvent
on this fixed interval gives a spectral gap. Sectorial linearized
stability for the semilinear system on the Neumann $H^1$ space,
an algebra in one space dimension, yields local exponential
attraction. The number of integers with $j\pi/L\in I$ is
$L|I|/\pi+O(1)$, completing the proof.
\end{proof}

\section{Arbitrarily many stable spacings with a globally attracting chemical equilibrium}
\label{sec:balanced-passive-many}

We can also keep the interval fixed and impose strict passivity.
We increase the site count to place the critical modes in separate
bands. Site reflection splits off a stable block, leaving a scalar
equation whose zeros we can prescribe by varying the diffusivities.

\begin{theorem}[Many spacings with global chemical convergence]\label{thm:balanced-passive-many}
For every $m\ge2$ there is a sequential distributive chain on
$n=12m+2$ sites with one shared kinase and one shared phosphatase.
All concentrations at its specified equilibrium equal one, all
association rate constants equal two, and all dissociation and
catalytic rate constants equal one. Every complex diffuses strictly
more slowly than either of its free constituents.
Every nonnegative well-mixed trajectory on the equilibrium mass leaf
converges to that equilibrium. On $(0,\pi)$ with Neumann conditions
and these three integrated masses, a single choice of the parameters
has at least $m$ distinct locally exponentially attracting positive
stationary patterns with different leading spatial frequencies.
There are at least $2m$ distinct solutions counting both amplitude signs.

The construction passes through a point with exactly $m$ detached
stationary bands. The upper endpoints are the squares of any
prescribed positive integers $k_1<\cdots<k_m$ with
$k_{j+1}>3k_j$, in the normalization of the Neumann spectrum.
Only those modes are neutral on the fixed-mass space. Their growth
rates unfold independently by varying mobilities alone.
\end{theorem}

\subsection{Chemical dissipation and the symmetric family}

For the proof use the physical concentrations $S_i,K,F,C_i,Q_{i+1}$
of the chain
\[
 S_i+K\rightleftharpoons C_i\longrightarrow S_{i+1}+K,
 \qquad S_{i+1}+F\rightleftharpoons Q_{i+1}\longrightarrow S_i+F
 \qquad(0\le i<n).
\]
All reference complex concentrations equal one. The free enzymes
have equal reference concentration $a>0$. Allow arbitrary positive
reference substrate concentrations $S_i^*$ for now. Divide the
specified fluxes $(2,1,1)$ by their reactant monomials at this reference point
to get the rates. Write $X_i=S_i/S_i^*$, $U=K/a$, $V=F/a$.
The relative entropy
\[
 H=\sum_j c_j^* h(c_j/c_j^*),\qquad h(t)=t\log t-t+1
\]
has an exact dissipation formula. On edge $i$ take
$(A,B,C,D)=(UX_i,C_i,VX_{i+1},Q_{i+1})$ in that cyclic order.
The edge contribution to $\dot H$ is
\[
 -\sum_{P\to R}\big[P\log(P/R)-P+R\big]
 -(A-B)\log(A/B)-(C-D)\log(C/D)
 +(B-D)\log(U/V).
\]
Here the sum takes the four consecutive steps of the cycle, including
$D\to A$. Indeed the reaction pair for association and dissociation
has normalized fluxes $2A,B$ or $2C,D$. Split each association in
two and combine one copy with dissociation. The catalytic reactions
use the released free enzyme, which supplies the last logarithm.
On the prescribed leaf the sum of the last terms is
$a(V-U)\log(U/V)\le0$. Equality requires $U=V$ and equality of all
four entries on each cycle. Thus all $X_i$ have a common value $X$,
and all complexes equal $UX$. The enzyme total gives
$U=(a+n)/(a+nX)$, and
$X\sum S_i^*+2nUX$ is strictly increasing in $X$.
Hence equality occurs only at the reference state.

The closed leaf is compact and forward invariant. Every trajectory
enters the positive orthant at every positive time. Indeed free enzymes
are either present or released by some complexes, substrate is present
or released, and the two directed pathways then propagate positivity.
This follows successively by the scalar variation-of-constants formula.
An omega-limit point belongs to the positive orthant since it is the
time-one image of another point of the compact omega-limit set.
Constancy of $H$ there proves convergence. The quadratic dissipation
on the tangent is also strictly negative away from zero. Its zero
conditions are the linearizations of the equalities above, and the
derivative of the last scalar mass equation is positive. In particular
the homogeneous tangent is Hurwitz.

From now on $a=S_i^*=1$, $n=2r$, and
\[
 d_K=d_F=\epsilon e,\qquad d_{S_i}=D_i=D_{n-i},\qquad
 d_{C_i}=d_{Q_{n-i}}=\epsilon b_i,\qquad
 e+\sum_{i=0}^{n-1}b_i=1.
\]
Final parameters have $0<b_i<e$, $D_i>0$. We study the limit
$\epsilon\downarrow0$ with these parameters fixed. Reflection in
the site index exchanges the enzymes and maps $C_i$ to $Q_{n-i}$.
Call its two eigenspaces even and odd. The relative perturbations
of $(S_i,U,V,C_i,Q_{i+1})$ are denoted by $(x_i,u,v,c_i,q_{i+1})$.
The even block is strictly stable at every positive spatial strength
$s$ for $\epsilon>0$. In the quadratic part of the entropy formula the only term
without a definite sign vanishes when $u=v$, without any mass
constraint. Diffusion adds a strictly negative form.

\subsection{A scalar odd transfer with uniform spectral return}

Let $B$ be the incidence matrix with columns
$\mathbf e_{i+1}-\mathbf e_i$ for $0\le i<n$,
$L_0=BB^T$ and $D=\operatorname{diag}(D_i)$. Put
\[
 x(s)=2(L_0+sD)^{-1}(\mathbf e_n-\mathbf e_0),\qquad
 f(s)=1+\sum_{i=0}^{n-1} b_i x_i(s).
\]
The inverse at $s=0$ acts on odd vectors, so $x_i(0)=2(i-r)$.
In this subsection assume $D_i>0$. We prove that if $f(0)>0$,
$f$ has only simple positive zeros and $f$ is negative precisely
in $m$ separated bounded intervals, then for small $\epsilon>0$
the full pencil has precisely these bands up to small shifts of
their endpoints. There is one simple positive real eigenvalue
inside each band and the rest of the spectrum is strictly stable,
including the complementary spectrum at the endpoints. All statements
hold also for parameters tending to the specified positive values
as $\epsilon\downarrow0$.

For an odd eigenmode $v=-u$, $x_{n-i}=-x_i$, $q_{n-i}=-c_i$.
Clamp $u=1$ and solve the substrate and complex equations at
spectral parameter $\lambda$. Their homogeneous part at $u=0$
is a finite irreducible first-order reaction generator, with a
negative diagonal killing term for $s>0$. At $s=0$ its unique
conservation zero is even. This argument also applies at
$\epsilon=0$ since killing the free substrate states suffices by
irreducibility. Thus the odd clamped system has an analytic inverse
near every $\Re\lambda\ge0$, $s\ge0$, including at $\epsilon=0$.
Denote its solution by $x,c,q$, suppressing the arguments. We have
\[
 c_i=\frac{2(x_i+1)}{2+\lambda+s\epsilon b_i}.
\]
Replacing the free kinase row by the sum of that row and the kinase
complex rows gives exactly
\begin{equation}\label{eq:balanced-passive-transfer}
 G(\lambda,s,\epsilon)=\lambda\left(1+\sum_i c_i\right)
       +s\epsilon\left(e+\sum_i b_i c_i\right)=0.
\end{equation}
This scalar elimination preserves zero multiplicity. At
$\epsilon=\lambda=0$ we have $c_i=x_i+1$ and $q_i=x_i-1$.
Eliminating the complexes gives precisely $x(s)$ above, so
\[
 1+\sum_i c_i=n+1-x_n(s),\qquad e+\sum_i b_i c_i=f(s).
\]
Here and below sums over kinase complexes run from $0$ to $n-1$.
On the positive half of the chain $x(s)$ is positive and increasing,
with increments at most two and strictly less than two for $s>0$.
Indeed the midpoint is grounded, the inverse of the grounded
tridiagonal matrix is strictly positive, the increments increase
outwards by $sD_i x_i$, and the terminal increment is
$2-sD_n x_n$. In particular $n+1-x_n(s)\ge1$.

A root with $\Re\lambda\ge0$ cannot escape to
$|\lambda|+s\to\infty$. The free substrate equations and the formula
for $c_i$ give
\[
 \|x\|_\infty\le
 \frac{C(1+\|x\|_\infty)}{|\lambda|+s}
\]
for a constant depending on $\min D_i>0$.
In fact the substrate equations have diagonal part
$\lambda+sD_i$ and all remaining coefficients bounded, with
$|c_i|\le1+\|x\|_\infty$. In \eqref{eq:balanced-passive-transfer}
the terms at $x=0$ are
\[
 \lambda+s\epsilon e,\qquad
 \frac{2(\lambda+s\epsilon b_i)}{2+\lambda+s\epsilon b_i}.
\]
Their arguments lie in one closed quadrant, so their sum has modulus
at least $1/\sqrt{2}$ times the sum of the moduli. Reintroducing $x$
changes the sum by at most $\|x\|_\infty$ times that sum of moduli.
This proves the assertion for $\epsilon>0$.

In the compact range at $\epsilon=0$, a nonzero limiting
root would give $1+\sum_i c_i=0$. Both local enzyme totals
then vanish to first order. The real part of the quadratic
entropy identity has enzyme correction
$\Re[(\bar u-\bar v)\sum_i(c_i-q_{i+1})]=-|u-v|^2<0$,
contradicting $\Re\lambda\ge0$. Thus only the simple limiting
root $\lambda=0$ can matter, even at $s=0$.
By analytic implicit solution on compact $s$ intervals,
\[
 \lambda=-s\epsilon\left(\frac{f(s)}{n+1-x_n(s)}+O(\epsilon)\right)
\]
where the parenthesized expansion holds with one $s$ derivative.
The factor $s\epsilon$ is exact by \eqref{eq:balanced-passive-transfer}.
The exact zero test at $s>0$ is
$e+\sum b_i c_i(0,s,\epsilon)=0$. This proves the claimed spectral return.

\subsection{Creating arbitrarily many independent bands}

Multiply all mobilities by a common small $\mu>0$, so that
the Neumann samples are $s=\mu k^2$. Put
$p=2m$, $\ell=p$, $r=3\ell+1$ and $n=2r$. On the central sites
$|i-r|\le p$ put $D_i=1$ and on all exterior sites put
$D_i=\delta$, initially zero. Use the three baseline weights $b^0$
given by
\[
 b^0_{r-2\ell-2}=\tfrac14,\quad
 b^0_{r+\ell}=b^0_{r+3\ell}=\tfrac18,
\]
with all other entries zero. For $X_j=x_{r+j}(s)$ the baseline
function is
\[
 f_0(s)=1+\frac{X_{\ell}+X_{3\ell}-2X_{2\ell+2}}8.
\]
At $\delta=0$, $X_j$ is affine with slope two for $j\ge p$,
hence $f_0(s)=0$ identically. For every $\delta\ge0$ the sequence
$X_j$ on $0\le j\le r$ is convex and its successive increments
are at most two by the grounded equation. Thus
$X_\ell+X_{3\ell}\ge2X_{2\ell}$ and $f_0(s)\ge0$.
This last inequality prevents unwanted high-frequency bands.

At $\delta=0$, the first $p$ positive entries are
$2(T+sI)^{-1}\mathbf e_p$ where $T$ is the grounded path
Laplacian with diagonal $(2,\ldots,2,1)$ and neighboring entries
$-1$. Write $P(s)=\det(T+sI)$. The polynomials $P(s)X_j(s)$,
$1\le j\le p$, form a basis of polynomials of degree less than $p$.
Indeed the cofactor for $j,p$ equals the leading principal minor
of order $j-1$ of $T+sI$, of degree $j-1$.
Choose real $h_j$ so that
\[
 1+\sum_{j=1}^p h_j X_j(s)
 =
 R(s):=\frac{\prod_{i=1}^m
 (s-\mu(k_i-1/2)^2)(s-\mu k_i^2)}{P(s)} .
\]
This is possible since the numerator and denominator are monic
of the same degree. Select $H_j>|h_j|+1$. For a small number
$\eta>0$ form $b$ from $(1-\eta)b^0$ by adding
$\eta(H_j+h_j)/2$ at $r+j$ and $\eta(H_j-h_j)/2$ at $r-j$.
As always take $e=1-\sum b_i$, so in the limit $\eta=0$,
$e=1/2>\max b_i^0$. At $\delta=0$ these choices give
$f=\eta R$. The sign arrangement now gives the desired isolated
Neumann crossings, since each lower endpoint is strictly between the
previous lattice square and its designated upper endpoint.

Add a common $\zeta>0$ to all $n$ weights and take $\delta>0$.
At fixed $\mu,\eta$ we can restore the exact upper endpoints
by changing the $h_j$ continuously, tending to their initial values
as $\zeta,\delta$ tend to zero. Indeed the matrix
$(X_j(\mu k_i^2))_{i,j}$ has rank $m$ at $\delta=0$ by polynomial
interpolation and $P>0$. Use any invertible $m$ columns.
Changes on compact $s$ intervals are small in $C^1$.
For unbounded $s$ the new function is
\[
 (1-\eta) f_0(s)+
 \eta\left(1+\sum_{j=1}^p h_j X_j(s)\right)-\zeta X_r(s).
\]
Here $X_j\le2/s$ for $j\le p$, since the nonnegative second
difference at $j$ is $sX_j$ and both neighboring increments are
between zero and two. Also $X_r\le2r$. Hence, for fixed $\eta$,
this expression stays strictly positive beyond a fixed large cutoff
as $\zeta,\delta\to0$. All $b_i$ are now positive and less than $e$.

Finally take $\epsilon>0$ sufficiently small. Apply the same rank
argument to the exact zero test in \eqref{eq:balanced-passive-transfer},
with these fixed positive $\delta,\zeta$, to restore the upper
endpoints by a further small change of $h_j$. Implicit differentiation
at the simple roots gives rank $m$ also for the growth rates, since
the row factors $-s\epsilon/G_\lambda$ are nonzero.
The spectral return proves all claimed linear conclusions.
Choosing $\epsilon$ sufficiently small enforces
$\epsilon b_i<\min(e\epsilon,D_i)$ on each complex and the strict
inequalities persist under small changes of the mobilities.

\subsection{Mixed cubic signs from a third moment}

All sign limits below are taken first in $\epsilon$, then
$\delta,\zeta$, then $\eta$, and finally $\mu$, tending to zero.
Thus the choices in the construction are made in the reverse order.
For every fixed $m$ and the specified finite list of indices no
uniformity in that list is necessary.

Use amplitudes along the odd critical eigenvectors with $u=1$,
in the ordinary cosine convention. All quadratic responses are even
by site reflection. The critical projections of the quadratic terms
vanish. There are no resonances other than pair cancellation through
degree three by the condition on $k_i$. The physical cubic matrix
is obtained by multiplying each row of the cubic matrix of the
following static enzyme diffusion feedback by a negative factor.
\[
 e U+\sum_{j=0}^{n-1}b_j C_j .
\]
More precisely, if $M_{ih}$ is the coefficient of $a_i a_h^2$
in its $k_i$ cosine after clamped static elimination, the physical
coefficient is
\[
 -\frac{s_i\epsilon}{G_\lambda(0,s_i,\epsilon)}M_{ih},
 \qquad s_i=\mu k_i^2.
\]
To see this, write the odd linear pencil in the form
$\lambda I-A$ and let $q(\lambda)$ be the clamped vector with
$u=1$. The product $(\lambda I-A)q(\lambda)$ vanishes in all but
the free kinase row in odd coordinates, where it equals $G$.
A left nullvector normalized to one in that row has pairing
$G_\lambda$ with $q(0)$ by differentiation. All other rows can
indeed be eliminated by the clamped inverse. At second order the
stationary equations on the stable complement give exactly the
center-manifold coefficients, since the center linear and quadratic
terms vanish. At third order one may add any linear image under $A$
without affecting the left projection. Choose the cubic correction
with $u=0$ so that all clamped rows vanish in the residual.
The kinase row is then equal to the total kinase row, for which
reaction contributions cancel exactly. This gives the displayed
formula. Its denominator is positive by the spectral return.

Here are the static equations permitting passage to the singular
limit in the coefficients $M_{ih}$. At any fixed nonconstant
harmonic, write the enzyme rows as their conserved diffusion
balances, dividing by the common nonzero factor $-s\epsilon$.
At $\epsilon=0$ the complex equations give
\[
 C_j=U S_j,\qquad Q_{j+1}=V S_{j+1}.
\]
Thus the free substrate flux on edge $j$ is
$U S_j-V S_{j+1}$. On an even quadratic harmonic the substrate
equation has matrix $L_0+sD$ since the new free enzyme corrections
are equal and cancel in the flux. The enzyme equation has scalar
coefficient $e+\sum b_j=1$. This remains nonsingular when
$\delta=0$, since the central diagonal entries of $D$ are positive.
For the homogeneous quadratic response use both fixed enzyme
totals and the substrate mass instead. On the even subspace the
homogeneous unknowns with zero forcing would have a constant free
substrate correction $Y$ and common free enzyme correction $W$,
satisfying $(n+1)W+nY=0$ and $(n+1)Y-2W=0$. Thus the mean system
is also nonsingular. The odd clamped cubic equations use the
grounded substrate inverse. Consequently all these coefficients
converge by ordinary matrix inversion as $\epsilon,\delta,\zeta,\eta$
tend successively to zero.

For the last limit $\mu\downarrow0$, put $x_j=2(j-r)$ and
$\Phi=\sum_i a_i\cos(k_i x)$, with $x$ here the spatial variable.
At first order the substrate perturbations tend to $x_j\Phi$
and free enzyme perturbations to $\Phi,-\Phi$. Resolve $\Phi^2$
into its mean and nonconstant cosine harmonics. For either part,
denote the second-order coefficients per unit of that part by
$Y_j,W$ for substrate and common enzyme. At a nonzero harmonic
the free substrate equation reads, in the limit,
\[
 L_0Y=B(x_j+x_{j+1})_{j=0}^{n-1},\qquad \sum D_j Y_j=0.
\]
Indeed before passage to the limit the left matrix is $L_0+sD$
and the forcing lies in the range of $B$, so the weighted
zero-sum identity holds exactly. The inverse on that constrained
space extends continuously to $s=0$ because the constant kernel is
transverse to the constraint. For the mean, the first equation is
unchanged and the constraints become
\[
 (n+1)W+\sum_{j=0}^{n-1}(Y_j+x_j)=0,\qquad
 \sum_{j=0}^{n}Y_j=2W.
\]
Since $B$ has full column rank,
$Y_{j+1}-Y_j=x_j+x_{j+1}$, or $Y_j=x_j^2/2-c$.
For the nonzero harmonics $c=c_+$ is the $D$-weighted mean of
$x_j^2/2$, hence nonnegative. For the mean let
$\bar c=2r(r+1)/3$ be the ordinary mean of $x_j^2/2$.
The two displayed constraints yield
\[
 c=c_0=\bar c\left(1-\frac{4}{(n+1)(n+3)-2}\right)>0.
\]

For each product of $\Phi$ with one of these quadratic parts,
the odd clamped cubic substrate coefficient $Z$ is determined
by
\[
 Z_{j+1}-Z_j=Y_j+Y_{j+1}-2W,\qquad Z_r=0.
\]
This follows by expanding the edge flux once more and using
$x_{j+1}-x_j=2$. Hence
\[
 Z_j=(x_j^3+2x_j)/6-(c+W)x_j .
\]
The corresponding cubic complex coefficient is $Z_j+Y_j+Wx_j$.
In particular $W$ drops out. Its weighted sum is
\begin{align*}
 A(c)&=\sum_{j=0}^{n-1}b_j^0
 \left(\frac{x_j^3+2x_j}{6}+\frac{x_j^2}2-c(1+x_j)\right)\\
 &=2\ell^3-\tfrac72\ell^2-4\ell-1+\tfrac12 c>0.
\end{align*}
The equality uses the values $-4\ell-4,2\ell,6\ell$
with weights $1/4,1/8,1/8$. The strict sign holds for $\ell\ge4$.

Thus in the iterated limit
\[
 M_{ii}=\tfrac12 A(c_0)+\tfrac14 A(c_+),\qquad
 M_{ih}=\tfrac12 A(c_0)+A(c_+)\quad(i\ne h).
\]
Indeed the projection of $\Phi$ times the mean of $\Phi^2$
contributes $1/2$ in either case. The projection of $\Phi^3$
has coefficients $3/4$ and $3/2$ respectively. All inequalities
$M_{hi}>M_{ii}>0$ for $i\ne h$ therefore persist for the actual
small positive parameters in the stated order of construction.
Dividing the amplitude equations by their positive row factors
$s_i\epsilon/G_\lambda$ gives cubic coefficients $-M_{ih}$.

To conclude, use the full-rank growth coordinates to set all the
row-normalized linear growth rates equal to $t^2$. The limiting
reduced equations after $a=t z$ and division by $t^3$ have
right sides $z_i(1-\sum_h M_{ih}z_h^2)$. At each of the two
nonzero axial roots on axis $i$ the diagonal derivatives are
$-2$ and $1-M_{hi}/M_{ii}$ for $h\ne i$. These are strictly
negative since the common limiting diagonal and strict limiting gap
imply the strict column inequalities just established. Restoring
the positive row factors preserves these signs. The implicit
function theorem, the stable complement and the parabolic
center-manifold argument of Theorem~\ref{thm:competition-cycles}
give $2m$ locally exponentially stable solutions
for small $t>0$. They are positive by closeness to the strictly
positive equilibrium. The $m$ leading frequencies distinguish
$m$ spacings even if reflected signs are identified.
This proves Theorem~\ref{thm:balanced-passive-many}.

\subsection{Reducing the number of sites}

\begin{corollary}\label{cor:balanced-passive-size}
The conclusion of Theorem~\ref{thm:balanced-passive-many}, including
the unit concentrations and the rate constants, holds with
\[
 n=4m+6\big(\lceil(2m)^{1/3}\rceil+1\big).
\]
If we allow the two free enzyme concentrations to decrease together
while retaining the identical reaction fluxes $(2,1,1)$, the same
conclusion holds with $n=4m+6$.
\end{corollary}

\begin{proof}
Keep $p=2m$. In both cases change only the outer length and baseline
weights, with one additional enzyme rescaling in the second case.
For the first assertion set
\[
 h=\lceil p^{1/3}\rceil+1,\qquad r=p+3h,\qquad
 e_0=1/h,\qquad w=(1-e_0)/2,\qquad
 \rho=(1+1/(2wh))/2.
\]
Here $h\ge3$, $0<\rho<1$. Average the following $h$ baseline
weight vectors over $j=p+h,\ldots,p+2h-1$. Each assigns
$w,w\rho,w(1-\rho)$ at site offsets $-j,j-h,j+h$ from the
center, with zero elsewhere. Every resulting weight is at most
$w/h<e_0$, since the three sets of offsets are disjoint.
The baseline function is the average of
\[
 1+w[-X_j+\rho X_{j-h}+(1-\rho)X_{j+h}].
\]
Linear interpolation extends the convex sequence $X$ to a convex
function of slope at most two. The weighted mean of the last two
indices is $j-1/(2w)$, proving nonnegativity. At $\delta=0$
the three entries are on the affine part of slope two and equality
holds identically. Thus all the transfer and detuning arguments
apply unchanged.

For the cubic calculation write $T(x)=x(x+1)(x+2)/6$.
The contribution at $c=0$ from each vector equals
\begin{align*}
 &w\big[T(-2j)+\rho T(2j-2h)+(1-\rho)T(2j+2h)\big]\\
 &\qquad=2j\big[(1-e_0)h^2-1-e_0j\big]
             +(1/3-e_0)h^2-1/3.
\end{align*}
Multiplying the bracket by $h$ gives at least
$h^3-h^2-3h+1-p\ge2h^2-6h+2\ge2$.
The whole expression is positive. Each cubic sum at $c\ge0$
adds $e_0 c$, proving the same strict competition.

For the second assertion put
$j=p+2$, $r=j+1$, $e_0=1/(4j)$ and $w=(1-e_0)/2$.
Place weights $w,1/4,w-1/4$ at offsets $-j,j-2,j$.
The baseline is $1+(X_{j-2}-X_j)/4$, nonnegative and zero
identically at $\delta=0$. The cubic sum at $c=0$ becomes
\[
 w[T(-2j)+T(2j)]+\tfrac14[T(2j-4)-T(2j)]
 =2j-1-2e_0 j^2>0.
\]
To secure strict passivity take $a=e_0$ in the chemical family
and use free enzyme diffusivity $\epsilon e/a$ before the common
factor $\mu$. Thus $e/a$ tends to one, above every baseline weight.
In the scalar transfer only the coefficient of $\lambda$ changes,
from $1+\sum c_i$ to $a+\sum c_i$. The limiting derivative is
$a+n-x_n(s)\ge a>0$. The same quadrant argument uses the first term
$a\lambda+s\epsilon e$. At a nonzero limiting root with $\epsilon=0$,
the enzyme correction becomes $-a|u-v|^2$. The limiting nonconstant
static equations are unchanged. In the mean equations replace
$(n+1)W$ by $(n+a)W$ and $2W$ by $2aW$. Consequently
\[
 c_0=\bar c\left(1-\frac{4a}{(n+1)(n+a)+2an}\right)>0.
\]
The remaining argument for the cubic coefficients is identical.
\end{proof}

\subsection{Exponential multiplicity of stable mixed patterns}

\begin{theorem}[Exponential spatial multistability]\label{thm:balanced-exponential}
For either site count and either corresponding chemical family
in Corollary~\ref{cor:balanced-passive-size}, one can choose
strictly passive mobilities giving at least $2^m$ locally
exponentially stable positive stationary solutions with the
same three integrated masses. At least $2^{m-1}$ are distinct
up to reflection of the Neumann interval. Every one has all $m$
critical frequencies at leading order. This uses a different
choice of mobilities from the one producing pure leading modes.
\end{theorem}

\begin{proof}
The transfer and spectral argument survives a change in the
variance of the positive offsets. For either baseline in the
proof of Corollary~\ref{cor:balanced-passive-size}, retain the
same negative weight location $-j$ of weight $w=(1-e_0)/2$
and change the two positive locations and weights to
\[
 j-1,\quad j-2,\qquad
 \frac{1-2e_0}{2},\quad\frac{e_0}{2},
\]
respectively. Here the sign refers only to the offset.
The positive-side weight still sums to $w$ with weighted
first moment $wj-1/2$. Consequently the convexity bound
and its exact equality on the affine part remain valid.
Both offsets are at least $p$. In the averaged construction
each resulting weight is at most $w/h$ even if neighboring
terms overlap. In the small-enzyme construction each is at
most $w$. Thus strict passivity holds after restoration as
before, including for any convex combination of the old
and new baselines, with fixed $e_0$.

For this new choice the cubic sum at zero is
\[
 w T(-2j)+\frac{1-2e_0}{2}T(2j-2)+
 \frac{e_0}2 T(2j-4)=-2e_0(j-1)^2 .
\]
This follows from $T(-u)=-T(u-2)$.
In either case $c_+=2p(p+1)/3$ and
\[
 c_+< c_0=\frac{2r(r+1)}{3}
 \left(1-\frac{4a}{(n+1)(n+a)+2an}\right)
 < \frac{2r(r+1)}{3}.
\]
Indeed $0<a\le1$ and the subtracted fraction is less than
$1/r^2$ while $r\ge p+1$. We have
\[
 9(j-1)^2>r(r+1)+2p(p+1).
\]
In the averaged construction the difference is bounded below
by $6p^2+12ph-21p-21h+9>0$, using $j\ge p+h$ and $p\ge4$.
For the small-enzyme construction use $r=j+1$, $p=j-2$,
so the difference is $3(2j^2-5j+1)>0$.
Hence the new cubic value, also after the prescribed averaging
over $j$, satisfies
\[
 A(0)<-e_0(c_0+2c_+)/3 .
\]
The previous baseline had $A(0)>0$.
By linear interpolation of the weights choose the unique mixture
making $A(0)=-e_0(c_0+2c_+)/3$. Since $A(c)=A(0)+e_0c$,
the limiting cubic coefficients now satisfy
\[
 M_{ih}=0\quad(i\ne h),\qquad
 M_{ii}=e_0(c_0-c_+)/4>0 .
\]
In particular, after the same ordered small positive
perturbations, $M$ is close enough to this positive scalar
multiple of the identity that $y=M^{-1}\mathbf1$ is strictly
positive and $M+M^T$ is positive definite.

Set the normalized linear growth coordinates equal to $t^2$
as before. Each of the $2^m$ sign choices $z_i=\pm\sqrt{y_i}$
gives a root of the limiting rescaled amplitude equations.
Writing $Z=\operatorname{diag}(z_i)$ and $P$ for the diagonal
matrix of positive physical row factors, its actual leading
Jacobian is $-2PZMZ$. This is similar to
$-2P^{1/2} Z M Z P^{1/2}$, with strictly negative symmetric
part. Thus all the roots are hyperbolic attracting even when
the row factors differ greatly. They persist simultaneously
for all sufficiently small $t>0$ with stable complement.
Distinct choices remain distinct by their leading projections,
and a reflection orbit has size at most two.
\end{proof}

\begin{corollary}[Comparable spatial frequencies]
\label{cor:balanced-sidon}
In these constructions the condition $k_{i+1}>3k_i$ may be replaced
by requiring that every signed sum of four of the indices, allowing
repetitions, can vanish only by pair cancellation. In particular
all $m$ frequencies can lie within any specified relative width.
They may all be chosen even, in which case all $2^m$ solutions of
Theorem~\ref{thm:balanced-exponential} are distinct up to reflection.
\end{corollary}
\begin{proof}
Every step before cubic projection permits arbitrary distinct
positive integer indices. In the quadratic solves every forcing
is site-even, so a spatial resonance into a critical mode, which
is site-odd, causes no singularity. At cubic order the displayed
condition excludes all additional monomials by the cosine product rule.
For instance, take
\[
 k_i=2(K+2m^2 i+i^2),\qquad 0\le i<m,\quad K\ge2m^3.
\]
The ratio of maximum to minimum is less than two, excluding
a three-against-one equality. Equality between sums of two indices
forces equality of the corresponding sums of $i$ and separately of
$i^2$, since the latter sums lie in $[0,2m^2)$. The unordered pairs
therefore coincide. Increasing $K$ makes the ratio arbitrarily close
to one. Reflection leaves all even-mode projections unchanged, so
different sign choices cannot become identified.
\end{proof}

\part{The cost of chemical driving}
\section{Thermodynamic price of linear pattern onset}
\label{sec:thermodynamic-pattern-price}

How much chemical driving does a spatial instability require?
The irreversible catalytic arrows used so far assign no finite
ATP affinity. We now make the catalytic steps reversible and impose
a common fuel supply at all sites. Theorem~\ref{thm:thermo-site-bound}
gives a lower bound depending only on the site count. In particular
one cannot approach equilibrium at a fixed site count by allowing
kinetic rates or the diffusion contrast to diverge.
The bound concerns linear instability of a positive homogeneous
equilibrium. At nonzero affinity it leaves open the existence of
patterns far from that equilibrium.
The conventions for local detailed balance, emergent cycle affinities,
and entropy production follow Polettini and Esposito~\cite[Sections IV and V]{PolettiniEsposito2014}.

\subsection{A single-fuel reversible completion}

For $n\ge1$, orient the four reversible pairs on edge $i=0,\ldots,n-1$ as
\begin{align}
 S_i+K&\rightleftharpoons C_i,&
 C_i+\mathrm{ATP}&\rightleftharpoons S_{i+1}+K+\mathrm{ADP},
 \label{eq:thermo-kinase-pairs}\\
 S_{i+1}+F&\rightleftharpoons Q_{i+1},&
 Q_{i+1}+\mathrm{H_2O}&\rightleftharpoons S_i+F+\mathrm{P_i}.
 \label{eq:thermo-phosphatase-pairs}
\end{align}
The nucleotide, phosphate, and water activities are positive spatially
uniform chemostats.  All logarithms of activities and rate ratios use fixed
standard concentrations, so their arguments are dimensionless.
If molecular charge balance includes protons, their buffered activity is
held fixed and absorbed into the transformed chemical potentials; the
displayed affinity is understood with that fixed-pH convention.
After absorbing chemostat activities into the rate constants, each internal
pair has mass-action rates
\[
 v_e^+(c)=k_e^+c^{y_e},\qquad
 v_e^-(c)=k_e^-c^{y'_e},\qquad
 s_e=y'_e-y_e.
\]
Here $y_e,y'_e\in\mathbb N^{3n+3}$ contain only internal species; in particular
the chemostatted internal field remains quadratic.  Write
$S=(s_e)_{e=1}^{4n}$.  Its three conserved internal totals are substrate,
kinase, and phosphatase totals, counting each bound complex once in its
appropriate totals.  Let $W$ be the corresponding three-row matrix.
Then $WS=0$ and $\operatorname{rank}S=3n$.

This is a thermodynamically consistent \emph{effective} catalytic mechanism.
The reverse kinase catalytic step has three reactants before chemostatting;
it is not asserted to describe one elementary molecular collision.
An elementary nucleotide-binding resolution would add intermediates and
require a separate return argument.  The statements below concern exactly
the internal mass-action completion just specified.

\begin{proposition}[Cycle consistency and local force bounds]
\label{prop:thermo-cycle-consistency}
The internal cycle space has the $n$ basis vectors $z_i$ which traverse the
four forward pairs on edge $i$.  Each cycle converts one ATP and one water
into one ADP and one phosphate.  Local detailed balance therefore requires
\begin{equation}
 z_i^T\log(k^+/k^-)=\mathcal A,
 \qquad
 \mathcal A=
 \frac{\mu_{\mathrm{ATP}}+\mu_{\mathrm{H_2O}}
       -\mu_{\mathrm{ADP}}-\mu_{\mathrm{P_i}}}{RT},
 \label{eq:thermo-common-affinity}
\end{equation}
with the same $\mathcal A$ at every site.  Equality of these cycle products
is also sufficient for a choice of standard chemical potentials consistent
with the full reversible mechanism and chemostats.

At any positive homogeneous steady state, the four net pair currents on
edge $i$ are equal to some $j_i$.  If $\mathcal A>0$, then $j_i>0$ and the
four local forces
\[
 f_e=\log\frac{v_e^+(c_*)}{v_e^-(c_*)}
\]
are positive and sum to $\mathcal A$.  Consequently $0<f_e<\mathcal A$.
For $\mathcal A<0$ all signs reverse, and at $\mathcal A=0$ every net
pair current vanishes.
\end{proposition}

\begin{proof}
The left-kernel equations for $S$ give
$\ell_{C_i}=\ell_{S_i}+\ell_K=\ell_{S_{i+1}}+\ell_K$ and
$\ell_{Q_{i+1}}=\ell_{S_{i+1}}+\ell_F=\ell_{S_i}+\ell_F$.
Thus all $\ell_{S_i}$ are equal and the left kernel has precisely three
free coordinates.  The $n$ disjoint four-pair cycles are independent and
therefore form a basis of $\ker S$.  In the full stoichiometric matrix their
external images are the same nonzero ATP-hydrolysis vector.  Its cycle
space consists of combinations $\sum_i b_i z_i$ with $\sum_i b_i=0$.
The Wegscheider conditions are exactly equality of the $n$ cycle products.
Equivalently, a vector of log rate ratios annihilating this full cycle
space belongs to the image of the transposed full stoichiometric matrix;
it is the negative standard chemical-potential difference vector divided
by $RT$.  This proves sufficiency as well as necessity.

At a homogeneous steady state, balance at $C_i$ and $Q_{i+1}$ equates the
two currents on each arm.  Balance at $S_0$, followed successively by
$S_1,\ldots,S_{n-1}$, equates the kinase and phosphatase currents on each
edge.  Each force has the sign of its net current because
$(v^+-v^-)\log(v^+/v^-)$ is nonnegative and vanishes only when $v^+=v^-$.
The concentration factors telescope around $z_i$, so the sum of its four
forces is \eqref{eq:thermo-common-affinity}.  This proves every sign and
the zero-affinity assertion.
\end{proof}

\subsection{A conserved-kernel metric and an explicit affinity margin}

Diffusion-compatible contraction already excludes spatial instability in
the broader results of Aminzare and Sontag~\cite[Theorems 2--3]{AminzareSontag2012}.
Here the conserved zero directions require a semidefinite chemical energy
and an explicit correction following its kernel.  The following matrix
argument supplies that correction and its quantitative margin.

\begin{lemma}[Conserved-kernel perturbation margin]
\label{lem:thermo-kernel-metric}
Let $M_0$ be a real symmetric negative semidefinite matrix, with smallest
positive eigenvalue $\gamma>0$ of $-M_0$ on $(\ker M_0)^\perp$.
Let $M=M_0+E$ satisfy $z^TM=0$ for every $z\in\ker M_0$ and
$\|E\|_2\le\delta$.  Let $D$ be real symmetric positive definite, with
$d_-I\le D\le d_+I$, and set $r=d_-/d_+$.  If
\begin{equation}
 \delta\le\frac{\gamma r}{4},
 \label{eq:thermo-delta-margin}
\end{equation}
then $M-\zeta D$ is Hurwitz for every $\zeta>0$.
The nonzero homogeneous spectrum of $M$ is also strictly stable, and its
zero eigenvalues are semisimple.
\end{lemma}

\begin{proof}
In an orthonormal decomposition into $(\ker M_0)^\perp$ and $\ker M_0$,
conservation gives
\[
 M_0=\begin{pmatrix}-C&0\\0&0\end{pmatrix},\qquad
 M=\begin{pmatrix}A&B\\0&0\end{pmatrix},\qquad
 C\ge\gamma I,
\]
where $A+A^T\le-2(\gamma-\delta)I$ and $\|B\|_2\le\delta$.
In particular $A$ is invertible, $Z=-A^{-1}B$ satisfies
$t:=\|Z\|_2\le\delta/(\gamma-\delta)$, and
\[
 P=\begin{pmatrix}I&Z\\0&I\end{pmatrix},\qquad
 P^{-1}MP=\diag(A,0).
\]
The positive metric $G=P^{-T}P^{-1}$ obeys
\[
 GM+M^TG\le0,\qquad \|G-I\|_2\le t+t^2.
\]
The latter bound follows by separating the off-diagonal blocks $-Z,-Z^T$
from the diagonal block $Z^TZ$.  Since $0<r\le1$, condition
\eqref{eq:thermo-delta-margin} implies
\[
 t\le\frac{r}{4-r}\le\frac r3,\qquad
 t+t^2\le\frac{4r}{9}<r.
\]
The transformed diffusion remains symmetric with the same eigenvalue bounds,
and hence
\[
 GD+DG\ge2\{d_--d_+(t+t^2)\}I>0.
\]
It follows that
$G(M-\zeta D)+(M-\zeta D)^TG<0$ for every $\zeta>0$.
Evaluation on a complex eigenvector proves strict negative real part.
The block diagonalization also proves the homogeneous assertions.
This argument includes arbitrarily small positive $\zeta$; it does not
replace that endpoint by an appeal to ordinary Hurwitz openness.
\end{proof}

At a positive homogeneous steady state of
\eqref{eq:thermo-kinase-pairs}--\eqref{eq:thermo-phosphatase-pairs}, define
\begin{align}
 H&=\diag(1/c_{*,i}),&
 \tau_e&=\tfrac12(v_e^+(c_*)+v_e^-(c_*)),\nonumber\\
 L&=H^{1/2}S\diag(\tau_e)S^TH^{1/2},&
 \Lambda&=\operatorname{tr}L,
 \label{eq:thermo-coercivity-resources}
\end{align}
and let $\gamma$ be the smallest positive eigenvalue of $L$.
Both $\Lambda$ and $\gamma$ are positive rates; $\Lambda$ is a
traffic-weighted relaxation scale, not an entropy production rate.
The ratio $\gamma/\Lambda$ measures the gap after removing common time
rescaling.  For positive diagonal diffusion put $\kappa_D=d_+/d_-$.

\begin{theorem}[Thermodynamic lower bound for any linear spatial onset]
\label{thm:thermo-affinity-margin}
For every $n\ge1$, every positive mass-action realization of the stated
single-fuel completion satisfying local detailed balance, every positive
homogeneous steady state, and every positive diagonal diffusion matrix $D$,
the condition
\begin{equation}
 \tanh\frac{|\mathcal A|}{2}
 \le \frac{\gamma}{4\kappa_D\Lambda}
 \label{eq:thermo-affinity-exclusion}
\end{equation}
implies that $J-\zeta D$ is Hurwitz for every $\zeta>0$.
Consequently any stationary or oscillatory linear onset at a positive
spatial wave number necessarily satisfies
\begin{equation}
 |\mathcal A|>
 2\operatorname{arctanh}\frac{\gamma}{4\kappa_D\Lambda},
 \qquad
 \frac{\kappa_D\Lambda}{\gamma}
 >\frac{1}{4\tanh(|\mathcal A|/2)}.
 \label{eq:thermo-price}
\end{equation}
These necessary conditions leave both onset and subsequent pattern
stability to be decided.
\end{theorem}

\begin{proof}
Set $j_e=v_e^+(c_*)-v_e^-(c_*)$ and
$b_e=H^{1/2}s_e$.  Direct differentiation of the paired mass-action rates
gives the exact identity
\begin{align*}
 H^{1/2}JH^{-1/2}
 &=-L+E,\\
 E&=\sum_e\frac{j_e}{2}
    H^{1/2}s_e(y_e+y'_e)^TH^{1/2}.
\end{align*}
In this normalization $\tau_e=(v_e^++v_e^-)/2$ and
$j_e/(2\tau_e)=\tanh(f_e/2)$.
For each internal pair in this network, $y_e$ and $y'_e$ have disjoint
supports: one is a bound complex and the other consists of a free substrate
and enzyme.  Therefore
\[
 \|H^{1/2}(y_e+y'_e)\|_2=\|b_e\|_2,
 \qquad
 \sum_e\tau_e\|b_e\|_2^2=\Lambda.
\]
Proposition~\ref{prop:thermo-cycle-consistency} and the rank-one operator
norm now imply
\[
 \|E\|_2\le
 \sum_e\tau_e\left|\tanh\frac{f_e}{2}\right|\|b_e\|_2^2
 \le\Lambda\tanh\frac{|\mathcal A|}{2}.
\]
The kernel of $L$ is $H^{-1/2}\operatorname{im}W^T$.
Since $WJ=0$, it is also a left kernel of $H^{1/2}JH^{-1/2}$, exactly the
conservation hypothesis of Lemma~\ref{lem:thermo-kernel-metric}.
Finally $D$ commutes with $H$ because both are diagonal.  Applying that
lemma with $r=1/\kappa_D$ proves the all-wave-number assertion.
The inverse hyperbolic tangent is well-defined because $0<\gamma\le\Lambda$
and $\kappa_D\ge1$.  Taking the contrapositive proves
\eqref{eq:thermo-price}.
\end{proof}

\begin{corollary}[A normalized gap and the necessary singular resource]
\label{cor:thermo-normalized-gap}
In any family satisfying $\gamma/\Lambda\ge g_0>0$ and
$\kappa_D\le k_0<\infty$, no positive-wave-number linear onset occurs for
\[
 |\mathcal A|\le2\operatorname{arctanh}\frac{g_0}{4k_0}.
\]
This includes compact positive kinetic, equilibrium-concentration, and
diffusion families of fixed site count.  Conversely, along any sequence of
such linear onsets with $|\mathcal A|\to0$,
$\kappa_D\Lambda/\gamma\to\infty$, at least at the asymptotic rate
$1/(2|\mathcal A|)$.  If $\kappa_D$ remains bounded, then
$\gamma/\Lambda\to0$; if $\gamma/\Lambda$ remains bounded below, then
$\kappa_D\to\infty$.
\end{corollary}

\begin{proof}
The first and last assertions follow directly from
\eqref{eq:thermo-price} and
$4\tanh(|\mathcal A|/2)\sim2|\mathcal A|$.
On a compact positive parameter set the rank of $S$ is fixed, all $\tau_e$
and equilibrium concentrations stay positive, and the nonzero eigenvalues
of $L$ vary continuously.  Thus $\gamma/\Lambda$ has a positive minimum
and the diffusion contrast a finite maximum.
\end{proof}

\subsection{An affinity bound depending only on the number of sites}
\label{sec:thermo-site-bound}

At fixed $n$ we can remove the dependence on conditioning in
Theorem~\ref{thm:thermo-affinity-margin}. A spanning-tree expansion
gives the first estimate below. Its loss is exponential for complex
eigenvalues. Bounding currents on the same graph gives the second
estimate, with only a polynomial loss.

\begin{theorem}[Uniform exclusion at fixed site count]
\label{thm:thermo-site-bound}
Under the hypotheses on the realization, steady state and diffusion of
Theorem~\ref{thm:thermo-affinity-margin}, put
\[
 m=4n,\qquad b=2+\sqrt{2m},\qquad k=9,\qquad
 L_0=1+8b,\qquad R_0=1+8k.
\]
If $J-\zeta D$ has an eigenvalue $\lambda$ with $\Rea\lambda\ge0$
for some $\zeta>0$, then
\[
 |\mathcal A|\ \ge\
 \max\left\{
  \frac{\log(1+2^{-3n/2})}{n},
  2\operatorname{arctanh}\frac{1}{32m R_0 L_0}
 \right\}.
\]
For a real nonnegative eigenvalue one has $|\mathcal A|\ge(\log 2)/n$.
The general lower bound is of order $n^{-3/2}$.
\end{theorem}

\begin{proof}
By conjugation take $\Ima\lambda\ge0$.  Let $C_*=\diag(c_*)$,
$Z=(\lambda I+\zeta D)C_*$ and $a_e=\tanh(f_e/2)$.
Differentiation gives
\[
 (\lambda I+\zeta D-J)C_*
 =Z+\sum_e\tau_e s_e\big(s_e-a_e(y_e+y'_e)\big)^T.
\]
Use the unimodular substitution $x=Pu$ defined by
\[
 x_S=u_S,\quad x_K=-u_K,\quad x_F=-u_F,\quad
 x_C=u_C-u_K,\quad x_Q=u_Q-u_F,
\]
with each rule applied to all species of that type.  Write $o$ for an
extra vertex at potential zero.  The columns of $P^T[S,I]$ are oriented
edge incidences with the row of $o$ deleted.  Indeed, on each site the
reaction columns are the successive differences around
\[
 S_i\longrightarrow C_i\longrightarrow S_{i+1}
 \longrightarrow Q_{i+1}\longrightarrow S_i.
\]
The species columns connect each substrate to $o$, each complex to its
free enzyme, and each free enzyme to $o$.  Call $o,K,F$ the terminals.
We refer to the reaction edges at a site as a diamond.

\paragraph{Counting tree terms.}
Let $h_e$ denote the unit vector of the bound complex and let
$\sigma_e=1$ when the product is that complex, $-1$ otherwise.
Then $y_e+y'_e=2h_e-\sigma_e s_e$.  Set
\[
 g_e=\tau_e(1+\sigma_e a_e),\qquad
 \beta_e=-2a_e/(1+\sigma_e a_e).
\]
Thus $g_e>0$ and $1+|\beta_e|\le\exp(|f_e|)$.
In the pencil multiplied on the left by $P^T$ and on the right by $P$,
each reaction contributes $g_e P^Ts_e(s_e+\beta_e h_e)^TP$.
Let $p$ be its determinant and $p_0$ the determinant with $\beta_e=0$
and $g_e$ unchanged.  Let $p_+$ denote $p_0$ with $Z$ replaced by
its entrywise modulus.  Each maximal incidence minor is $0$ or $\pm1$.
A cycle forces dependence, and a spanning tree gives absolute value
one by successive expansion at leaves distinct from $o$.
Cauchy--Binet expands $p$ over column selections from $P^T[S,I]$,
each term weighted by the corresponding product of $g_e$ and $Z_{vv}$.
Only trees contribute on the left.  For each such tree the right minor
changes by at most $\prod_e(1+|\beta_e|)-1$, since every replacement
$P^Th_e$ is itself a species column.  Consequently
\[
 |p-p_0|\le(\exp(n|\mathcal A|)-1)p_+
\]
by Proposition~\ref{prop:thermo-cycle-consistency}.

Choose a real matrix $U$ with $3n$ columns and
$UU^T=\sum_e g_e s_e s_e^T$, using the rank of $S$.
Then $p_0=\det Z\det(I+U^TZ^{-1}U)$.  The Hermitian part of
$e^{i\pi/4}(I+U^TZ^{-1}U)$ dominates
$(I+U^T|Z|^{-1}U)/\sqrt2$ because $Z_{vv}$ lies in the first
quadrant.  If the Hermitian part of a matrix dominates $B>0$, the
determinant has modulus at least $\det B$.  Indeed, after congruence by
$B^{-1/2}$ all singular values are at least one by Cauchy--Schwarz.
Hence $|p_0|\ge 2^{-3n/2}p_+$, with $p_0=p_+$ for real $\lambda$.
Since $p=0$, this proves the claims from the tree expansion.

\paragraph{Separating the circulation.}
We now use the original conductances $\tau_e$.
Let $A$ be the graph Laplacian with reaction conductances $\tau_e$
and species conductances $Z_{vv}$, with $o$ grounded.  For a reaction
edge from $v$ to $w$ write $d_e=\mathbf e_w-\mathbf e_v$ and put
$\theta_e=\tau_e a_e=j_i/2$ on site $i$.
The sum of the two transformed reaction complexes is
$\mathbf e_v+\mathbf e_w-2\mathbf e_E$, where $E$ is the corresponding
free enzyme.  Summing along the two arms gives the transformed pencil
\[
 A+C+r l^T,\qquad
 C=-\sum_e\theta_e d_e(\mathbf e_v+\mathbf e_w)^T,\quad
 r=\sum_i j_i(\mathbf e_{S_{i+1}}-\mathbf e_{S_i}),\quad
 l=\mathbf e_K-\mathbf e_F.
\]
On each diamond the diagonal terms cancel, so $C$ is real skew symmetric
and annihilates constants.  Define
\[
 \alpha=\tanh(|\mathcal A|/2),\qquad
 T(u)=\sum_e \tau_e |d_e^T u|.
\]
At either endpoint of an edge its contribution to $Cu$ can be written
using the difference from the value at that endpoint, since the incident
signed weights cancel there.  Thus $\|Cu\|_1\le 2\alpha T(u)$.
Also $|r^Tu|\le\alpha T(u)$ by bounding the substrate drop along
each arm separately and averaging, since $|j_i|\le2\alpha\tau_e$.

Suppose $\alpha<1/(32mR_0L_0)$.  For either sign, the Hermitian part
of $e^{-i\pi/4}(A\pm C)$ dominates half the real Laplacian obtained
by taking the moduli of all conductances.  Indeed the contribution of
$A$ alone dominates $1/\sqrt2$ times that Laplacian.  For $C$, subtract
one vertex value on each diamond from all four values, which preserves
the quadratic form by the zero row and column sums.  Each shifted value
has modulus at most the sum of the four absolute drops.  The absolute
quadratic form on that diamond is therefore at most
\[
 2|\theta_e|\left(\sum_{\text{diamond}}|d_e^Tu|\right)^2
 \le 8\alpha\sum_{\text{diamond}}\tau_e |d_e^Tu|^2,
\]
and $1/\sqrt2-8\alpha>1/2$.  The same form estimate holds with another
terminal grounded or with all three fixed at zero.

\paragraph{Interior point sources.}
First hold all three terminals at zero and use $A$ alone.  The remaining
vertices form a chain of diamonds, each vertex $v$ carrying one shunt
$z_v=Z_{vv}$ to a terminal.  Let $G$ be the inverse of this interior
matrix.  For a unit point injection at $s$ write $u=G\mathbf e_s$.
We claim
\[
 \sum_v |z_v u_v|\le b,\qquad
 \tau_e |d_e^T u|\le k\quad\text{for each reaction edge}.
 \tag{*}
\]
Write $u_v=r_v e^{i\phi_v}$ with arbitrary phase at zeros.
Multiply each vertex equation by $e^{-i\phi_v}$ and sum real parts to get
\[
 \sum_v(\Rea z_v)r_v+
 \sum_{e=vw}\tau_e(r_v+r_w)(1-\cos(\phi_v-\phi_w))\le1.
\]
At each vertex the real equation also bounds the ordinary real
Laplacian of $r$ from above by $\mathbf1_{v=s}$.  Summing over any upper
level set of $r$ gives $\tau_e|r_v-r_w|\le1$ for each crossing edge.
The summed imaginary equations give
\[
 \sum_v(\Ima z_v)r_v\le
 1+\sum_{e=vw}\tau_e|r_v-r_w|\,|\sin(\phi_v-\phi_w)|
 \le1+\sqrt{2m}.
\]
The last step uses Cauchy--Schwarz, $\sin^2 t\le2(1-\cos t)$ and
$\sum_e\tau_e |r_v-r_w|\le m$.  This proves the shunt estimate.

For the current estimate, each column of $G$ attains its maximum
modulus at its source by the vertex equation and $\Rea z_v>0$.
Transpose symmetry thus gives $|u_v|\le |G_{vv}|$.
The input admittance $1/G_{vv}$ at a substrate $v$ is the sum of the
admittances on its two sides and its shunt, omitting an absent side.
Each summand lies in the first quadrant, as is seen by holding $v$ at
one and summing the equations multiplied by conjugate potentials.
This identity expresses the input current as the sum of conductances
times squared absolute drops.  It also shows that a path consisting of
one reaction edge of weight $p$ from $v$ to $c$ followed by its shunt
$z_c$ gives
\[
 |1/G_{vv}|\ge
 \frac{1}{\sqrt2}\left(1/p+1/|z_c|\right)^{-1}
\]
by rotation through $-\pi/4$ and minimization on this path.

Fix a diamond with substrate endpoints $v,w$, intermediate vertices
$c_1,c_2$ and reaction weights $p_j,q_j$ from $v,w$ to $c_j$ respectively.
Choose $v$ so that the part on its side excluding the diamond interior
and including $v$ contains no source.  This is possible even for a
source at $c_j$.  The total current from $v$ into the diamond has
modulus at most one.  Indeed it balances the current into the source-free
side and shunt, whose combined admittance has modulus at most
$|1/G_{vv}|$.  Set $D_j=p_j+q_j+z_{c_j}$.  Then
\[
 p_j(u_v-u_{c_j})=
 \frac{p_jq_j}{D_j}(u_v-u_w)
 +\frac{p_jz_{c_j}}{D_j}u_v
 -\frac{p_j}{D_j}\mathbf1_{s=c_j}.
\]
The middle term has modulus at most two by the path bound and
$|D_j|\ge(p_j+|z_{c_j}|)/\sqrt2$.  The same bound holds at $w$.
Summing at $v$ shows that the two first terms together have modulus at
most $1+4+1=6$.  Both coefficients $p_jq_j/D_j$ lie in the fourth
quadrant, so each first term separately has modulus at most six.
At $w$ those terms change only in sign.  Each individual current
is therefore bounded by $6+2+1=9$, proving $(*)$.

\paragraph{Three terminal values.}
Retain all three terminals, allowing their potentials to vary.
Let $H$ be the matrix taking prescribed terminal values to terminal
currents for $A-C$ with source-free interior, and let $H_0$ be its
counterpart for the real graph with conductance moduli and no circulation.
These matrices have zero row and column sums.  The real symmetric
matrix $H_0$ has nonpositive off-diagonals by the maximum principle.
Put $c_i=(H_0)_{ii}>0$ for terminal indices $i$.
For boundary data equal to one at $i$ and zero at the other two terminals
write $h$ for the real harmonic extension and $u$ for the extension
using $A-C$.  We claim
\[
 |H_{ji}|\le L_0 c_i\quad\text{for all terminals }j,\qquad
 T(u)\le m R_0 c_i.
\]
Indeed $0\le h\le1$ and the sum of absolute boundary currents in
the real graph equals $2c_i$.  Each real reaction current is at most
$c_i$ in modulus by summing over an upper level set of $h$.
The interior residual of $h$ for $A$ has norm in $\ell^1$ at most
$2\sqrt2 c_i$, since only shunts change and
$|z_v-|z_v||\le\sqrt2|z_v|$.
Write the interior correction $u-h=Gf$.  From the equations,
$(*)$ and linearity,
\[
 \|f\|_1\le 2\sqrt2 c_i+2\alpha T(u),\qquad
 T(u)\le m c_i+mk\|f\|_1.
\]
Since $2\alpha mk\le1/2$ and $2\alpha m\le1$, we obtain
$\|f\|_1\le8c_i$.  The initial boundary currents evaluated at $h$
using the complex weights have modulus at most $c_i$ per terminal
because each boundary edge weight retains its modulus and the real
currents at any one terminal have a common sign.
The corrections have modulus at most $b\|f\|_1$ by $(*)$, proving
both claims.

For any terminal values $t$, evaluating the full form on the complex
extension and minimizing the real energy gives
\[
 \Rea(e^{-i\pi/4}t^*Ht)\ge\tfrac12 t^*H_0t.
\]
Order the terminals so $c_i\le c_h\le c_j$ and ground $h$, denoting
the remaining two-by-two matrices with hats.  By the row sums,
$d=-(H_0)_{ij}=(c_i+c_j-c_h)/2$ satisfies $0\le d\le c_j/2$ and
$d\le c_i$.  Hence
\[
 |\det\widehat H|\ge\tfrac14\det\widehat H_0
 =\tfrac14(c_i c_j-d^2)\ge c_i c_j/8.
\]
Apply the balanced injection $l$ between the enzyme terminals.
Cramer's rule and the column bounds give
$|t_i|\le16L_0/c_i$ and $|t_j|\le16L_0/c_j$.
Thus its full response $w$ satisfies $T(w)\le32mR_0L_0$ by superposition.
Changing the ground back to $o$ adds only a constant, so this is also
the bound for $w=(A-C)^{-1}l$.

Finally $A+C$ is invertible by the form estimate.  Singularity of
$A+C+r l^T$ requires $1+l^T(A+C)^{-1}r=0$.  But
\[
 |l^T(A+C)^{-1}r|=|r^Tw|
 \le\alpha T(w)\le32\alpha m R_0 L_0<1.
\]
This contradiction proves the second bound.
\end{proof}

\subsection{Traffic and dissipation at fixed throughput}

\begin{proposition}[Traffic required by fixed throughput]
\label{prop:thermo-traffic}
At a positive homogeneous steady state with $\mathcal A>0$, let
$\mathcal T_i=\sum_{e\in z_i}(v_e^++v_e^-)$ be the gross reversible traffic
on edge $i$.  Then
\[
 \mathcal T_i\ge4j_i\coth(\mathcal A/8),\qquad
 \sum_i\mathcal T_i\ge4\coth(\mathcal A/8)\sum_i j_i.
\]
In particular, retaining a strictly positive normalized throughput as
$\mathcal A\downarrow0$ requires gross traffic diverging at least as
$32\sum_i j_i/\mathcal A$.  This condition alone does not produce an
instability. Theorem~\ref{thm:thermo-affinity-margin} also constrains
the normalized gap and diffusion contrast.
\end{proposition}

\begin{proof}
On every pair of edge $i$,
$v_e^++v_e^-=j_i\coth(f_e/2)$, and the four positive forces sum to
$\mathcal A$.  The function $\coth x$ is convex for $x>0$.
Jensen's inequality proves the first assertion, and summation and
$\coth x\sim1/x$ prove the rest.
\end{proof}

For completeness, dissipation \emph{rate} has a different normalization.
Let $c(t,x)$ be a strictly positive smooth stationary or time-periodic
solution on a bounded connected no-flux domain, with uniform chemostats
and positive diagonal diffusion.  In units of $RT$, define
\begin{equation}
 \mathcal D(t)=\int_\Omega\left[
 \sum_e(v_e^+-v_e^-)\log\frac{v_e^+}{v_e^-}
 +\sum_i d_i\frac{|\nabla c_i|^2}{c_i}\right]dx.
 \label{eq:thermo-pde-dissipation}
\end{equation}
This is nonnegative.  The same formula holds on a periodic spatial domain.
If $\langle\cdot\rangle$ denotes one time-period average, or evaluation at
a stationary state, let $J_i$ denote the corresponding average spatially
integrated net current on any pair of edge $i$.  Integration of the PDE
and the no-flux condition show that this definition is independent of the
chosen pair.  Then
\begin{equation}
 \langle\mathcal D\rangle=\mathcal A\sum_i J_i.
 \label{eq:thermo-pde-power}
\end{equation}
Individual $J_i$ are not assumed positive for a spatially nonuniform
time-dependent state.

To verify \eqref{eq:thermo-pde-power}, subtract from the log effective rate
ratios the vector which is $\mathcal A/2$ on each catalytic pair and zero
on each binding pair.  Its cycle sums vanish, so there is a positive
reference vector $c^{\rm ref}$ with
\[
 f_e(c)=-s_e^T\log(c/c^{\rm ref})+\chi_e,
 \qquad
 \chi_e=\begin{cases}\mathcal A/2,&e\text{ catalytic},\\0,&e\text{ binding}.
 \end{cases}
\]
For
\[
 \mathcal G[c]=\int_\Omega\sum_i
 \{c_i\log(c_i/c_i^{\rm ref})-c_i+c_i^{\rm ref}\}\,dx,
\]
integration by parts gives
$\mathcal D=\int_\Omega\sum_e\chi_e(v_e^+-v_e^-)\,dx-d\mathcal G/dt$.
The time-average derivative vanishes, and the integrated edge balances
give \eqref{eq:thermo-pde-power}.  Thus $RT\langle\mathcal D\rangle$ is
the average dissipated power, whereas $\mathcal A$ is a dimensionless
free-energy drop per ATP-hydrolysis cycle.  At $\mathcal A=0$ this identity
also excludes any positive nonconstant stationary solution or nontrivial
time-periodic solution. Each nonnegative diffusion and reaction term must
vanish, and the connected-domain solution is a spatially constant
detailed-balanced equilibrium.

\begin{proposition}[No absolute dissipation-rate floor without a time scale]
\label{prop:thermo-time-rescaling}
Fix any positive stationary or periodic pattern in the reversible model.
Multiplying every forward and reverse rate constant and every diffusivity
by $\varepsilon>0$ leaves its affinity, diffusion contrast, concentrations,
spatial shape, and stability type unchanged.  It multiplies its average
dissipation rate per volume by $\varepsilon$.  For a periodic pattern the
period is divided by $\varepsilon$ and the entropy dissipated per cycle is
unchanged.  Hence no positive universal absolute dissipation-rate bound is
possible without fixing a turnover, frequency, or another physical time
normalization.
\end{proposition}

\begin{proof}
The rescaled solution is $c_\varepsilon(t,x)=c(\varepsilon t,x)$.
Rate ratios and thus all forces are unchanged, while every reaction current
and diffusion term in \eqref{eq:thermo-pde-dissipation} is multiplied by
$\varepsilon$.  The assertions about the period, cycle integral, and
linear or orbital stability follow by the same time substitution.
In \eqref{eq:thermo-coercivity-resources}, both $\gamma$ and $\Lambda$
also scale by $\varepsilon$, so the affinity margin is unaffected.
\end{proof}

\section{Real and oscillatory onset at weak driving}
\label{sec:driving-thresholds}

How fast can the affinity at onset tend to zero as $n$ grows?
For real growth the infimum is $4\operatorname{arctanh}(1/n)$
for $n\ge2$, even with strict passivity. For oscillatory onset
with unrestricted positive diagonal diffusion we determine the
order $n^{-3/2}$, leaving the optimal constant open. Both rates
are realized asymptotically by locally stable patterns.

\subsection{The sharp lower bound for real onset}
\label{sec:affinity-real-cut}

Retain the single-fuel hypotheses of
Theorem~\ref{thm:thermo-affinity-margin}. On either arm of a diamond,
from $L$ through $X$ to $R$ with free
enzyme $E$, the two pairs are $L+E\rightleftharpoons X$ and
$X\rightleftharpoons R+E$.

\begin{theorem}[A necessary affinity for real growth]\label{thm:real-affinity-cut}
If $J-\mu D$ has a real eigenvalue $\lambda\ge0$ at any $\mu>0$, then
\[
           1<\sum_{i=0}^{n-1}\frac{j_i}{g_i}
             \le n\tanh(|\mathcal A|/4),
\]
where the currents and conductances below use the orientation of
positive current. In particular this is impossible at one site and
requires $|\mathcal A|>4\operatorname{arctanh}(1/n)$ at $n\ge2$.
\end{theorem}

\begin{proof}
Balance of the complexes and of the substrate at successive sites
gives a common current on all four pairs of each diamond. All four
local forces therefore have the same sign as the affinity. At zero
affinity each pair balances separately and
$(\lambda I+\mu D-J)\diag(c_*)$ is positive definite, being the sum
of a positive diagonal and positive semidefinite reaction terms.
For negative affinity interchange the enzyme roles and reverse the
traversal of both arms, keeping the substrate order fixed. Hence
assume $\mathcal A>0$ and write $j_i>0$ for the current.

Put $Z=(\lambda I+\mu D)\diag(c_*)$. Transform relative perturbations
by $x=Pu$ with
\[
 x_S=u_S,\qquad x_E=-u_E,\qquad x_X=u_X-u_E.
\]
Use an extra vertex $o$ with potential zero. The species part
$P^TZP$ is the grounded Laplacian of shunts to $o$ from substrates
and free enzymes, and shunts from complexes to their corresponding
free enzymes, of conductances $Z_{vv}$. Write $a,b$ for the forward
and backward fluxes of the first pair on an arm, $c,d$ for those of
the second. Then $a-b=c-d=j_i$. Define $B$ as the grounded outgoing
Laplacian with these shunts and directed weights $a,b$ on $L,X$ and
$c,d$ on $X,R$, respectively, so that each vertex equation is
$\sum_w w_{vw}(u_v-u_w)$. Each diamond separately has equal incoming
and outgoing weights at every vertex.

For a reaction step $v\to w$ with fluxes $a_e,b_e$, the linearized
net current is
$a_e u_v-b_e u_w-j_i u_E$. Thus, writing $\mathbf e_v$ for a vertex
vector and summing the differences around each diamond,
\[
 P^T(\lambda I+\mu D-J)\diag(c_*)P
   =B^T+r l^T,\qquad
 r=\sum_i j_i(\mathbf e_{S_{i+1}}-\mathbf e_{S_i}),\qquad
 l=\mathbf e_K-\mathbf e_F .
\]
The symmetric part of $B$ is a positive definite grounded Laplacian.
Singularity then gives $1+r^TB^{-1}l=0$. Define
$I=(l^TB^{-1}l)^{-1}>0$ and $u=I B^{-1}l$. Restoring $o$ and
shifting all potentials by a constant gives $u_K=1,u_F=0$.
The equation at $o$ has zero current by column balance, since $l$
sums to zero. The maximum principle gives $0<u_v<1$ at every
other vertex. With $\Delta_i=u_{S_i}-u_{S_{i+1}}$ we have
\[
                I=\sum_i j_i\Delta_i .
\]

Fix a diamond with $\Delta_i>0$ and abbreviate its substrate endpoints
by $L,R$. Choose $u_R<t<u_L$ and form the set $W$ of vertices with
$u_v>t$, except that the selected $C_i$ is always included and the
selected $Q_{i+1}$ always excluded. Summing the equations in $W$
gives $I$. On each balanced subgraph the contribution is
\[
       \sum_{v\in W,\ w\notin W}
        \big[w_{wv}(u_v-t)+w_{vw}(t-u_w)\big].
\]
This follows by cancelling internal terms using column balance.
Every other diamond contributes nonnegatively. The two exceptional
complexes lie on the same side as their free enzymes, so their
shunts contribute zero, and every other shunt contributes
nonnegatively.

For the selected diamond use unprimed fluxes on the kinase arm and
primed fluxes on the return arm. Set
$B_1=b+c$, $B_2=b'+c'$,
$p=Z_{C_i C_i}(1-u_{C_i})>0$ and
$q=Z_{Q_{i+1}Q_{i+1}}u_{Q_{i+1}}>0$. Interior balance gives
\[
 B_1u_{C_i}=b u_L+c u_R+p,\qquad
 B_2u_{Q_{i+1}}=b' u_R+c' u_L-q .
\]
In the cut sum the two terms in $t$ cancel for this diamond.
Its two crossing edges contribute
\begin{align*}
 d u_{C_i}-c u_R
    &=\frac{bd}{B_1}\Delta_i-j_i u_R+\frac{d}{B_1}p,\\
 c' u_L-d' u_{Q_{i+1}}
    &=\frac{b'd'}{B_2}\Delta_i+j_i u_L+\frac{d'}{B_2}q .
\end{align*}
It follows that $I>g_i\Delta_i$, where
\[
 g_i=j_i+\frac{bd}{B_1}+\frac{b'd'}{B_2}.
\]
This strict inequality also holds for $\Delta_i\le0$. For arm forces
$A_1=\log(ac/bd)$ and $A_2=\log(a'c'/b'd')$, the identity
$ac-bd=j_i B_1$ and its primed version give
\[
 \frac{g_i}{j_i}=1+\frac1{e^{A_1}-1}+\frac1{e^{A_2}-1}
 \ge 1+\frac2{e^{\mathcal A/2}-1}
 =\coth(\mathcal A/4)
\]
by convexity and $A_1+A_2=\mathcal A$. Since $\Delta_i<I/g_i$,
\[
 1=\sum_i\frac{j_i\Delta_i}{I}
   <\sum_i\frac{j_i}{g_i}\le n\tanh(\mathcal A/4).
\]
\end{proof}

\subsection{The stationary threshold with strict passive mobility}
\label{sec:affinity-passive-return}

\begin{theorem}[Approaching the real threshold]\label{thm:affinity-passive-return}
For every $n\ge2$ and $|\mathcal A|>4\operatorname{arctanh}(1/n)$
the reversible single-fuel chain admits positive finite rates, a positive
equilibrium and positive diagonal diffusion $D$ such that each complex
diffuses strictly more slowly than either free partner. The equilibrium
is strictly linearly stable on its mass leaf in the well-mixed system.
The matrix $J-qD$ has one simple positive real eigenvalue for $0<q<1$,
a simple zero at $q=1$ crossing transversely to the left, and otherwise
strictly stable spectrum for $q>0$.
On $(0,\pi)$ with Neumann conditions, decreasing the common free-enzyme
diffusivity slightly from this setting gives two positive, locally
exponentially stable stationary patterns at fixed masses, related by
reflection.
\end{theorem}

\begin{proof}
\emph{The family.}
Take $\mathcal A>0$ and write $\theta=\tanh(\mathcal A/4)>1/n$.
Set
\[
 d_0=\frac{2(n\theta-1)}{n+2},\qquad M=d_0/3.
\]
At equilibrium give every free substrate concentration $\delta>0$,
every complex concentration one and each free enzyme concentration $M$.
On both arms of every site prescribe forward and reverse fluxes $a,b$
for binding and $c,e$ for catalysis by
\[
 b=1/\delta,\qquad a=b+\theta,\qquad
 c=\frac{(1+\theta)b}{2b+\theta-1},\qquad e=c-\theta .
\]
For small $\delta$ all are positive. Their common net current $\theta$
gives stationarity, and $ac/(be)=(1+\theta)/(1-\theta)$ gives affinity
$\mathcal A$ on every cycle. Dividing by the reactant monomials specifies
the rates. Use diffusivities $2$ on all free substrates, $d/M$ on
both free enzymes, one on $C_0,Q_n$, and $\delta$ on all other complexes.
These satisfy the strict inequalities for $\delta$ small and $d$ near
$d_0$. We will tune $d$ to a crossing $d_\delta\to d_0$.

\emph{Fast binding and the limiting variables.}
Write $s_i=S_i/\delta$, $k=K/M$, $f=F/M$ for relative concentrations,
retaining $C_i,Q_j$ for the complexes. Order the variables by species
and let $R_\delta$ be the diagonal matrix of equilibrium concentrations.
Let $H$ have rows given by the linear forms
\[
 C_i-s_i-k,\qquad Q_{i+1}-s_{i+1}-f,\qquad 0\le i<n.
\]
In relative perturbations $y$ the mode equation of strength $q$ is
\begin{equation}\label{eq:passive-affinity-pencil}
 \lambda R_\delta y =
 \big(-\delta^{-1}H^TH +L_\delta-q R_\delta D\big)y ,
\end{equation}
where $L_\delta$ is bounded and analytic at zero. Indeed each binding
current has leading term $\delta^{-1}(ks_i-C_i)$ or its phosphatase
counterpart. The remaining flux coefficients are bounded, with
$c\to(1+\theta)/2$ and $e\to(1-\theta)/2$.

For bounded $\lambda,q$ eliminate $(\ker H)^\perp$ in this pencil.
The inverse on that space is $O(\delta)$, and the Schur complement
is analytic through zero. It limits to the restriction of the form
$\lambda R_0-L_0+q(RD)_0$ to $\ker H$, where the subscript zero
denotes the limit. The form $R_0$ is positive definite on $\ker H$
since the free enzyme and complex entries determine the substrates
there.

The corresponding nonlinear limiting equations for bounded modes
have fast relations
\[
 C_i=k s_i,\qquad Q_{i+1}=f s_{i+1}.
\]
To find the slow equations, use the two enzyme totals and the
$n+1$ pools of substrate at each level, counting $C_i$ and $Q_i$
with $S_i$ when present. Their rows are independent, annihilate
$H^T$ and span the slow test space. The limiting pool densities are
\[
 P_0=k s_0,\qquad P_n=f s_n,\qquad
 P_i=(k+f)s_i\quad(0<i<n).
\]
Only the endpoints diffuse in these pools, with flux potentials
$P_0,P_n$. The net reaction current from level $i$ to $i+1$ is
\begin{equation}\label{eq:passive-affinity-current}
 J_i=(v+\theta u)s_i-(v-\theta u)s_{i+1},
 \qquad v=(k+f)/2,\quad u=(k-f)/2 .
\end{equation}
This follows by subtracting the two catalytic currents after fast
binding. The enzyme densities are $Mk+\sum C_i$ and $Mf+\sum Q_i$,
with flux potentials $dk+P_0$ and $df+P_n$.
These limiting identities will only be used for the spectrum and
the finite Taylor coefficients of the stationary equations.

\emph{The spatial spectrum in the limit.}
The reversal $s_i\leftrightarrow s_{n-i}$,
$C_i\leftrightarrow Q_{n-i}$, $k\leftrightarrow f$ preserves the model.
Write $\sigma_i$ for the variation of $s_i$.
In the even subspace the enzyme variations are both $w$.
Testing the pool and enzyme equations by the conjugate variations
gives
\[
 \lambda y^*R_0 y
 =-\sum_{i=0}^{n-1}|\sigma_{i+1}-\sigma_i|^2
  -q\big(2|\sigma_0+w|^2+2d|w|^2\big).
\]
This is strictly dissipative for $q>0$. At $q=0$ the two zero directions
have constant $\sigma_i$ and arbitrary $w$.

In the odd subspace the variations are $\sigma_{n-i}=-\sigma_i$ and
the enzyme variations are $u,-u$. Set $p_0=\sigma_0+u$.
The interior, endpoint and kinase equations are respectively
\begin{align*}
 2\lambda\sigma_i &= \sigma_{i-1}-2\sigma_i+\sigma_{i+1},
                       &&0<i<n,\\
 (\lambda+q)p_0&=-(\sigma_0-\sigma_1)-2\theta u,\\
 \lambda[(M+n-1)u+p_0]&=-q(du+p_0).
\end{align*}
Here the kinase variation uses $\sum_{i=0}^{n-1}\sigma_i=\sigma_0$.
For $\operatorname{Re}\lambda\ge0$ solve the interior system with
endpoints $1,-1$, denoting the solution by $z_i$, and set
$Y(\lambda)=1-z_1$. The Dirichlet matrix is invertible by its
positive real part. Summation by parts gives
\[
 2Y=\sum_{i=0}^{n-1}|z_{i+1}-z_i|^2+
             2\lambda\sum_{i=1}^{n-1}|z_i|^2.
\]
Consequently $Y(0)=2/n$, $\operatorname{Re}Y\ge2/n$ and
$\operatorname{Im}Y/\operatorname{Im}\lambda\ge0$ off the real axis.

Put $Z=\lambda+q$. Eliminating $p_0$ gives the scalar equation
\[
 F(\lambda,q)=(M+n-1)\lambda+qd+
                 \frac{Z(Y-2\theta)}{Z+Y}=0.
\]
The eliminated factors are invertible in the closed right half-plane,
so multiplicities are preserved. For nonreal $\lambda$ there,
\begin{align*}
 \frac{\operatorname{Im} F}{\operatorname{Im}\lambda}
 &= M+n-1+
 \frac{|Y|^2-2\theta\operatorname{Re}Y+
  (|Z|^2+2\theta\operatorname{Re} Z)
   \operatorname{Im}Y/\operatorname{Im}\lambda}{|Z+Y|^2}\\
 &\ge M+n(1-\theta)>0 .
\end{align*}
Indeed if the first two numerator terms sum to a negative number,
divide that sum by $(\operatorname{Re}Y)^2$ to obtain a lower bound
of $1-n\theta$. Taking the limit to real $\lambda\ge0$ gives the
same positive lower bound on $F_\lambda$.
Since
\[
 F(0,q)=q\left[d-\frac{2(n\theta-1)}{nq+2}\right],
\]
the asserted count follows for $d=d_0$. The odd zero at $q=0$ is
simple and moves right as $q$ increases. At $q=1$ the derivatives of
the critical eigenvalue with respect to $q$ and $d$ are both negative.

\emph{Uniform spectral return.}
No sequence of eigenvalues with nonnegative real part can escape as
$\delta\to0$, $d\to d_0$. Normalize $\|y\|_2=1$ in
\eqref{eq:passive-affinity-pencil}. Taking real parts bounds
$\delta^{-1}\|Hy\|^2+q y^*R_\delta D y$ uniformly.
Every limiting vector thus belongs to $\ker H$, on which $R_0$ is
positive definite. The real and imaginary parts of the equation
tested by $y^*$ now bound $\lambda$. If $q\to\infty$ the free
enzyme and endpoint complex variations tend to zero. On such a
limiting vector $y_*$ the reaction form is
\[
 y_*^*L_0 y_*=-\sum_{i=0}^{n-1}|\sigma_{i+1}-\sigma_i|^2<0
\]
by \eqref{eq:passive-affinity-current}, since both endpoint substrate
variations vanish. This contradicts the real part of the pencil.

The simple zero at $q=1$ therefore persists at $d_\delta$ by the
implicit function theorem. On compact positive $q$ intervals away
from this crossing, the Schur convergence and the simple-root count
exclude extra unstable or neutral eigenvalues. The critical eigenvalue
has the same derivative signs near $q=1$. At $q=0$ the odd zero
persists exactly by conservation of the enzyme difference and remains
simple with positive $q$ derivative. For clarity, in the even subspace
eliminate the complement of the two zero directions at
$\lambda=q=\delta=0$ in the slow Schur matrix. The resulting two
rows vanish at $\lambda=q=0$ for every small $\delta$ because their
test vectors are the total substrate and the sum of enzyme totals.
The reduced matrix has expansion
\[
 \lambda B_\delta+q E_\delta+
 O((|\lambda|+q)^2)
\]
uniformly, with $B_0,E_0$ positive definite by the even form above
restricted to the two constant directions. For $\operatorname{Re}\lambda
\ge0$ the smallest singular value of $\lambda B_0+q E_0$ is bounded
below by a positive constant times $|\lambda|+q$, by testing on unit
vectors. This persists for the reduced matrix for small $\delta$
and small nonzero $|\lambda|+q$. Thus the three homogeneous
conservation zeros are semisimple and all remaining homogeneous
eigenvalues are strictly stable. Conservation identifies the stable
space with the tangent at fixed masses. The argument also covers
$q\downarrow0$ and completes the all-mode return.

\emph{Stationary cubic with finite enzyme mass.}
Compute the limiting stationary coefficient on profiles invariant
under the combined species reversal and reflection $x\mapsto\pi-x$.
The three diffusion-weighted totals are spatial constants, so $v$
is constant and
\[
 P_0=B-du,\qquad P_n=B+du,\qquad u(\pi-x)=-u(x).
\]
All substrate at the limit is in complexes. The prescribed mean total
substrate is $2n$, while the sum of the mean enzyme totals is
$2M+2n$. Subtraction gives $2Mv=2M$ and hence $v=1$ exactly, since
$M$ is fixed and strictly positive. Reflection gives equal mean
enzyme totals. Thus the remaining mean equation is
\[
 2B+2\sum_{i=1}^{n-1}\langle s_i\rangle=2n ,
\]
where $\langle\cdot\rangle$ denotes spatial mean. Each endpoint
complex is counted once in $2B$. There is no free substrate term
at this limit.

All currents in \eqref{eq:passive-affinity-current} equal
$h=P_0''=-d u''$. The recurrence from
$s_0=(B-du)/(1+u)$ to $s_n=(B+du)/(1-u)$ yields
\[
 h=\frac{2\theta u}{1-u^2}
 \left[B+d u^2-(B+d)u\coth\big(n\operatorname{arctanh}(\theta u)\big)\right]
\]
with a removable singularity. For fixed $B,d$ this is
$L u+C u^3+O(u^5)$, where
\[
 L=2\theta B-2(B+d)/n,\qquad
 C=2\theta(B+d)
 \left[1-\frac{1}{n\theta}-\frac{(n^2-1)\theta}{3n}\right].
\]
The mean equation determines $B$ analytically near $u=0$, since
at $u=0$ all $s_i=B$ and the derivative of the left side in $B$
is $2n$. It is even in $u$ by reversal.
For $-d u''=h$ at $d=d_0$, the first cosine spans the kernel on
the odd Neumann cosines, with all other eigenvalues $d_0(q-1)$
and crossing derivative $1+2/n$ for $d-L$. With $t$ the first
cosine coefficient, write
\[
 u=t\cos x+O(t^3),\quad B=1+b_2t^2+O(t^4),\quad
 d=d_0+d_2t^2+O(t^4).
\]
The absence of a quadratic term in $u$ follows from the odd equation.
At fixed $B=1,d=d_0$, the endpoint and recurrence give
\[
 s_i=1+(1+d_0)
 \left[\left(\frac{2i}{n}-1\right)u+
 \left(1-\frac{2\theta i(n-i)}{n}\right)u^2\right]+O(u^3).
\]
Using $\langle\cos^2x\rangle=1/2$ and the first cosine coefficient
$3/4$ of $\cos^3x$ now gives
\[
 b_2=-\frac{1+d_0}{2n}
       \left[n-1-\frac{\theta(n^2-1)}{3}\right],\qquad
 (1+2/n)d_2=\tfrac34 C\big|_{B=1,d=d_0}+2(\theta-1/n)b_2 .
\]
Put $x_*=n\theta$ and $\gamma=1-1/n^2$.
Multiply the last right side by $6x_*/[\theta(1+d_0)]$ to get
\[
 (3+6/n)(x_*-1)-\gamma x_*(x_*+2).
\]
For $n=2$ this equals $-3(x_*-2)(x_*-4)/4<0$ since
$1<x_*<2$. For $n\ge3$ it is bounded above by
$5(x_*-1)-8x_*(x_*+2)/9<0$ by the negative discriminant.
Hence $d_2<0$.

\emph{Nonlinear return.}
For positive $\delta$ the stationary Taylor calculation requires only
finite matrices. Use the pool and enzyme rows for the slow equations,
replacing the three constant-mode conservation rows by fixed means.
Use the complex rows multiplied by $\delta$ for the fast equations.
The resulting equations through cubic order are analytic at
$\delta=0$ in the relative variables. Their fast rows there give
exactly $C_i=ks_i$, $Q_{i+1}=fs_{i+1}$, with identity derivative
in the complexes up to sign. Their remaining rows give precisely the
limiting pool and enzyme equations above. At order two only the mean
on the fixed-mass space and the second harmonic need to be inverted.
At order three the first harmonic uses a bordered equation fixing
the first cosine coefficient of $u$ and solving for $d_2$.
These systems are nonsingular at the limit by the spectral calculation
and the nonzero derivative in $d$. The first eigenvector has nonzero
$u$ component by the odd scalar elimination. It is fixed by the
combined reflection, so the limiting calculation in that symmetry
space gives the full branch coefficient. Thus the sign persists.

For small positive $\delta$ the parabolic center manifold at fixed
masses is one-dimensional. Spatial reflection acts by a sign change.
Normalizing the amplitude by the first cosine of $u$, the cubic
coefficient is $-\partial_d\lambda$ times the corresponding branch
coefficient, hence strictly negative. The two branches for $d$ just
below $d_\delta$ are therefore locally exponentially stable and positive
by continuity. Finally exchange kinase and phosphatase, exchange $C_i$
with $Q_{i+1}$ and reverse each arm. This negates the affinity without
changing the internal dynamics up to relabeling or violating the
mobility inequalities, proving the result for negative affinity.
\end{proof}

\subsection{Global homogeneous attraction by a tilted entropy inequality}
\label{sec:affinity-passive-global}

\begin{theorem}[Global convergence near the real threshold]\label{thm:affinity-passive-global}
Consider any number of sites and a positive equilibrium. Suppose that
on edge $i$ the two arms have the same four positive equilibrium fluxes
$(a_i,b_i,c_i,e_i)$ for forward and backward binding and forward and
backward catalysis, respectively, and that
\[
 a_i-b_i=c_i-e_i=t_i>0,\qquad
 \frac{a_i c_i}{b_i e_i}=\exp(\mathcal A/2).
\]
Assume that for positive constants $\alpha,\beta$ one has
\[
 t_i=\alpha C_i^*=\beta Q_{i+1}^*,\qquad \alpha K^*=\beta F^* .
\]
Then every nonnegative well-mixed trajectory on the equilibrium
mass leaf converges to the given equilibrium. This includes the
family of Theorem~\ref{thm:affinity-passive-return} in its
positive-current orientation. The same conclusion holds for
irreversible catalysis with arbitrary positive binding and dissociation
rates when the kinase catalytic constants all equal $\alpha$,
the phosphatase catalytic constants all equal $\beta$ and
$\alpha K^*=\beta F^*$. In both cases global convergence persists
under sufficiently small perturbations of the rates and totals.
\end{theorem}

\begin{proof}
Use relative concentrations $w_j$, each species divided by its
equilibrium value. Write $s_i,k,f$ for the free substrate and
enzyme ratios, $r=k/f$, and
\[
 \mathcal H=\sum_j c_j^*(w_j\log w_j-w_j+1).
\]
Fix a site and suppress its index on the fluxes. Put $X=ks_i$,
$Y=fs_{i+1}$ and $P=C_i/C_i^*$, $Q=Q_{i+1}/Q_{i+1}^*$.
Since $rY=ks_{i+1}$ and $X/r=fs_i$, the edge contribution to
$\dot{\mathcal H}$ in the interior is
\begin{align*}
 &(aX-bP)\log(P/X)+(cP-erY)\log(rY/P)\\
 &\quad +(aY-bQ)\log(Q/Y)+(cQ-eX/r)\log(X/(rQ)).
\end{align*}
Let $Z=a+e=b+c$ and define
\[
 U=(a+e/r)/Z,\qquad V=(a+er)/Z .
\]
The four terms with coefficients $a,e$ have sum bounded by
$Z(P+Q-UX-VY)$ by $\log t\le t-1$.
For the remaining terms, multiply by $U$ the arguments of the
logarithms with numerator $X$, and by $V$ those with numerator $Y$,
separating the factors $r$ first. For example,
\[
 cQ\log(X/(rQ))
   = cQ\log(UX/Q)-cQ\log(Ur)
   \le c(UX-Q)-cQ\log(Ur).
\]
The affine terms from all four resulting bounds cancel the first
bound. Hence the edge contribution is at most
\[
 c(P-Q)\log r-(bP+cQ)\log U-(bQ+cP)\log V .
\]
Concavity of the logarithm gives $\log U\ge-(e/Z)\log r$ and
$\log V\ge(e/Z)\log r$. The last display is therefore at most
\[
 \frac{ac+be}{Z}(P-Q)\log r
 =t_i\operatorname{coth}(\mathcal A/4)(P-Q)\log r ,
\]
using $ac-be=t_i Z$. For irreversible catalysis $e=0$ and
$U=V=1$, and the same cancellation holds separately with
$a-b=t_i=c$ on each arm even when their binding fluxes differ.
The resulting bound is $t_i(P-Q)\log r$.

By enzyme conservation,
\[
 \sum_i t_i\left(\frac{C_i}{C_i^*}
        -\frac{Q_{i+1}}{Q_{i+1}^*}\right)
 =\alpha K^*(1-k)-\beta F^*(1-f)=-\alpha K^*(k-f).
\]
Thus $\dot{\mathcal H}\le0$, with equality requiring $k=f$.
Then $U=V=1$, and equality in the forward binding and catalytic
logarithm bounds requires $X=P=Y=Q$ on every edge.
All $s_i$ coincide at some $s$ and all relative complex values
are $ks$. The kinase total gives
$k=K_{\rm tot}/(K^*+s\sum_i C_i^*)$.
As both $s$ and $ks$ are strictly increasing in $s$, the prescribed
substrate total forces $s=1$.

The nonnegative mass class is compact and enters its interior at every
positive time. Indeed unbinding gives immediate free enzyme positivity
since both enzyme totals are positive. With the enzyme trajectory
prescribed, the substrate and complex evolution is a time-dependent
irreducible positive linear system, also in the irreversible case via
the two oppositely oriented arms. The entropy extends continuously to
the boundary. It is constant along every trajectory in an omega-limit
set, forcing that set to consist only of the given equilibrium.

Finally, the quadratic dissipation is strictly positive on nonzero
mass-tangent vectors. Its kernel would require equal relative enzyme
variations by the term $(k-f)\log(k/f)$ and thus zero variations of
$U,V$. Equality to second order in the logarithm inequalities
requires equal variations of $X,P,Y,Q$, since $t-1-\log t$ has a
strictly positive quadratic coefficient at one. Differentiating the
same two mass identities forces every variation to vanish. Hence the
equilibrium is a hyperbolic sink on its mass leaf. Affine coordinates
on nearby parallel mass leaves give a continuing sink and a common
attracting neighborhood for all small parameter changes. If global
convergence failed arbitrarily close by, choose nonconvergent initial
conditions with parameters tending to the reference ones. A subsequence
tends to an initial point on the reference mass leaf. Its trajectory
enters that attracting neighborhood in finite time, and continuous
dependence puts the nearby trajectories there too, a contradiction.
\end{proof}

\subsection{Oscillatory onset attains the site-count exponent}
\label{sec:weak-oscillatory}

\begin{theorem}[A weakly driven Hopf crossing]\label{thm:oscillatory-affinity}
For every $d>0$ and all sufficiently large $n$ there are positive
single-fuel reversible systems as above with a positive homogeneous
equilibrium and positive diagonal diffusion $D$ such that
\[
 n^{3/2}\mathcal A\longrightarrow 24\sqrt3\,
 \frac{d+1/2}{1-\exp(-d-1/2)} .
\]
The homogeneous equilibrium is strictly linearly stable on its mass
leaf. On $(0,\pi)$ with Neumann conditions, at diffusion multiplier
one the linearization has just a single simple imaginary pair on the
mass leaf, in mode one, with frequency approaching one. Its real part
decreases transversely as the multiplier increases. All other
eigenvalues have negative real part.
\end{theorem}

Thus the order $n^{-3/2}$ in the site-count lower bound is sharp
for oscillatory onset. It is smaller than the order necessary for
a real nonnegative root. The next subsection treats the cubic sign.

\begin{proof}
Use $m=\lfloor(n-1)/3\rfloor$, $N=n-m-1$. We use $q$ for spatial
strength and $s$ for the candidate eigenvalue. Let $o$ be ground.
The proof first derives a circuit with a prescribed response, then
realizes it by strictly positive reaction data. All circuit limits
except the large-$m$ limit are taken at fixed $m,N$.

\paragraph{The scalar test.}
Use the transformed diamond graph of Theorem~\ref{thm:thermo-site-bound}.
Let $B=A-C$ in its notation, so reaction edges have conductances
$\tau_e$, and species conductances to the respective terminals are
$z_v=s c_v+q b_v$, where $c_v>0$ is concentration and $b_v=c_vD_v>0$.
In particular $c_v,b_v$ may be prescribed independently. Define
\[
 l=\mathbf e_K-\mathbf e_F,\quad u=B^{-1}l,\qquad
 \mathcal D(s,q)=1+\sum_{i=0}^{n-1} j_i(u_{S_{i+1}}-u_{S_i}).
\]
The full pencil has determinant proportional to
$\det B\cdot\mathcal D$ by transposition and the rank-one formula.
For $\Re s\ge0$, $q\ge0$, $(s,q)\ne(0,0)$, $B$ is invertible
for all sufficiently small $\mathcal A$, uniformly in the realization.
Indeed rotate the form by $-\pi/4$ for $\Im s\ge0$, and conjugate
otherwise. The circulation estimate in the proof of Theorem~\ref{thm:thermo-site-bound}, bounds the
rotated real part below by one half the graph energy with absolute
conductances as soon as $1/\sqrt2-8\tanh(\mathcal A/2)>1/2$.
This estimate uses no bound involving $n$. In particular, if $E$
denotes that graph energy on $u$ then
\begin{equation}
 E/2\le |u_K-u_F|.
 \label{eq:fuel-phase-1}
\end{equation}

We record an exact elimination rule. Write $I_v=z_v(u_v-u_{E(v)})$
for the species current at a nonterminal, with $E(v)$ equal to
$o,K,F$ for $S,C,Q$, respectively. On the arm $x\to h\to y$
with intermediate complex $h$, reaction weights $p,t$ and
$\theta=j_i/2$, the outgoing and incoming off-diagonal entries of
$B$ at a vertex are $-(\tau+\theta)$ and $-(\tau-\theta)$.
The diagonal reaction sum is unchanged since circulation balances.
Consequently
\[
 (p+t)u_h=(p-\theta)u_x+(t+\theta)u_y-I_h.
\]
Eliminating $h$ apportions $I_h$ to $x,y$ with the nonnegative
weights $(p+\theta)/(p+t),(t-\theta)/(p+t)$ of sum one.
The coefficient of $u_x-u_y$ in row $x$ is
$(pt+\theta^2)/(p+t)+\theta$, and the reverse coefficient
has $-\theta$ instead. The opposite arm cancels these biases.
Thus the substrate chain carries symmetric conductances
\[
 g_i=\sum_{\text{two arms}}\frac{pt+\theta^2}{p+t}.
\]
In particular $g_i|u_{S_{i+1}}-u_{S_i}|$ is bounded by the
sum of $|I_v|$ on all substrates to its right plus the complexes of
this and every later diamond. This follows by summing the reduced
rows over the suffix, treating the actual $I_h$ as sources.

\paragraph{An ideal transfer function.}
Set $h=m^{-1/2}$ and
\[
 z=hs+d h^2 q,\qquad H=(1+z)^{-1},\qquad
 p_i=\frac{1-\sin(ih)}{2}\quad(0\le i<m).
\]
Here $i$ is a site index, and $\mathrm i$ denotes the imaginary
unit. We seek the scalar function
\begin{equation}
 P_m(s,q)=(1-H)\sum_{i=0}^{m-1}p_i H^i,\qquad
 D_m(s,q)=1+4\mu h(P_m(s,q)-1).
 \label{eq:fuel-phase-2}
\end{equation}
For $s=\mathrm i+hw$ and bounded $w,q$, uniformly on compact
complex sets for $w,q,\mu$,
\begin{equation}
 D_m(\mathrm i+hw,q)\longrightarrow
 1-\mu\int_0^1 e^{-(w+dq+1/2)t}\,dt .
 \label{eq:fuel-phase-3}
\end{equation}
Indeed $He^{\mathrm i h}=\exp(-(w+dq+1/2)h^2+O(h^3))$,
$1-H=\mathrm i h+O(h^2)$, and the coefficient of
$e^{\mathrm i i h}$ in $p_i$ is $-1/(4\mathrm i)$.
The other exponential sum and the constant term sum are $O(h^{-1})$
before multiplying by $h(1-H)$, by the geometric formula. The
convergence also holds for derivatives by holomorphy.

Let $\mu_*=(d+1/2)/(1-e^{-d-1/2})$. At $q=1,\mu=\mu_*$
the limiting function has one simple root in $\Re w\ge0$, at zero.
This follows from the strict triangle inequality for nonconstant
phase, and the decrease of the integral with $\Re w$.
For $q\ge4$ there is no such root. At this simple zero
$dw/dq=-d$ and $dw/d\mu>0$. Thus for large $m$ there is a real
$\mu_m\to\mu_*$ and a simple root $s_m=\mathrm i+h w_m$ at
$q=1$ with $w_m$ purely imaginary, $w_m\to0$. Its real derivatives
with respect to $q,\mu$ have signs $-,+$, respectively.
This follows either by the implicit function theorem with the
simple root as a function of $\mu$, or by persistence of its sign
change on a small real interval.

At $\mu_m$ there are no other closed right half-plane zeros
for $q=1$ except the conjugate, and none for $q\ge4$.
To see that no frequency or spatial strength was lost, suppose
$D_m=0$, $\Re s\ge0$, $q\ge1$ and $\mu$ stays bounded.
Then $|H|\le1$. The constant part of $P_m$ contributes at most one.
Each geometric sum for the oscillatory part has modulus at most
$2/|1-He^{\pm\mathrm i h}|$. Since
$|1-H|\le |1-He^{\pm\mathrm i h}|+h$,
\eqref{eq:fuel-phase-2} forces $|1-He^{\pm\mathrm i h}|=O(h^2)$ for at least one sign.
Inverting gives $q=O(1)$ and $s=\pm\mathrm i+O(h)$.
After conjugation and passage to a subsequence \eqref{eq:fuel-phase-3} applies.
The limiting zero must be $q=1,w=0$ when $q\in\{1\}\cup[4,\infty)$.
Local uniqueness of the simple zero completes the argument.

\paragraph{Realizing the ideal transfer function.}
Put $\kappa=4\mu h$ and choose the common affinity by
\begin{equation}
 N\tanh(\mathcal A/4)=\kappa .
 \label{eq:fuel-phase-4}
\end{equation}
For the moment use the following reduced circuit at $q\ge1$.
Identify $K=S_0$, ground $S_m$, and identify $F=S_{m+N}$.
The taper has edges $S_i S_{i+1}$ of conductance $G_i=R^i$,
$0\le i<m$. At $S_i$ give shunt admittances
$(1-p_i)G_i z$ to ground and $p_iG_i z$ to $F$.
The next $N$ edges form a second chain between ground and $F$,
each of conductance $NG$, with no internal shunts. Give $K,F$
additional ground shunts $\eta(s+q)$ and $\eta G(s+q)$,
respectively, where $\eta>0$. Inject unit current at $K$ and
extract it at $F$. The feedback to be tested is $1+\kappa G u_F$.

First let $G\to\infty$. The second chain has total conductance $G$.
Write $V$ for the two-terminal response matrix of the taper alone
at $K,F$ relative to ground. It is symmetric and its diagonal entries
lie in the same quadrant as $z$ by the energy identity. Hence
\[
 G u_F=\frac{-1-V_{FK}u_K}{1+\eta(s+q)+V_{FF}/G},\qquad
 u_K\ \to\ \frac{1}{V_{KK}+\eta(s+q)}.
\]
All limits here and below are locally uniform for $\Re s\ge0,q\ge1$
and holomorphic near the critical point, including in $q$ and $\mu$.
For fixed $R,\eta$ no zero can escape to infinity in this limit.
Indeed $|u_K|\le C/[\eta(|s|+q)]$ for $G\ge1$ by \eqref{eq:fuel-phase-1}
on the reduced passive graph. Holding $K=1,F=0$, all taper node
values have modulus at most one by the vertex maximum principle,
so $|V_{FK}|\le |z|\sum_i G_i$. The denominator in the first
formula has modulus at least $(1+\eta(|s|+q))/\sqrt2$.
Consequently $G u_F\to0$ at infinity uniformly for $G\ge1$.

Now ground $F$ and write $Y_i$ for the input admittance of the
remaining taper from $S_i$, divided by $G_i$, excluding the extra
$K$ shunt. Series and parallel reduction give
\[
 W_{m-1}=1,\quad W_i=(1+1/(RY_{i+1}))^{-1}\ (i<m-1),
 \qquad Y_i=z+W_i .
\]
All $Y_i,W_i$ lie in the same closed quadrant as $z$, with
$\Re Y_i\ge\Re z$. A unit incoming current at stage $i$ splits
as $z/Y_i$ to its two shunts, of which fraction $p_i$ goes to $F$,
and $W_i/Y_i$ to the next stage. Both ratios have modulus at most one.
Thus
\[
 -\frac{V_{FK}}{V_{KK}+\eta(s+q)}
 =\frac{Y_0}{Y_0+\eta(s+q)}
   \sum_{i=0}^{m-1}p_i\frac{z}{Y_i}\prod_{a<i}\frac{W_a}{Y_a}.
\]
As $R\to\infty$, $W_i\to1$ and the sum becomes $P_m$.
The expression has modulus at most $m$ independently of $R$, so
the extra denominator $1+\eta(s+q)$ in $G u_F$ excludes escaping
zeros at this step. Finally let $\eta\downarrow0$, giving \eqref{eq:fuel-phase-2}.
For this last step $H\to0$ as $|s|+q\to\infty$, and
$P_m\to p_0=1/2$. The two terminal attenuation factors have
modulus at most one, so $\kappa(1+|P_m|)<1$ there for large $m$.
This proves the required control at infinity also for this limit.

\paragraph{Positive finite realization.}
Keep $m,N,R,G,\eta$ fixed. The following limits as
$\epsilon\downarrow0$ produce the reduced circuit. A pair
$(c,b)$ denotes the admissible shunt $s c+q b$. Free $K,F$
have pairs $(\eta,\eta),(\eta G,\eta G)$. For $0\le i<m$ set
\[
 (c,b)_{S_i}=(1-p_i)G_i(h,d h^2)+(\epsilon,\epsilon),
 \qquad
 (c,b)_{Q_{i+1}}=p_i G_i(h,d h^2)+(\epsilon,\epsilon).
\]
Assign $(\epsilon,\epsilon^{-1})$ to $C_0,S_m,Q_{m+N+1}$
and $(\epsilon,\epsilon)$ to all remaining species.

On taper diamond $i<m$ give the reaction links
$S_i C_i,C_i S_{i+1},S_{i+1}Q_{i+1},Q_{i+1}S_i$
the respective traffic values
$(\epsilon^{-1},\epsilon,G_i,\epsilon^{-1})$.
On the final extra diamond $i=m+N$ use
$(1,\epsilon,1,\epsilon^{-1})$.
For any positive traffic values on a diamond there is a unique
$0<\theta<\min_e\tau_e$ satisfying
\[
 \sum_{e\text{ on this diamond}} 2\operatorname{arctanh}(\theta/\tau_e)
 =\mathcal A,
\]
by strict increase from zero to infinity. In particular these taper
and final currents $j_i=2\theta$ are $O(\epsilon)$, while their
effective $g_i$ stay bounded below. The dependence on $\mu$ is smooth
also in the limit, by solving for $\theta/\epsilon$.

On each of the $N$ diamonds $m\le i<m+N$ set
\[
 a=\tanh(\mathcal A/8),\quad
 \tau_e=NG/(1+a^2),\quad \theta=a\tau_e .
\]
Then $g_i=NG$, $j_i=\kappa G$ by \eqref{eq:fuel-phase-4}.
In all cases choose the actual positive forward and reverse fluxes
$\tau_e\pm\theta$ and divide them by the corresponding monomials at
the chosen positive concentrations to set the rate constants.
Current balance holds exactly, and the prescribed cycle forces are
consistent with the single fuel. All diffusivities $b_v/c_v$ are
positive and finite.

For finite $s$, $q\ge1$, the terms of order $1/\epsilon$ in $B$
are the symmetric Laplacian contracting the following links:
$S_i C_i,S_i Q_{i+1}$ for $i<m$, $S_{m+N}Q_{m+N+1}$,
and the three shunts $C_0 K,S_m o,Q_{m+N+1}F$.
Their coefficients are $1$ or $q$. On the orthogonal complement
of the space imposing these equalities their inverse is
$O(\epsilon)$ locally uniformly. Schur reduction therefore gives
the circuit on this space by summing rows over each contracted
component. In the limit each taper diamond retains just the link
$G_i$ and its prescribed shunts. The last extra diamond leaves two
unloaded leaves attached to $F$ and can be dropped. The intermediate
complexes of the second chain have no shunts and eliminate by the
exact rule above. The resulting reduced network is invertible by its
passive energy. Its feedback is indeed $1+\kappa G u_F$ by the
telescoping of the second-chain currents. This also proves local
uniform convergence of the scalar tests and their derivatives near
the crossing. No zeros escape at infinity for fixed $m,N,R,G,\eta$.
Indeed \eqref{eq:fuel-phase-1} gives $E\le C/(|s|+q)$ from the two free-enzyme shunts.
On each diamond a two-link resistance path bounded independently
of $\epsilon$ joins its substrate endpoints, and $j_i$ is bounded.
Cauchy--Schwarz gives $|\mathcal D-1|\le C'/(|s|+q)^{1/2}$.

\paragraph{The zero mode.}
At $q=0$, $\Re s\ge0$, $s\ne0$, \eqref{eq:fuel-phase-1} gives
$E\le C/|s|$ uniformly as $\epsilon\downarrow0$.
Hence for any collection $U$ of nonterminals,
\[
 \sum_{v\in U}|I_v|\le
 \sqrt{|s|\sum_{v\in U}c_v}\sqrt E\le C'\sqrt{\sum_{v\in U}c_v}.
\]
This bound is uniform for all nonterminals and $O(\sqrt\epsilon)$
when restricted to substrates $S_m$ or later and complexes on
diamonds $m$ or later. The suffix estimate for $g_i$ now yields
$\mathcal D(s,0)=1+O(\sqrt\epsilon)$ uniformly.
Here the taper has $j_i/g_i=O(\epsilon)$ and the other ratios
are bounded. At $s=q=0$ the reaction part of $B$ has the three
common left and right null directions given by the two free
enzymes and the constant on the connected reaction graph. Its
symmetric part is strictly positive on their orthogonal complement.
The coefficient of $s$ is positive definite, so $\det B(s,0)$
vanishes to precisely third order by block elimination. The uniform
bound on $\mathcal D$ for positive real $s$ shows that this order
is unchanged for the full determinant. Conservation then implies
strict stability on the fixed-mass tangent.

\paragraph{Order of choices.}
For each sufficiently large $m$ first choose small positive $\eta$,
then large finite $R$, then large finite $G$, and finally small
positive $\epsilon$. At each step retune the real variable $\mu$
near its previous value to place the simple pair at $q=1$ on the
imaginary axis. This is possible by local derivative convergence and
the strict $\mu$ derivative in \eqref{eq:fuel-phase-3}. The derivative with respect to
$q$ stays strictly negative. The bounds at infinity in each step and
compact convergence exclude any other zero in the closed right
half-plane at $q=1$ or any zero at $q\ge4$. For example, an extra
zero along a converging parameter sequence would have a bounded
subsequence, whose limit would contradict either exclusion for
$q\ge4$ or local simplicity and exclusion away from the pair at
$q=1$. The retunings and frequency changes can each be made smaller
than $1/m$ at every step. The homogeneous conclusion holds uniformly
for these nearby choices. The Neumann orders $k=1,2,\ldots$ correspond
to $q=k^2$ at unit diffusion multiplier. Equation \eqref{eq:fuel-phase-4} gives
$\mathcal A\sim16\mu_* /(N\sqrt m)$ as asserted.
\end{proof}

\subsection{Stable waves at the same order of affinity}

\begin{theorem}[Stable waves under weak driving]\label{thm:stable-weak-wave}
For every sufficiently small fixed $d>0$, the realizations of
Theorem~\ref{thm:oscillatory-affinity} can be chosen to undergo supercritical Hopf
bifurcation with locally orbitally asymptotically stable standing waves
on the fixed-mass leaf for diffusion multipliers just below one.
In particular the affinity required even for stable local Hopf onset
is of order $n^{-3/2}$.
\end{theorem}

\begin{proof}
We compute the Hopf cubic in the nested limits of that construction.
All normalizations of concentrations in this proof are ratios to
equilibrium. Write $X_i$ for substrate, $U,V$ for the two free
enzymes $K,F$, and $Z_b$ for a bound complex. Let $P$ remove the
spatial mean $\langle\cdot\rangle$ and let
$\mathcal L_v=c_v\partial_t-b_v\partial_{xx}$ at unit diffusion
multiplier. Only products through degree three of the leading cosine
and harmonics through order three in space and time will be needed.
All operator eliminations below may therefore be performed on finite
coefficient arrays with higher degrees discarded.

\paragraph{Exact elimination before taking limits.}
On an oriented arm $x\to b\to y$ with enzyme ratio $E_b=U$ or $V$,
traffic $p,t'$ and half-current $\theta$, the bound equation gives
\[
 (p+t'+\mathcal L_b)Z_b
   =(p+\theta) E_b X_x+(t'-\theta)E_b X_y .
\]
This determines $Z_b$ coefficientwise. The outgoing flux from $x$
and incoming flux to $y$ are respectively
\[
 J_b+\frac{p-\theta}{p+t'}\mathcal L_b Z_b,\qquad
 J_b-\frac{t'+\theta}{p+t'}\mathcal L_b Z_b,\qquad
 J_b=E_b\left[
 \frac{pt'+\theta^2}{p+t'}(X_x-X_y)+\theta(X_x+X_y)\right].
\]
The two balance equations for the free enzymes can be replaced by
their local conservation equations
\[
 \mathcal L_K U+\sum_{b=C}\mathcal L_b Z_b=0,\qquad
 \mathcal L_F V+\sum_{b=Q}\mathcal L_b Z_b=0.
\]
Use these to replace $\mathcal L_{C_0} Z_{C_0}$ and
$\mathcal L_{Q_n} Z_{Q_n}$ in the substrate equations. Use the
prescribed three total masses for the spatial means of the enzyme
equations and of the $S_m$ equation. This imposes the fixed-mass
leaf at all temporal harmonics. In the nonconstant spatial modes
multiply these three equations by $\epsilon$.

As $\epsilon\downarrow0$, the nonconstant parts of these last three
equations impose exactly
\[
 P(U X_0)=P(V X_{m+N})=P X_m=0.
\]
Indeed the two special complex equations at spatial index $k>0$
tend to $(1+k^2)Z_{C_0}=U X_0$ and
$(1+k^2)Z_{Q_n}=V X_{m+N}$ on that mode. The third equation pins
$X_m$ since its shunt is $\epsilon^{-1}$ and the remaining fluxes
are bounded. In the taper $Z_{Q_{i+1}}\to V X_i$, because its
bond to $S_i$ has traffic $\epsilon^{-1}$. The cap substrate
$S_n$ is an unloaded leaf and its equation eliminates it by
$X_n=X_{m+N}$. The replaced terms from $C_0,Q_n$ are assigned
entirely to $S_0,S_{m+N}$, respectively, by the flux weights above.

Set $\mathcal L=h\partial_t-d h^2\partial_{xx}$,
$\mathcal L_*=\partial_t-\partial_{xx}$ and
$Y_i=X_i(1-p_i+p_i V)$ for $0\le i<m$.
The taper rows divided by $G_i=R^i$ now read
\[
 \mathcal L Y_i=V(X_{i+1}-X_i)
 +\mathbf1_{i>0}R^{-1} V(X_{i-1}-X_i)
 +\mathbf1_{i=0}\eta\mathcal L_*U .
\]
In each of the $N$ remaining diamonds the rightward current
divided by $G$ is
\[
 \frac{N}{2}(U+V)(X_i-X_{i+1})
 +\frac{\kappa}{2}(U-V)(X_i+X_{i+1}).
\]
These $N$ expressions have a common value, determined at the
right endpoint by
\[
 -\eta\mathcal L_* V-G^{-1}\sum_{i<m} p_i G_i\mathcal L(V X_i).
\]
The three fixed means reduce to
\[
 \langle U\rangle=1,\quad
 \eta G\langle V-1\rangle+\sum_{i<m}p_i G_i h\langle V X_i-1\rangle=0,
 \quad \sum_{i<m}G_i\langle Y_i-1\rangle=0 .
\]
First send $G\to\infty$ with $\eta>0$, then $R\to\infty$, then
$\eta\downarrow0$. Normalize the second and third mean equations by
$\eta G$ and $G_{m-1}$ respectively before the corresponding limits.
The resulting equations are
\begin{align}
 &\langle U\rangle=\langle V\rangle=\langle Y_{m-1}\rangle=1,\qquad
 P X_m=P(U X_0)=0,\nonumber\\
 &P\left[\log V+2N\operatorname{arctanh}
      \left(\frac{\kappa}{N}\frac{U-V}{U+V}\right)\right]=0,
 \qquad \mathcal L Y_i=V(X_{i+1}-X_i).\label{eq:fuel-phase-5}
\end{align}
Indeed the zero rightward current gives successive substrate ratios
$(1+\xi)/(1-\xi)$ with $\xi=\kappa(U-V)/(N(U+V))$.
The last pin then gives the logarithmic equation.

\paragraph{Regularity of the cubic calculation.}
Put $W_i=X_i-1$, $f=V-1$ and $L=\mathcal L$. The taper equation is
\begin{equation}
 (1+L)W_i=W_{i+1}-p_i L f+
 f(W_{i+1}-W_i)-p_i L(fW_i).
 \label{eq:fuel-phase-6}
\end{equation}
In the linearized spatial mean the last mean constraint gives
$\langle W_{m-1}\rangle=0$ and then $\langle W_m\rangle=0$.
The other means follow by backward substitution. On nonconstant
spatial modes \eqref{eq:fuel-phase-5} determines $f=\kappa W_0/(1-\kappa)$ at first
order. Solving \eqref{eq:fuel-phase-6} backwards from $P W_m=0$ now leaves as scalar
residual in the equation of $W_0$ the multiplier
\[
 E_m(s,q)=1+\frac{\kappa}{1-\kappa}P_m(s,q)
         =\frac{D_m(s,q)}{1-\kappa}.
\]
Thus all forced second harmonics, including all temporal and spatial
means, have invertible limiting equations by the linear theorem.
At the critical harmonic prescribe $W_0$ and drop the corresponding
taper row at zero, dividing its residual by $1+L$. The remaining
equations are invertible by the preceding explicit substitutions.
In particular the derivative of the omitted residual with respect to
frequency parameter $s$ at a unit prescribed input is $\partial_s E_m$.
This procedure works before the limits by continuity of finite
matrices, since the preceding reductions give coefficientwise finite
limits after the specified row operations. The two terminal equations
and the transfer across the second chain are solved by finite
elimination at the limit near positive equilibrium, with $1-\kappa>0$.
Consequently the finite-system Hopf sign follows whenever the limiting
sign at fixed $m$ is strict. The scalar formula used below is the
usual projected solvability condition. If $\mathcal F_m$ is the
nonlinear right side of the omitted row at cubic order, the cubic
coefficient in the critical amplitude coordinate is
$\mathcal F_m/\partial_s E_m$. Indeed differentiating the solved
linear equations in $s$ projects the time derivative of the lifted
critical vector onto the omitted row. Derivatives of eliminated
coordinates multiply solved rows and give zero there. This is
equivalently the Fredholm condition after taking the scalar Schur
complement. The convention for the leading oscillation below uses
the coefficient of $e^{\mathrm i\omega t}\cos x$ without a factor
of one half.

\paragraph{The resonant calculation.}
Write $a=d+1/2$, $\mu=\mu_*$ and define for $0\le y\le1$
\[
 A(y)=\mu\int_0^{1-y}e^{-a t}\,dt,\qquad
 B_q(y)=\mu\int_0^{1-y}e^{-(2+d q)t} A(y+t)\,dt .
\]
Thus $A(0)=1$. Use $s_m=\mathrm i\omega_m$ of the preceding theorem,
$\omega_m=1+o(h)$, and
$\kappa=4\mu_m h=(4\mu+o(1))h$. Superscripts in square brackets
will denote homogeneous degrees in a real expansion parameter.
Take $W_0^{[1]}=w=(e^{\mathrm i\omega_m t}+e^{-\mathrm i\omega_m t})\cos x$.
The last two enzyme equations of \eqref{eq:fuel-phase-5} imply through degree three
\begin{equation}
 f=\kappa P\left(W_0-\tfrac12 W_0^2+\tfrac14 W_0^3\right)
      +O(\kappa^2).
 \label{eq:fuel-phase-7}
\end{equation}
Here and below the size of the remainder denotes a bound on each
coefficient evaluated on bounded input coefficients. To see the
uniformity, $1/U=X_0\langle1/X_0\rangle$, and
$f=2\kappa P[(1/U-1)/(1/U+1)]+O(\kappa^2)$
by \eqref{eq:fuel-phase-5}, using $\langle f\rangle=0$. The spatially constant factor
$\langle1/X_0\rangle=1+O(W_0^2)$ makes no contribution through
degree three after projection, since the expansion of
$2(bX-1)/(bX+1)$ has zero mixed derivative in $b,X$ at $b=X=1$
and $\langle W_0^{[1]}\rangle=0$. The linear part of $f$ will
always be kept exact.

We give the averaging details to track all resonances. On temporal
index $r$ and spatial index $k$ write $q=k^2$ and
$H_{r,q}=(1+\mathrm i r\omega_m h+d q h^2)^{-1}$.
Let $\phi_j=jh,\ y_j=j/m$. Backward substitution from $j=m$
sums a forcing at $j\ge i$ with weight $H_{r,q}^{j-i+1}$.
For fixed integers $r,k,\ell$, a forcing
$h^2 e^{\mathrm i\ell\phi_j} b(y_j)$ with $b$ smooth gives, uniformly
in $i$, the response
\[
 \mathbf1_{\ell=r}e^{\mathrm i r\phi_i}
 \int_0^{1-y_i}e^{-(r^2/2+dq)t}b(y_i+t)\,dt+o(1).
\]
Indeed $H_{r,q}e^{\mathrm i r h}
=\exp(-(r^2/2+dq)h^2+o(h^2))$.
For $\ell=r$ use the Riemann sum. Otherwise geometric partial
sums are $O(h^{-1})$ and the remaining weight has bounded variation,
so summation by parts suffices. Uniform $o(h^2)$ forcing errors
give $o(1)$ responses since $|H_{r,q}|\le1$.

At first order \eqref{eq:fuel-phase-6} on temporal index one gives
\[
 W_i^{[1]}|_{r=1}=(e^{\mathrm i\phi_i} A(y_i)+o(1))\cos x,\qquad
 f^{[1]}=(4\mu h+o(h))w .
\]
Here the coefficient of $e^{\mathrm i\phi_i}$ in $p_i$ is
$\mathrm i/4$. The forward difference of this $W_i^{[1]}$
has coefficient $\mathrm i h e^{\mathrm i\phi_i} A(y_i)+o(h)$
on $\cos x$ by \eqref{eq:fuel-phase-6}, without differentiating an error term.

At degree two, the backward boundary value $W_m^{[2]}$ is $o(1)$.
Only the spatial mean is relevant there. The condition on
$\langle Y_{m-1}\rangle$ gives $\langle W_{m-1}^{[2]}\rangle=O(h)$,
and then the last taper row gives the bound.
On the nonconstant spatial modes the linear feedback from $f^{[2]}$
has multiplier $O(h)$ because the sums $P_m$ are bounded at temporal
indices $0,2$ for the finite set of spatial indices in question.
The same is true of any partial suffix of those sums. For $r=0$
this follows from $1-H_{0,q}=O(h^2)$ and for $r=2$ from the
nonresonant geometric sums. The two product terms in \eqref{eq:fuel-phase-6} are
$O(h^2)$, proving boundedness of the second-order solution and
$f^{[2]}=O(h)$. The contribution of $-p_iL f^{[2]}$ is then $o(1)$.
On temporal index zero the only product of order $h^2$ is the
first product, with phases $\pm1$, so $W_i^{[2]}|_{r=0}=o(1)$.
On temporal index two the only resonant product is
$-p_i L(f^{[1]} W_i^{[1]})$, using the positive phase of $p_i$.
Its resonant term is
$2\mu h^2 e^{2\mathrm i\phi_i} A(y_i)\cos^2 x$.
Therefore
\[
 W_i^{[2]}|_{r=2}=e^{2\mathrm i\phi_i}
  \big(B_0(y_i)+ B_4(y_i)\cos(2x)\big)+o(1).
\]
Again \eqref{eq:fuel-phase-6} shows that the forward difference at index two is
$2\mathrm i h$ times the displayed leading term plus $o(h)$, while
the forward difference at index zero is $O(h^2)$.

At degree three set the input critical coefficient of $W_0^{[3]}$
equal to zero. Write $B=B_0+B_4/2$.
The coefficient of $w^3$ at temporal index one and spatial index one
is $9/4$, and that of $w W_0^{[2]}$ tends to $B(0)$.
Hence \eqref{eq:fuel-phase-7} and the response $-P_m(s_m,1)$ to $f$ give
$9/16-B(0)+o(1)$ in the nonlinear right side, since
$-\kappa P_m(s_m,1)=1-\kappa$.
In the products of \eqref{eq:fuel-phase-6}, $f^{[1]}|_{r=-1}$ times
$W_i^{[2]}|_{r=2}$ needs the negative phase of $p_i$, with
coefficient $-\mathrm i/4$, to be resonant. This gives
$-\mu h^2 e^{\mathrm i\phi_i} B(y_i)$ after taking spatial index one.
The product with $W_i^{[2]}|_{r=0}$ is $o(h^2)$.
The contribution from $f^{[2]}|_{r=2}$ times $W_i^{[1]}|_{r=-1}$
cannot reach phase one even after multiplication by $p_i$.
Finally $f^{[2]}|_{r=0}$ is real, so its resonant product with
$W_i^{[1]}|_{r=1}$ contributes only an imaginary leading term.
Indeed the forward difference supplies $\mathrm i h$ and $-L$
supplies $-\mathrm i h$, with the constant part $1/2$ of $p_i$.
This accounts for all products. In particular
\[
 \Re\mathcal F_m\longrightarrow
 \frac9{16}-B(0)-\mu\int_0^1 e^{-a t}B(t)\,dt,\qquad
 h\,\partial_s E_m(s_m,1)\longrightarrow
 \mu\int_0^1 t e^{-a t}\,dt>0 .
\]
At $d=0$ we have $\mu>5/4$, $A(t)\ge1-t$ by concavity, and
$B_0=B_4$. Consequently
\[
 B_0(0)\ge\mu\int_0^1e^{-2t}(1-t)\,dt
   =\mu(1+e^{-2})/4,\qquad
 \mu\int_0^1 e^{-t/2}B_0(t)\,dt\ge \mu^2 e^{-2}/6 .
\]
For the latter integrate over $t,u\ge0,\ t+u\le1$ and bound
the exponential below by $e^{-2}$. Since $e^{-2}>1/8$,
the sum of the two lower bounds exceeds $3/8$.
Since $B=3B_0/2$ at $d=0$, the terms subtracted from $9/16$
sum to more than $(3/2)(3/8)=9/16$.
Thus the real cubic forcing limit is strictly negative. By continuity
it stays negative at all sufficiently small fixed $d>0$. Only the
limiting expression was evaluated at $d=0$, so no spectral gap at
zero $d$ is needed.

By the same summation estimates $\Im\mathcal F_m$ stays bounded and
$h\,\partial_s E_m(s_m,1)$ tends to a positive real number.
Thus $\Re(\mathcal F_m/\partial_s E_m)<0$ for each such fixed
$d$ and all sufficiently large $m$. Preserve that strict sign in
the order of finite choices of the preceding theorem, together with
its simple crossing and complementary stability. The local Neumann
Hopf theorem on the mass tangent gives the claimed stable waves.
\end{proof}

\section{Interpretation and scope}

The three-site threshold concerns the shape of the dispersion
relation. It gives no upper bound on the number of stable spacings
that a single band can supply. On $(0,\pi)$ the first Neumann mode
is monotone. Higher modes repeat half-waves. Reflection onto a longer interval
adds perturbations that can redistribute conserved quantities between
copies. In the amplitude equations of Matthews and Cox~\cite{MatthewsCox2000}
a conserved quantity introduces a large-scale neutral mode coupled
to the pattern amplitude. This is one reason why stability on a
single interval cannot simply be transferred to its reflected copies.
Theorem~\ref{thm:stationary-spacing} controls these perturbations
for its own family. Its decay rate can depend on the length.

Three distinctions matter when comparing the constructions.
First, the $n-2$ band construction determines the locations of the
bands only after the rates are chosen.
Prescribing separated modes requires a different family.
Second, the exponential lower bound counts solutions sharing the
same leading frequencies. It assumes strict passive mobility and
allows large diffusion ratios. Whether this count persists with all
diffusivities arbitrarily close remains open. Third, the exact count
of 49 solutions is local at fixed small positive enzyme mobility.
The explicit amplitude range in Section~\ref{sec:stationary-quantitative}
applies to the three-site chain. The mobility bounds in
Sections~\ref{sec:explicit-seven} and~\ref{sec:joint-finite} apply to
separate seven-site examples with two leading modes.

The real threshold in Theorem~\ref{thm:real-affinity-cut} concerns
positive spatial strength and includes bands attached to zero.
The upper construction has such a band. The corresponding sharp
price for a detached band remains to be determined. The oscillatory
bounds agree in order as $n$ grows. We do not determine their optimal
leading constant or impose passive mobility in that construction.
All affinity thresholds here concern onset from a homogeneous state.

\section{Reproducibility}\label{sec:reproducibility}

Run \texttt{make verify-sites} in the extracted verification archive.
This checks the file hashes and runs all six groups below. For an
individual calculation, use \texttt{make} followed by its target name.
The archive's \path{Makefile} lists the programs in each group.

\begin{itemize}
\item \texttt{multisite-stationary-certificates} checks the one-site
coefficient signs, the decomposition in Appendix~\ref{app:two-site-certificate},
the three-site Sturm and Hurwitz tests, the limiting block and the
four-site example. Proposition~\ref{prop:persistence} supplies the
argument for arbitrary fixed $n$.
\item \texttt{three-site-stationary-certificates} checks the spectral
and cubic signs for both examples, including the two interior zeros
of $\Delta_{11}$, and verifies the quadratic metrics, contraction
and stability bounds in Section~\ref{sec:stationary-quantitative}.
\item \texttt{stationary-transfer-verify} checks the two-enzyme
transfer identity and the three-site example used to construct
simultaneous crossings.
\item \texttt{stationary-multiband-verify} checks the separated
cutoffs and the explicit seven-site mobility bounds in
Section~\ref{sec:explicit-seven}.
\item \texttt{stationary-coexistence-verify} checks two-mode
competition, resonance and the joint-onset estimates in
Section~\ref{sec:joint-finite}.
\item \texttt{stationary-selection-verify} checks the three-site
contact and sideband estimates in Theorem~\ref{thm:stationary-spacing}
and the four-mode interactions and root count.
\end{itemize}
The proofs in each section explain how these finite computations
give conclusions for the PDE on the prescribed mass leaf.

\appendix
\section{The two-site coefficient certificate}\label{app:two-site-certificate}

For completeness, put $y_i=1/\eta_i$.  The polynomial in
\eqref{eq:c6-factor} is
\begin{align}
G(y)={}&y_1y_2y_7-y_1y_2y_8+y_1y_3y_7-y_1y_3y_8
      +2y_1y_5y_7+y_1y_5y_9 \notag\\
&+y_2y_3y_7-y_2y_3y_8+y_2y_4y_7+y_2y_4y_9
 +y_2y_5y_7+y_2y_5y_9 \notag\\
&+y_2y_6y_7+y_2y_6y_8+2y_2y_6y_9+y_2y_7y_8+y_2y_7y_9 \notag\\
&-y_3y_4y_8-y_3y_6y_7-y_3y_6y_8-y_3y_7y_8
 +y_4y_5y_7+y_4y_5y_9 \notag\\
&+y_5y_6y_9+y_5y_7y_9,
\end{align}
with
\begin{equation}\label{eq:H-from-G}
 H(\eta)=\left(\prod_{i=1}^9\eta_i\right)
 G(\eta_1^{-1},\ldots,\eta_9^{-1}).
\end{equation}
The coefficients $c_1,c_2,c_3,c_4$ in
\eqref{eq:two-site-polynomial} contain respectively $12,55,126$, and $154$
strictly positive monomials.  The penultimate coefficient decomposes as
\begin{align}
c_5={}&\mathcal A\mathcal B\mathcal C\mathcal D\,\alpha C_\beta
+\mathcal A\mathcal B\mathcal C\mathcal D\,\beta C_\alpha
+\mathcal A\mathcal B\mathcal C\,\alpha\beta C_{\mathcal D}\notag\\
&+\mathcal A\mathcal B\mathcal D\,\alpha\beta C_{\mathcal C}
+\mathcal A\mathcal C\mathcal D\,\alpha\beta C_{\mathcal B}
+\mathcal B\mathcal C\mathcal D\,\alpha\beta C_{\mathcal A}.
\label{eq:c5-blocks}
\end{align}
Here $C_\alpha,C_\beta,C_{\mathcal B},C_{\mathcal D}$ are
coefficientwise positive, while
\begin{align}
C_{\mathcal A}&=\eta_4\eta_6\eta_9
 (\eta_2\eta_8-\eta_5\eta_7+\eta_5\eta_8),\\
C_{\mathcal C}&=\eta_1\eta_4\eta_5
 (\eta_3\eta_7+\eta_3\eta_9-\eta_2\eta_9).
\end{align}
The exact identities
\begin{align}
(\eta_1+\eta_2+\eta_3)(C_\alpha+C_{\mathcal A})&=H+R_{\mathcal A},\\
(\eta_6+\eta_7+\eta_8)(C_\beta+C_{\mathcal C})&=H+R_{\mathcal C}
\end{align}
have remainders $R_{\mathcal A}$ and $R_{\mathcal C}$ with $75$ strictly
positive monomials each.  If $H\ge0$, both parenthesized sums are positive.
Since $\mathcal A>\alpha$ and $\mathcal C>\beta$, the two mixed block pairs
in~\eqref{eq:c5-blocks} are positive. The other two blocks are already
coefficientwise positive.  This proves Lemma~\ref{lem:c5}.

\section*{Declarations}

\subsection*{Use of artificial intelligence}
During preparation of this work, the author used Fable (Claude Code),
Astra (OpenAI Codex) and Deep Review (Google) to assist with mathematical
exploration, proof development, manuscript revision and verification code.
The author reviewed and edited the content as needed and takes full
responsibility for the publication.

\subsection*{Competing interests}
The author declares no conflict of interest.

\subsection*{Data and code availability}
The reserved Zenodo DOI for this paper is
\href{https://doi.org/10.5281/zenodo.25840980}{\nolinkurl{10.5281/zenodo.25840980}}.
The archive \path{verification.tar.gz} contains the
reaction data, exact and interval certificates and verification programs.
In the extracted directory containing \path{SHA256SUMS}, run
\texttt{make} to check the hashes and replay the certificates.
Section~\ref{sec:reproducibility} lists the individual checks.

\bibliographystyle{plainurl}
\bibliography{references}

\end{document}